\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[hmargin=1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Triality, adjoint lifting, and Ramanujan bounds for GL(3)},
  pdfauthor={Kuok Fai Chao, Xinan Dai}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\wh}{\widehat}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\newcommand{\PG}{\mathrm{PGSO}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\BC}{\mathrm{BC}}
\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\wt}{\widetilde}
\newcommand{\fO}{\mathcal{O}}
\newcommand{\cf}{\mathfrak c}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\AI}{AI}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Iw}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\TE}{\mathcal E}
\newcommand{\ST}{\mathcal S}
\newcommand{\tw}{\vartheta}
\newcommand{\aux}{\mathcal P}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ht}{\operatorname{ht}}
\newcommand{\ab}{\mathfrak a}
\title[Triality and the adjoint lift for $\mathrm{GL}_3$]{Triality, adjoint lifting, and Ramanujan bounds for $\mathrm{GL}_3$}
\author{Kuok Fai Chao}
\address{Lui Che Woo College, University of Macau, Macau, China}
\email{kchao@um.edu.mo}
\author{Xinan Dai}
\address{Fudan University, Shanghai, China}
\email{xndai23@m.fudan.edu.cn}
\date{}

\begin{document}
\raggedbottom

\begin{abstract}
For a cuspidal automorphic representation $\pi$ of $\mathrm{GL}_3(\mathbb A_F)$ over a number field $F$ with unitary central character, we give an independent construction of its adjoint lift to a unitary isobaric representation of $\mathrm{GL}_8(\mathbb A_F)$, compatible with local Langlands parameters at every place, including monodromy. A symmetric-square estimate for the cuspidal summands gives the bound $35/148<1/4$ toward the generalized Ramanujan conjecture at every place, improving $5/14$, and gives $7/32$ when the adjoint lift is noncuspidal. The construction uses triality on split $\mathrm{PGSO}_8$, strictly dominant Iwahori translations, geometric cancellation of the two $\mathrm{SO}_4$ terms, spectral isolation, doubling, and cyclic descent, without spectral stabilization or the twisted weighted fundamental lemma. If $F$ is totally imaginary and $\pi$ is Iwahori-spherical at every finite place, we further characterize the existence of a triality-stable cuspidal lift to split $\mathrm{PGSO}_8(\mathbb A_F)$ with full local compatibility by the triviality of its self-twist group.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

The generalized Ramanujan conjecture predicts that every local
component of a unitary cuspidal automorphic representation of
$\GL_n$ is tempered; see \cite{Sar05}. Galois-theoretic methods
and purity establish temperedness in many regular algebraic
conjugate self-dual cases \cite{Shin,Car12,Cl13}. For general
cuspidal representations, including Maass cusp forms on $\SL_3(\Z)$,
the available bounds are analytic and functorial. At unramified places,
Luo, Rudnick, and Sarnak \cite{LRS95,LRS} improved the Jacquet--Shalika
bound $1/2$ \cite{JS} to $1/2-1/(n^2+1)$. In degree three, Kim and Sarnak
\cite[Proposition~1 and Remark~(2), p.~175]{KSa} obtained $5/14$ over
$\Q$ via the symmetric square, and Blomer and Brumley
\cite[Theorem~1, pp.~582--583]{BB} extended it to every place of every
number field. On average in families, density
estimates have progressed much further; see \cite[Theorem~2]{BBR}
and \cite{Bl,ABN}. For individual representations of $\GL_3$,
however, the earlier general pointwise bound was $5/14$.

Passing to the adjoint representation lowers the threshold below $1/4$.
Whenever a local component $\pi_v$ on $\GL_3$ is nontempered,
unitarity forces its real Langlands exponents to form a
complementary pair $\pm\rho$ (with $0<\rho<1/2$), so its adjoint
parameter carries the doubled exponent $2\rho$. Any nontrivial
bound below $1/2$ for an automorphic adjoint lift on $\GL_8$
therefore translates into a bound strictly below $1/4$ for $\pi$.
Under a discrete series hypothesis, Gan \cite[Theorem~7.2]{Gan}
used the triality automorphism of $\PG_8$ to construct a
\emph{weak adjoint lift} (a formal sum of shifted cuspidal
representations of total degree eight whose Satake parameters match
$\Ad(c(\pi_v))$ almost everywhere) and, following an observation
of Blomer, improved the unramified finite exponent from $21/65$ to
$1/4-1/130$ \cite[Theorems~1.5 and~12.1]{Gan}. More recently,
Gan, Shin, and Takanashi \cite[Definition~3.1 and Corollary~3.11]{GST}
constructed a weak adjoint lift for every cuspidal representation
of $\GL_3$ matching Satake parameters almost everywhere and
infinitesimal characters at infinity, and Takanashi
\cite[Theorem~B and Corollary~20.14]{Taka} identified its full
local parameters at every place using the stabilized twisted trace
formula and local character relations.

Our starting point is Gan's use of triality. We developed the
proof given here without knowledge of the recent work of Gan,
Shin, and Takanashi. The two approaches are parallel, but the proofs
are different. We do not use the lifting theorems of \cite{Gan,GST,Taka}
in proving our main lifting results. We use Gan's earlier lifting
theorem \cite[Theorem~7.2]{Gan} directly only in Corollary~\ref{cor:Gan}.

In this paper we obtain the pointwise bound $35/148=1/4-1/74$
at every place of every number field (and $7/32$ whenever the adjoint
lift is noncuspidal). The estimate comes from a symmetric-square
majorant for each cuspidal summand of the lift. We also construct the
lift and prove full local Langlands compatibility, including monodromy,
by combining an elliptic comparison for triality with spectral isolation,
Cai--Friedberg--Kaplan doubling, cyclic descent, and an analysis of
local factors and finite groups. This route avoids spectral stabilization,
the twisted weighted fundamental lemma, and the endoscopic classification
of the discrete spectrum in higher rank \cite{Art13}. As a further
application of the bound below $1/4$, we characterize triality-stable
cuspidal realizations on split $\PG_8$.

\subsection{Main results}
For an irreducible unitary generic representation $\sigma_v$ of
$\GL_n(F_v)$ with Langlands inducing data $\delta_i|\det|_v^{b_i}$,
where the $\delta_i$ are tempered and the $b_i$ are real Langlands
exponents, put $m(\sigma_v)=\max_i|b_i|$. We use normalized absolute values.
For $\pi=\bigotimes'_v\pi_v$ we write $m(\pi,v)=m(\pi_v)$.

\begin{theorem}\label{thm:main}
Let $F$ be a number field and $\pi$ a cuspidal automorphic
representation of $\GL_3(\A_F)$ with unitary central character.
At every place $v$ of $F$ the largest absolute value $m(\pi,v)$
of the real Langlands exponents satisfies
\begin{equation}\label{eq:target}
                 m(\pi,v)\le\frac{35}{148}=\frac14-\frac1{74}.
\end{equation}
\end{theorem}

At a finite place $v$ of residue cardinality $q_v$, let $\sigma_v$
be an irreducible unramified representation of $J(F_v)$ for a split
connected reductive group $J$. Its Satake parameter $c(\sigma_v)$
is the semisimple conjugacy class in $\wh J$ for geometric Frobenius.
Here $\wh J/\!/\wh J$ denotes the affine conjugation quotient, whose
complex points are semisimple conjugacy classes. For unitary
generic $\sigma_v$ on $J=\GL_n$ we have
$c(\sigma_v)\in\GL_n(\C)/\!/\GL_n(\C)$ and
$m(\sigma_v)=\max_{\alpha\in\operatorname{Spec}c(\sigma_v)}\big|\log_{q_v}|\alpha|\big|$.

For forms of full level over $\Q$, Theorem~\ref{thm:main} controls
both the archimedean spectrum and the Fourier coefficients.

\begin{corollary}\label{cor:maass}
Let a Hecke--Maass cusp form on
$\SL_3(\Z)\backslash\SL_3(\R)/\SO(3)$ have normalized Langlands
parameters $\mu_1+\mu_2+\mu_3=0$ and Fourier coefficients $A(m,n)$
in unitary Hecke normalization, with $A(1,1)=1$. Then
\begin{align}
  \max_j|\Re\mu_j|&\le 35/148,\label{eq:maassreal}\\
  |A(m,n)|&\le d_3(m)d_3(n)(mn)^{35/148}
                       \qquad(m,n\ge1),\label{eq:maasshecke}
\end{align}
where $d_3$ is the ternary divisor function.
\end{corollary}

Write $\boxplus$ for the unitary isobaric sum and
$\phi_{\sigma_v}:W'_{F_v}\to\GL_n(\C)$ for the normalized local
Langlands parameter of an irreducible admissible representation
$\sigma_v$ of $\GL_n(F_v)$. We take $W'_{F_v}=W_{F_v}$ at
infinity and $W'_{F_v}=W_{F_v}\times\SL_2(\C)$ at finite places,
with geometric Frobenius acting semisimply.

\begin{theorem}[Adjoint lift]\label{thm:weak}
For every $\pi$ as in Theorem~\ref{thm:main} there is a unique
unitary isobaric sum $\Sigma=\boxplus_j\tau_j$ on $\GL_8(\A_F)$ with
\begin{equation}\label{eq:weak}
          c(\Sigma_v)=\Ad(c(\pi_v))\qquad
                    \text{at almost all finite places }v,
\end{equation}
where $\Ad$ acts on traceless matrices. The unitary cuspidal
summands are unique up to isomorphism and permutation, counted
with multiplicity. The sum
is self-dual with trivial central character. At every unramified
finite place $v$ of $\pi$, the lift is unramified with
$c(\Sigma_v)=\Ad(c(\pi_v))$.
\end{theorem}

\begin{theorem}[Local compatibility]\label{thm:strong}
The normalized local Langlands parameters of the lift in
Theorem~\ref{thm:weak} satisfy
\begin{equation}\label{eq:strong}
               \phi_{\Sigma_v}\simeq\Ad\circ\phi_{\pi_v}
                       \qquad\text{at every place }v,
\end{equation}
including the Deligne $\SL_2$ at finite places. If $r_*$ is the
largest degree of a cuspidal summand of $\Sigma$, then
\begin{equation}\label{eq:degreebound}
              m(\pi,v)\le\frac14-\frac1{r_*(r_*+1)+2}.
\end{equation}
\end{theorem}

If $\Sigma$ is noncuspidal, the bound improves to $7/32$ at every
place, and if $m(\pi,v)>7/32$ at even one place, both $\pi$
and $\Sigma$ remain cuspidal along every finite tower of cyclic
extensions (Corollary~\ref{cor:towerbound}). Earlier work on the adjoint
$L$-function of $\GL_3$ began with Ginzburg's Rankin--Selberg
integral \cite{Gin91} and established holomorphy of the finite
part in $\Re s\ge 1/2$ \cite{HZ} and entireness of the completed
$L$-function \cite{Yang}; for the isobaric types of the adjoint
lift see \cite[Theorem~1.3]{Gan}, and for the fibers of the lift
up to character twist and contragredience see
\cite[p.~38]{GST} and \cite[Corollary~21.1]{Taka}.

The inequality $4m(\pi,v)<1$ also gives the root bounds in
$\Spin_8(\C)$ needed for Kato's irreducibility criterion
\cite{Kato} at unramified finite places. We use it to characterize cuspidal
realizations on the split adjoint orthogonal group
$\PG_8=\mathrm{GSO}_8/\mathbb G_m\simeq\mathrm{PSO}_8$,
whose rational points are $\mathrm{GSO}_8(F)/F^\times$.
Let $\theta$ be the triality automorphism of order three fixing
a Chevalley pinning and cycling the three outer simple roots.
Let $\xi_1:\PGL_3(\C)\to\Spin_8(\C)$ be the embedding whose
composite with the vector representation $r_\mathrm{vec}$ is the
adjoint representation of $\PGL_3(\C)$. We write $X(\pi)$ for
the \emph{self-twist group} of unitary Hecke characters $\chi$
of $F^\times\backslash\A_F^\times$ with $\pi\otimes\chi\simeq\pi$.

\begin{theorem}[Cuspidal realization]\label{thm:cuspidal}
Suppose that $F$ is totally imaginary and that $\pi$ as in
Theorem~\ref{thm:main} has nonzero Iwahori-fixed vectors at every
finite place. The following conditions are equivalent.
\begin{enumerate}
\item[\textup{(i)}] $X(\pi)=\{1\}$.
\item[\textup{(ii)}] There is a $\theta$-stable cuspidal automorphic
representation $\Pi$ of $\PG_8(\A_F)$ such that
\begin{equation}\label{eq:liftinf}
         \phi_{\Pi_v}\simeq\xi_1\circ[\phi_{\pi_v}]
                     \qquad\text{at every place }v,
\end{equation}
where brackets denote projection to $\PGL_3(\C)$. At each finite
place $\Pi_v$ is generic and Iwahori-spherical, and its parameter
is taken in the principal series correspondence of Solleveld
\cite{Sol}, including monodromy. If $\pi_v$ is unramified, so is $\Pi_v$.
\item[\textup{(iii)}] There is a cuspidal automorphic representation
$\kappa$ of split $\SO_8(\A_F)$ such that
\[
        \Std(c(\kappa_v))=\Ad(c(\pi_v))
                     \qquad\text{at almost all finite places }v,
\]
where $\Std$ is the defining representation of the dual group.
\end{enumerate}
Over any number field and at arbitrary level, \textup{(iii)}
implies \textup{(i)}.
\end{theorem}

Section~\ref{sec:cusp} uses the pointwise bound to distinguish
the local constituents on $\PG_8$. The other main theorems are
independent of that section.

\subsection{Strategy of the proof}

At an unramified place where a generic unitary $\GL_3$ representation is nontempered, the Satake
eigenvalues of largest and smallest modulus have the same phase.
Their contributions to the trace of any power reinforce one
another. By \eqref{eq:weak} this gives a majorant for the
logarithm of the symmetric square $L$-function of each cuspidal
summand of the lift. Blomer and Brumley's estimate then depends
only on its degree. Functional equations for small twists detect
two possible cancellations at the exceptional places.

\begin{theorem}[Consequences of weak transfer]\label{thm:analytic}
Let $\pi$ be as in Theorem~\ref{thm:main}. Let $\tau_j$ be unitary
cuspidal of degree $r_j$ with $\sum_j r_j=8$, and let $u_j\in\R$.
Suppose that $\Sigma=\bigoplus_j\tau_j|\det|^{u_j}$ is a weak
adjoint lift of $\pi$, satisfying \eqref{eq:weak} with
$c(\Sigma_v)=\bigoplus_j q_v^{-u_j}c(\tau_{j,v})$ at unramified
places.
Then all $u_j$ vanish, $\Sigma=\boxplus_j\tau_j$ is a unitary
isobaric sum, and at every place
\begin{equation}\label{eq:blockbound}
 m(\tau_j,v)\le \frac12-\frac{1}{r_j(r_j+1)/2+1}
                       \le\frac{35}{74}.
\end{equation}
In degree one the exponent is zero. At every unramified matching
place we have \eqref{eq:target}. At any place we have the trichotomy
\begin{equation}\label{eq:trichotomy}
  m(\pi,v)\le 35/148,\qquad
  m(\pi,v)=1/4,\qquad m(\pi,v)=1/3 .
\end{equation}
In the first case the full local parameters satisfy
\eqref{eq:strong}. In the last case the three inducing characters
of $\pi_v$ have the same unitary part. In each exceptional case
the parameter of $\Sigma_v$ is obtained from the adjoint parameter
by replacing pairs of characters whose exponents differ by one
with two-dimensional summands, as specified in
Section~\ref{sec:twists}.
\end{theorem}

Section~\ref{sec:analytic} proves the vanishing of the shifts and
\eqref{eq:blockbound}; Section~\ref{sec:twists} establishes
\eqref{eq:trichotomy} and full local identification. Combined with
\cite[Corollary~3.11]{GST} and \cite[Theorem~B]{Taka},
Theorem~\ref{thm:analytic} already yields Theorem~\ref{thm:main}.
Under Gan's discrete series hypothesis, Corollary~\ref{cor:Gan}
extends the estimate to all finite places. Our independent proof
uses the analytic bound of Section~\ref{sec:analytic} in
Sections~\ref{sec:trial}--\ref{sec:descent} to construct a lift with
prescribed finite matching and complex parameters, excluding the two
exceptional exponents. The comparison on $\PG_8$ also supplies the
cuspidal realization of Theorem~\ref{thm:cuspidal}.

\begin{theorem}[Elliptic comparison]\label{thm:compare}
Let $\pi$ be as in Theorem~\ref{thm:main} over a totally
imaginary field $F$. Suppose $X(\pi)=\{1\}$ and $\pi$ has
Iwahori-fixed vectors at every finite place. For any finite set
$D$ of unramified finite places of $\pi$, there is a unitary
isobaric weak adjoint lift $\Sigma$ that is unramified with
$c(\Sigma_v)=\Ad(c(\pi_v))$ at every $v\in D$. The same lift satisfies
\begin{equation}\label{eq:archcompare}
          \phi_{\Sigma_v}\simeq\Ad\circ\phi_{\pi_v}
                        \qquad(v\mid\infty).
\end{equation}
\end{theorem}

\smallskip
\noindent\emph{The geometric comparison.}
The triality datum and the description of the correction terms
come from Gan \cite[Secs.~3 and~7]{Gan}; we use the sign conventions
of \cite{Signs}. In the absence of a discrete series component,
the contributions of proper Levi subgroups enter the comparison.
At a finite set of auxiliary places we take strictly dominant
translations in the Iwahori algebra, in the spirit of \cite{Lab,Haines,LM}.
At one of these places the translation forces strong regularity
and dominates the supports at the other places. The product formula
then forces every rational class meeting the diagonal to be elliptic,
so the unweighted Kottwitz--Shelstad identity \cite[(7.4.4)]{KSh} applies.
On these tests the direct transfer to $\SO_4$ agrees with iterated
transfer through $G_2$. Both terms carry coefficient $1/2$, and
cancel on the geometric side.

\smallskip
\noindent\emph{Spectral isolation.}
Following \cite{LV,BPLZZ}, we isolate the prescribed spectral
parameters by multipliers. Below a cutoff the multiplier vanishes
on the entire complex parameter space of each unwanted family.
Above the cutoff, powers of a Paley--Wiener multiplier give exponential
decay in the $L^2$-operator norm on the connected group. A Sobolev
estimate on the Siegel domain supporting the diagonal gives a bound
for the diagonal integral without integrating the continuous spectrum
term by term. Once the support growth per power is fixed, raising
the cutoff gives any prescribed rate of decay.

A $K$-type calculation gives positivity at length zero. By uniqueness
of finite power sums, the required spectral family occurs on $\PG_8$.
The ordinary spectral decomposition and the unweighted twisted
fundamental lemma \cite{Wal08,Ngo,LMW,LWfl} suffice. Since the
orthogonal pullback need not be generic, we use the doubling
construction of Cai, Friedberg, and Kaplan \cite{CFK} rather than
generic functoriality \cite{CKPS}. At complex places, the bound
\eqref{eq:blockbound} and the selected $K$-type determine the pairing
of the two multisets of exponents specified by the infinitesimal
character.

\smallskip
\noindent\emph{Descent and local parameters.}
Suitable towers of cyclic base change can remove inertia on the Weil
part while preserving the Deligne $\SL_2$, bringing the local components into the scope of
Theorem~\ref{thm:compare}. Varying the extensions gives descent with
matching at prescribed finite places and all complex places;
totally imaginary quadratic extensions preserve real-place exponents.
The resulting bound excludes the two exceptional values in
\eqref{eq:trichotomy}, and local-factor comparison gives \eqref{eq:strong}.

\subsection{Organization of the paper}

Section~\ref{sec:analytic} proves the degree bound from weak transfer.
Sections~\ref{sec:trial}--\ref{sec:arch} prove Theorem~\ref{thm:compare},
and Section~\ref{sec:descent} deduces Theorems~\ref{thm:weak} and
\ref{thm:main}. For full-level spherical Maass forms on $\SL_3(\Z)$,
Remark~\ref{rem:full} gives a direct spherical proof of
Corollary~\ref{cor:maass} over $\Q(\ii)$ with a single auxiliary place,
avoiding general $K$-type estimates, global descent, and local-factor
comparisons. Section~\ref{sec:twists} completes
Theorems~\ref{thm:analytic} and~\ref{thm:strong}, including
Corollary~\ref{cor:towerbound}; Section~\ref{sec:cusp} proves
Theorem~\ref{thm:cuspidal}. For the $35/148$ bound, Sections~\ref{sec:analytic}
and~\ref{sec:descent} suffice once Theorem~\ref{thm:compare}
is granted; in the full-level spherical case one can instead use
Remark~\ref{rem:full}.

\section{The analytic estimate and character summands}\label{sec:analytic}

At an unramified place where a generic unitary $\GL_3$ representation is nontempered, the Satake
eigenvalues of largest and smallest modulus have the same phase,
so their contributions to the trace of every power reinforce.
Combined with Rankin--Selberg convergence, this forces the real
shifts of any weak adjoint lift satisfying \eqref{eq:weak} to
vanish and produces a symmetric-square majorant for each cuspidal
summand individually, giving \eqref{eq:blockbound}.

\subsection{Notation, normalizations, and weak transfer}
Throughout the paper, $\A_F$ denotes the ring of adeles of the
number field $F$, and all parabolic inductions are normalized.
Local absolute values are normalized by $|\varpi_v|_v=q_v^{-1}$
for a uniformizer $\varpi_v$ at a finite place $v$ of residue
cardinality $q_v$, and by $|z|_\C=z\bar z$ at a complex place
(when the ordinary Euclidean modulus on $\C$ appears in angular
characters, we write $|z|$ and say so explicitly). We write
$\wt\tau$ for the contragredient of an automorphic or local group
representation $\tau$, and $V^\vee$ for the dual of a
finite-dimensional or Weil--Deligne representation $V$. The
symbol $\one$ denotes the trivial representation, while $\one_U$
with a set subscript denotes the characteristic function of $U$.

For an irreducible unitary generic representation $\pi_v$ of
$\GL_n(F_v)$, write its tempered inducing data in Langlands order
as $\delta_i|\det|_v^{b_i}$ with real Langlands exponents $b_1\ge b_2\ge\cdots$.
Our convention is
\[
 m(\pi,v)=\max_i|b_i|,\qquad
 m(\pi,v)=\max_{\alpha\in\operatorname{Spec}c(\pi_v)}
              \big|\log_{q_v}|\alpha|\big|
                 \quad\text{at unramified finite places}.
\]
A tempered block contributes exponent zero even when the
Deligne $\SL_2$-factor acts nontrivially.

Let $\pi$ be as in Theorem~\ref{thm:main} and let
$\Sigma=\bigoplus_j\tau_j|\det|^{u_j}$ be a weak adjoint lift as
in Theorem~\ref{thm:analytic}. Once all real twists $u_j$ are
shown to vanish, we write $\Sigma=\boxplus_j\tau_j$ for the
resulting unitary isobaric sum and put $M(\Sigma,v)=\max_j m(\tau_j,v)$.
By an \emph{unramified matching place} we mean a finite place $v$
at which $\pi_v$ and every $\tau_{j,v}$ are unramified and
\eqref{eq:weak} holds. We fix a finite set $S$ containing all
infinite places and all finite places that are not unramified
matching places. For $v\notin S$ put $\rho_v=m(\pi,v)$,
choose a semisimple representative $A_v$ of $c(\pi_v)$, and put
$B_v=\Ad(A_v)$.
For a matrix $C$ write $R(C)$ for its spectral radius.

\begin{lemma}\label{lem:trace}
For $v\notin S$ and $k\ge 1$,
\begin{align}
 R(B_v)&=q_v^{2\rho_v},&
 \tr B_v^k&=|\tr A_v^k|^2-1,\label{eq:trace}\\
 q_v^{2k\rho_v}&\ll 1+|\tr A_v^k|^2,&
 q_v^{4k\rho_v}&\ll 1+|\tr B_v^k|^2.\label{eq:dom}
\end{align}
All constants are absolute.
\end{lemma}

\begin{proof}
By unitarity the multiset of eigenvalues of $A_v$ is invariant
under $z\mapsto\bar z^{-1}$, which together with
$\End(\C^3)=\one\oplus\mathfrak{sl}_3$ gives \eqref{eq:trace}.
If $\rho_v=0$ there is nothing to prove; otherwise the eigenvalues
take the form $u q_v^{\rho_v},z,u q_v^{-\rho_v}$ with $|u|=|z|=1$,
so the two outer terms retain the same phase in $A_v^k$, whence
\[
 |\tr A_v^k|\ge q_v^{k\rho_v}+q_v^{-k\rho_v}-1.
\]
This gives the first inequality in \eqref{eq:dom}, and squaring
it with \eqref{eq:trace} yields the second.
\end{proof}

\subsection{Symmetric square convergence}
For a unitary cuspidal representation $\tau$, the Rankin--Selberg
pole theorem \cite{JS,JPSS} asserts that $L^S(s,\tau\times\wt\tau)$
is holomorphic in $\Re s>1$ and has a simple pole at $s=1$.
The superscript $S$ indicates omission of the local factors
at places in $S$. We shall use the estimate
\begin{equation}\label{eq:RSlog}
 \sum_{v\notin S}\sum_{k\ge1}
 \frac{|\tr(c(\tau_v)^k)|^2}{kq_v^{k\sigma}}<\infty
 \qquad(\sigma>1),
\end{equation}
with $S$ containing the ramified places of $\tau$. Indeed, the
Cauchy identity gives nonnegative Dirichlet coefficients for this
partial product. By Landau's lemma a finite abscissa of convergence
of a series with nonnegative coefficients is a singularity.
The series therefore converges for real $\sigma>1$. Taking
logarithms of the increasing finite Euler products gives
\eqref{eq:RSlog}, since the logarithmic coefficients are the
displayed squares. By Cauchy--Schwarz the estimate extends to
finite isobaric sums of unitary cuspidal representations.

\begin{proof}[Proof of the degree estimate in Theorem~\ref{thm:analytic}]
Applying \eqref{eq:RSlog} to $\pi$ and using Lemma~\ref{lem:trace}
(specifically \eqref{eq:dom}) shows
that for every $\eta>0$,
\[
 \sum_{\substack{v\notin S\\\rho_v\ge\eta}}q_v^{-1}<\infty .
\]
It suffices to retain the term $k=1$ with $\sigma=1+\eta$.
The divergence of $\sum_v q_v^{-1}$ over the finite places
then gives $\liminf_{v\notin S}\rho_v=0$.

The geometric mean of the absolute values of the eigenvalues of
$c(\tau_{j,v})q_v^{-u_j}$ equals $q_v^{-u_j}$, since $\tau_j$
has unitary central character. By the matching of Satake
classes, every eigenvalue lies in the annulus with radii
$q_v^{-2\rho_v}$ and $q_v^{2\rho_v}$. The same bounds hold
for the geometric mean, so $|u_j|\le 2\rho_v$ for every
$v\notin S$, whence $u_j=0$.

The uniqueness theorem of Jacquet and Shalika \cite{JS} identifies
two isobaric sums of unitary cuspidal representations if their
Satake parameters agree almost everywhere. Applied to \eqref{eq:weak},
this theorem gives uniqueness of the lift and, by self-duality
of $\Ad$, an isomorphism with its contragredient. The determinant of $\Ad$
is one, so the same argument in degree one gives triviality
of the central character.

Applying \eqref{eq:RSlog} to the isobaric sum $\Sigma$ and
using the second inequality in \eqref{eq:dom}, we obtain
\begin{equation}\label{eq:maxRS}
 \sum_{v\notin S}\sum_{k\ge1}
       \frac{R(B_v)^{2k}}{kq_v^{k\sigma}}<\infty
       \qquad(\sigma>1).
\end{equation}
Each of the $r_j(r_j+1)/2$ eigenvalues of
$\Sym^2 c(\tau_{j,v})$ has modulus at most $R(B_v)^2$.
Up to this fixed multiplicity, \eqref{eq:maxRS} majorizes
the logarithmic series for $L^S(s,\tau_j,\Sym^2)$
even if we take absolute values before summing over the
individual roots. Exponentiating the majorant gives absolute
convergence of the Dirichlet series. The remaining finite
factors converge absolutely in the same half-plane, since the
inducing exponents of a unitary generic representation of $\GL_r$
have absolute value $<1/2$ and the local symmetric square factors
of tempered representations are holomorphic in $\Re s>0$
\cite[pp.~581--583, 589--590]{BB}.

The symmetric square criterion of Blomer and Brumley
\cite[Theorem~2, p.~583]{BB} states that for a unitary cuspidal
representation of degree $r\ge2$, absolute convergence in
$\Re s>1$ gives the exponent $1/2-1/(r(r+1)/2+1)$ at every
place. Applying the criterion to each $\tau_j$ of degree at
least two gives \eqref{eq:blockbound}, with maximum $35/74$
at $r_j=8$. A unitary character has exponent zero.
At every unramified matching place \eqref{eq:trace} gives
$2\rho_v=M(\Sigma,v)$, proving \eqref{eq:target} there.
\end{proof}

The majorant has a representation-theoretic explanation.
For a three-dimensional $V$,
\[
       \Sym^2\mathfrak{sl}(V)\simeq\End(\Sym^2 V)
                          \qquad\text{as $\GL(V)$-modules}.
\]
To see this, expand the left side of
$\Sym^2\End(V)=\End(\Sym^2 V)\oplus\End(\wedge^2 V)$
using the decomposition of endomorphisms into scalars and
traceless matrices. The scalar and adjoint summands cancel
against $\End(\wedge^2 V)\simeq\one\oplus\mathfrak{sl}(V)$
on the right. In particular,
$\tr(\Sym^2 B_v^k)=|\tr(\Sym^2 A_v^k)|^2$. The additional
information in \eqref{eq:maxRS} is that the majorant passes to
each cuspidal summand even when the adjoint lift is reducible.

\subsection{Detection of character summands}
The multiplicity of a character in the lift can be read off
from the order of a Rankin--Selberg pole. We use this observation
to exclude contributions of proper Levi subgroups in the comparison.

\begin{lemma}[Character summands]\label{lem:pole}
No weak adjoint lift for $\pi$ has the trivial character as a
summand. Every character summand $\chi$ has multiplicity one
and $\pi\simeq\pi\otimes\chi$.
\end{lemma}

\begin{proof}
All summands are unitary by the preceding argument. For a
unitary cuspidal representation $\tau$ the standard $L$-function
is nonvanishing on $\Re s=1$ away from its poles \cite{JS}.
In degree at least two this is the nonvanishing theorem of
Jacquet and Shalika \cite{JSnv}, and in degree one it is the
classical nonvanishing theorem for Hecke characters. The Rankin--Selberg
product of two unitary cuspidal representations has a pole at $s=1$
precisely for a contragredient pair, and that pole is simple
\cite{JS,JPSS}. For a character summand $\chi$, the decomposition
of endomorphisms into scalars and traceless matrices gives
\[
 L^S(s,\Sigma\otimes\chi^{-1})L^S(s,\chi^{-1})
 =L^S(s,\pi\times(\wt\pi\otimes\chi^{-1})).
\]
The pole order of the first factor at $s=1$ equals the multiplicity
of $\chi$. The omitted local factors are holomorphic and nonvanishing
there by the strict $1/2$ bound on the inducing exponents.
For $\chi=1$ the second factor raises the order to at least two,
contradicting the simple pole on the right. For $\chi\ne1$ the
pole criterion gives $\pi\simeq\pi\otimes\chi$ and multiplicity
one.
\end{proof}

\begin{remark}[Cubic self-twists and temperedness]\label{rem:selftwist}
By central characters a nontrivial self-twist has order three.
The cyclic self-twist theorem \cite[Ch.~3, Thm.~4.2]{AC} then makes $\pi$ an
automorphic induction of a unitary Hecke character of a cyclic cubic
extension. Its local parameters are bounded at every place by
compatibility of cyclic base change with local class field theory.
In fact, the base change is a sum of unitary characters, and
boundedness may be tested on a subgroup of finite index in
the Weil group.
\end{remark}

We shall also use the local form of a nontempered component in
degree three. If $\rho=m(\pi,v)>0$, the local parameter is a sum
of three characters
\begin{equation}\label{eq:pair}
        \chi|\cdot|_v^\rho,\quad \chi',\quad\chi|\cdot|_v^{-\rho},
        \qquad 0<\rho<1/2,
\end{equation}
with $\chi,\chi'$ unitary. By the classification of the unitary
dual of $\GL_n$ \cite{Tad86,Vog86}, unitarity and genericity force
a complementary pair of tempered blocks of equal size with the
same tempered part. Since the total degree is three, both blocks
must have size one, as must the remaining block; in particular,
at a finite place the Deligne $\SL_2$-action is trivial.

\begin{corollary}\label{cor:Gan}
If $\pi$ has a discrete series local component, Gan's weak
lifting theorem and \eqref{eq:blockbound} give \eqref{eq:target}
at every finite place.
\end{corollary}
\begin{proof}
Gan \cite[Theorem~7.2]{Gan} constructs, under this hypothesis,
an automorphic representation of $\GL_8$ with the adjoint Satake
class at each unramified finite place of $\pi$. By exactness of
hyperspecial invariants in unramified induction, passage to the
cuspidal support preserves these classes, so the degree estimate
applies at every such place.

At a ramified place with positive exponent, a tower of cyclic
extensions of prime degree trivializes the restrictions of the
characters in \eqref{eq:pair} to inertia. Since the discrete series component
has exponent zero, it occurs at a different place. We may
therefore realize the steps globally as in
Section~\ref{sec:descent} while keeping that place split. Cyclic base change restricts the
local Weil parameters and preserves these real exponents
\cite[Theorem~4]{HenAI}. At each step loss of cuspidality would
give a nontrivial self-twist \cite{AC}, contradicting the
positive exponent by Remark~\ref{rem:selftwist}. The top
representation is thus cuspidal and has both the required
unramified component and a discrete series component. The
unramified estimate descends unchanged.
\end{proof}

\section{Regular elliptic comparison}\label{sec:trial}

In Sections~\ref{sec:trial}--\ref{sec:arch} we work over a totally
imaginary field $F$, with $\pi$ and the finite set $D$ as in
Theorem~\ref{thm:compare}. Twisted endoscopy for triality on
$G=\PG_8$ produces three split elliptic endoscopic groups:
$\SL_3$, $G_2$, and $\SO_4$. Because $\SO_4$ also appears as an ordinary elliptic endoscopic group
of $G_2$ with the same coefficient $1/2$ and matching transfer
factors, eliminating the stable distribution of $G_2$
cancels the $\SO_4$ contributions on the geometric side,
leaving a comparison of ordinary automorphic kernels on $\PG_8$,
$\SL_3$, $G_2$, and $\PGL_3$ before any spectral analysis begins.

\subsection{Endoscopic data and tori}
Let $G=\PG_8$ with its pinned automorphism $\theta$ of order
three. Its dual group $\wh G=\Spin_8(\C)$ has the eight-dimensional
vector representation $r_\mathrm{vec}$ factoring through $\SO_8(\C)$.
We describe Gan's elliptic data \cite[Sec.~3]{Gan} for $G\theta$
with trivial twisting character and compute the induced maps of
tori. All the endoscopic groups are split. Under the dual inclusions
$\xi_i:\wh H_i\hookrightarrow\wh G$ the restrictions of $r_\mathrm{vec}$ are
\begin{equation}\label{eq:emb}
\begin{array}{c|c|l}
 H_1=\SL_3 &\wh H_1=\PGL_3(\C)& r_\mathrm{vec}\circ\xi_1=\Ad\\
 H_2=G_2   &\wh H_2=G_2(\C)&r_\mathrm{vec}\circ\xi_2=\one\oplus\Std_7\\
 H_3=\SO_4 &\wh H_3=\SO_4(\C)&r_{\mathrm{vec}}\circ\xi_3=\one\oplus\Std_4\oplus\wedge^2_+.
\end{array}
\end{equation}
Here $\Std_d$ denotes the standard representation of dimension
$d$, and $\wedge^2_+$ is the adjoint representation of one
factor of the cover $\SL_2\times\SL_2$. Interchanging the
factors exchanges the two choices.

To determine the integral lattices, let $T$ be the pinned torus
of $G$. On the dual torus $\wh T$ we use the simple coroots of
$\wh G=\Spin_8(\C)$ (that is, the simple roots
$\alpha_0,\alpha_1,\alpha_2,\alpha_3$ of $G$, with the central
node numbered $0$) as a $\Z$-basis of $X_*(\wh T)=X^*(T)$.
The fixed torus of dual triality $\wh\theta$ is connected and
has coordinates $s(u,t)=(u,t,t,t)$. For a pinned automorphism
of a simply connected semisimple group, each semisimple class
in the corresponding coset meets the fixed torus times the
automorphism and has connected centralizer
\cite[Sec.~1.1]{KSh}. We take representatives $s\wh\theta$
with $s=s(u,t)$. The map $1-\wh\theta$ is bijective
on $Z(\wh G)$ since triality permutes the three nonidentity
elements. If an element conjugates $s\wh\theta$ to a central
multiple, multiplying the conjugator by a suitable central
element puts it in the centralizer. For the trivial cocycle
the Weil action on the centralizer is inner, so the endoscopic
group is split.
Ellipticity requires that the roots span a plane.

A pair $(x,y)\in\Z^2$ designates the character $s(u,t)\mapsto u^x t^y$
of $(\wh T)^{\wh\theta}$; under duality, the same pair records the
evaluation of a cocharacter of $T/(1-\theta)T$ on the $\Z$-basis
$(\alpha_0,\alpha_1+\alpha_2+\alpha_3)$ of $X^*(T)^\theta$. In
these coordinates, write $\alpha=(-1,2)$ and $\beta=(2,-3)$. The
restricted positive roots of $\wh G$ of type $D_4$ are the
positive roots of $\wh G^{\wh\theta}=G_2(\C)$, with $\alpha$ short
and $\beta$ long. These are the simple coroots of $H_2$.
A long root
contributes a fixed line when its value at $s$ is one. For
a short root triality permutes three root spaces cyclically,
so the cube of the root value must be one. The conditions are
\[
\begin{array}{c|c@{\qquad}c|c}
 \beta&t^3=u^2 &\alpha&t^6=u^3\\
 3\alpha+\beta&t^3=u&\alpha+\beta&t^3=u^3\\
 3\alpha+2\beta&u=1&2\alpha+\beta&t^3=1.
\end{array}
\]
If two long roots occur, all roots occur. If exactly one long
root occurs, the fixed Weyl group lets us take $u=1$, and a
short root then requires $t^3=-1$. In the absence of long roots,
two short roots force $t^3=u^3=1$. Multiplying $t$ by a cube
root of unity amounts to twisted conjugation, and the two
primitive choices of $u$ at $t=1$ are Weyl conjugate.
The representatives for $H_1,H_2,H_3$ are therefore
$(\zeta,1),(1,1),(1,-1)$ with $\zeta$ a primitive cube root,
with simple systems $(\alpha,\alpha+\beta)$, $(\alpha,\beta)$,
and $(\alpha,3\alpha+2\beta)$, respectively. Their absolute
determinants in the common character lattice are $1,1,2$, with
both roots primitive in the last case, which determines the
isogeny types in \eqref{eq:emb}; restricting the vector weights
gives zero twice and the six short roots, yielding the branching
rules above.
On the original groups the map of tori is
\begin{equation}\label{eq:eta}
 \eta_i:T\longrightarrow T/(1-\theta)T\simeq T_i,\qquad T_i=T_{H_i}.
\end{equation}
Since the simple roots form a permuted basis of the character
lattice of $T$, the quotient is split and the quotient map is
surjective on local points and on integral units. Restricting
$\eta_i$ to $T^\theta$ gives an isogeny of degree three.
The quotient map determines the unit parts in orbital integrals,
whereas the isogeny enters the comparison of measures.

In ordinary endoscopy for $G_2$ the proper elliptic groups are
$H_3=\SO_4$ and $H_4=\PGL_3$, both split. Centralizers in the
dual group are connected, and the nonidentity vertices of the
closed alcove give the orthogonal pair of roots and the long
$A_2$, respectively, whose root lattice has index three in
the character lattice. The corresponding restrictions of
$r_\mathrm{vec}\circ\xi_2$ are the last entry of \eqref{eq:emb} and
\begin{equation}\label{eq:pgl}
            \one^{\oplus 2}\oplus\Std_3\oplus\Std_3^\vee .
\end{equation}
There is no proper elliptic datum for $\PGL_3$ since centralizers
in $\SL_3(\C)$ are connected and each proper centralizer has
positive-dimensional center.

\subsection{The regular elliptic identity}
For each of these groups $J$ we give
$[J]=J(F)\backslash J(\A_F)$ Tamagawa measure. Let $\tw=\theta$
for $J=G$ and $\tw=1$ otherwise. We identify a function on the
coset with the corresponding function on $J(\A_F)$.
With $U_\tw\phi(x)=\phi(\tw^{-1}x)$ and $R$ the right regular
action, the kernel of $R(f)U_\tw$ is
\begin{equation}\label{eq:kernel}
 K_f(x,y)=\sum_{\gamma\in J(F)}f(x^{-1}\gamma\tw(y)).
\end{equation}
Let $\TE_J(f)$ be the integral over $[J]$ of the diagonal of
\eqref{eq:kernel}, with the sum restricted to strongly
$\tw$-regular semisimple elliptic elements. Strong regularity
means that the twisted centralizer is abelian, and ellipticity
means here that its identity component is anisotropic over $F$.
Matching preserves ellipticity since the tori in a matching
diagram are isogenous.

\smallskip
\noindent\emph{The Kottwitz--Shelstad formula.}
For matching functions on the elliptic endoscopic groups, the
regular elliptic identity of Kottwitz and Shelstad
\cite[Secs.~6.1, 7.3 and (7.4.4)]{KSh} reads
\begin{equation}\label{eq:ksh}
 \TE_J(f)=\sum_{J'}\iota(J,\tw,J')\ST_{J'}(f^{J'}).
\end{equation}
The sum runs over equivalence classes of elliptic data for the
trivial twisting character. In the untwisted parametrization
described below, $\ST_{J'}$ is the sum of stable elliptic orbital integrals
multiplied by the Tamagawa number $\tau(J')$
\cite[p.~115]{KSh}. Only classes strongly regular in the source group enter this sum. The support of our auxiliary test at one
finite place forces every contributing class to be strongly
regular even in the first source group of a chain. In ordinary
endoscopy the identity datum contributes $\ST_J(f)$ with
coefficient one. We solve for this term to compare the ordinary
automorphic kernels.

\smallskip
\noindent\emph{Auxiliary extensions.}
For a split target $H$, let $p_H:H^+\to H$ be a $z$-extension
with kernel $Z_1$. Since $\SL_3$ and $G_2$ have simply connected
derived groups, we take the identity extension in these two cases.
For the remaining targets we use
\begin{equation}\label{eq:zextensions}
\begin{aligned}
 \mathrm{GSpin}_4
   &=\{(A,B)\in\GL_2\times\GL_2:\det A=\det B\}
                    \longrightarrow\SO_4,\\
 &\hspace{33mm}\GL_3\longrightarrow\PGL_3.
\end{aligned}
\end{equation}
In the first line the action $X\mapsto AXB^{-1}$ preserves
the split quadratic form $\det X$ and has the common scalars as
kernel. In both lines $Z_1\simeq\mathbb G_m$ and the derived
group upstairs is simply connected. Hilbert's Theorem~90 gives
surjectivity on rational and local points. With the product
Weil sections the embedding into $\,{}^LH^+$ is the inclusion
on dual groups and the identity on the Weil factor. The section
projects trivially to $\wh Z_1$, so the auxiliary character of
\cite[Sec.~2.2]{KSh} is trivial.

In \cite[Secs.~2.2 and~7.3]{KSh} the endoscopic group $H$ and
its $z$-extension $H^+$ are untwisted groups, and a test function
$f_H$ on $H(\A_F)$ pulls back via $p_H$ to a function on
$H^+(\A_F)$ compactly supported modulo $Z_1(\A_F)$. When comparing
with \cite[Ch.~I]{MW1}, where the target is viewed as a trivial
twisted space $H^+\gamma_0^+$ centered at a rational lift
$\gamma_0^+\in H^+(F)$ of a matching base point $\gamma_0\in H(F)$
(analogous to the source base-point change in
\cite[Secs.~5.4--5.5]{KSh}), the induced automorphism is
$\tau_0=\operatorname{Int}(\gamma_0^+)$ and the translated pullback
is $f^+(x)=f_H(p_H(x\gamma_0^+))$, since
\[
   (h^{-1}x\tau_0(h))\gamma_0^+=h^{-1}(x\gamma_0^+)h.
\]
The map $x\mapsto x\gamma_0^+$ identifies the twisted orbital
integrals with ordinary ones on $H^+$. It carries the right action
$x\mapsto x\tau_0(h)$ to right multiplication by $h$. For a fixed strongly regular $\gamma\in H(k)$
and rational lift $\gamma^+$, let $T_H^+=p_H^{-1}(T_H)$,
where $T_H=Z_H(\gamma)$. In the present central extensions
$T_H^+$ is the centralizer of $\gamma^+$. Hilbert 90 makes both
$H^+(k)\to H(k)$ and $T_H^+(k)\to T_H(k)$ surjective, hence
induces a bijection of the quotient spaces. If $h$ is a stable
conjugator, then $h^{-1}\sigma(h)\in T_H$; for a lift $\widetilde h$
we have $\widetilde h^{-1}\sigma(\widetilde h)\in T_H^+$, which
centralizes $\gamma^+$. Thus the conjugate lift is rational, giving
the correspondence of rational classes in the fixed stable class.
Normalize quotient measures by integration in stages from the
same Haar measure on $Z_1$ and the chosen measures on $H$ and
$T_H$; the orbital-integral measures then agree.
Under the untwisting map $x\mapsto x\gamma_0^+$, the inverse
image of the pinned hyperspecial subgroup $K^+$ is
$K^+(\gamma_0^+)^{-1}$ in the $x$-coordinate; we do not assume
$\gamma_0^+\in K^+$.

\smallskip
\noindent\emph{Absolute transfer factors.}
We compare the discriminant-free part
$\Delta^*:=\Delta'_0/\Delta_{\mathrm{IV}}$ of the corrected
Kottwitz--Shelstad factor entering \eqref{eq:ksh} with the
normalized factor $\Delta_1=\Delta_{\mathrm{II}}\Delta_{\mathrm{imp}}$
of \cite[I.6.3]{MW1}, used in the unweighted twisted fundamental
lemma \cite{LMW,LWfl}. Thus the required identity is
$\Delta_1=\Delta^*$; in particular, $\Delta'_0$ itself is not
$\Delta_{\mathrm{imp}}$.
We use the classical Langlands pairing on tori. With the
notation of \cite[Secs.~4.2--4.5 and~5.3]{KSh} our pinned
factor is
\begin{equation}\label{eq:deltaprime}
 \Delta'_0=(\Delta_\mathrm{I}^\mathrm{new}\Delta_\mathrm{III})^{-1}
                 \Delta_\mathrm{II}\Delta_\mathrm{IV},\qquad
 \Delta^*=\Delta'_0/\Delta_\mathrm{IV}.
\end{equation}
With this convention \cite[Secs.~4.3, 5.4 and (5.5.2)]{Signs},
Whittaker normalization gives the same factor. The two pinned
torus modules in the local epsilon factor are trivial of the
same dimension, so their virtual difference vanishes.
All restricted roots have type $R_1$ in the sense of
\cite[Sec.~1.3]{KSh}, since triality has a reduced restricted
root system and the other arrows are ordinary.

By \cite[Proposition~3.5.2(2)]{Signs}, the ratio
$\Delta_\mathrm{I}^\mathrm{new}/\Delta_\mathrm{I}$ is a product
of quadratic sign characters indexed by symmetric Galois orbits
of restricted roots of type $R_3$ coming from $H$. The
restricted root system of triality is reduced,
so it has no roots of type $R_3$. Hence
$\Delta_\mathrm{I}^\mathrm{new}=\Delta_\mathrm{I}$.

For two conjugacy classes in a local stable class with invariant
$e$, the ratio of the second factor to the first is
$\langle e,\kappa\rangle^{-1}$, where $\kappa$ is the endoscopic
character. The change of conjugating cocycle enters the inverted
pairing in \eqref{eq:deltaprime}
\cite[Lemma~5.3.A and Theorem~5.1.D]{KSh}.
Accordingly the $\kappa$-orbital integral has weight
$\langle e,\kappa\rangle^{-1}$, and the adelic factor is
$\langle\operatorname{obs}(\delta),\kappa\rangle^{-1}$
in the notation of \cite[Corollary~7.3.B]{KSh}. For the
trivial twisting character, simultaneous inversion permutes the
characters in the finite Fourier expansion and preserves their
orthogonality, leaving the coefficients in \eqref{eq:ksh}
unchanged under the sign convention of \cite[Sec.~5.4]{Signs}.

\smallskip
\noindent\emph{An elliptic base point.}
To verify that the pinned factor \eqref{eq:deltaprime} already
carries global scalar $+1$ on each proper split arrow, we
evaluate it at an elliptic base point as in \cite[Sec.~7.3]{KSh}. For a twisted
arrow we use the isogeny from $T^\theta$, a maximal torus of
$(G^\theta)^\circ=G_2$, to $T_i$ in \eqref{eq:eta}. For an
ordinary arrow we use the isomorphism from a maximal torus of
$G_2$ to the endoscopic torus. Both maps are equivariant for
the endoscopic Weyl group, so we can twist the two tori by the
same cyclic Galois action, a three-cycle for type $A_2$ and
$-1$ otherwise. To obtain the cyclic extension, we take a
cyclotomic field of prime conductor unramified in $F$ and
congruent to one modulo the required degree, and compose its
subfield of that degree with the base field. The Galois action
fixes no nonzero rational cocharacter, so both tori are
anisotropic.

We choose a rational point of the first torus and take its image
in the second. The norm from a splitting field shows that the
rational points of a torus over $F$ are Zariski dense. Raising
to a fixed power clears denominators on cocharacters and lifts
the map equivariantly to the simply connected cover of the
target. We may therefore avoid all root and Weyl stabilizer
loci on these tori, also for the cube of the source point in
the twisted case. The resulting geometric classes are Galois
invariant. By Steinberg's rationality theorem
\cite[Theorem~1.7]{St}, such regular classes on the split
simply connected groups have rational representatives.
Projection to the target gives a pair $(x\tw,\gamma_0)$
with $x\in G_2(F)$. In the twisted case the conjugators on
the source lie in $G_2$ and commute with $\theta$. Regularity
recovers the prescribed Weyl action on both tori.

For this pair let $T_x=Z_J(x)^\circ$ be the untwisted connected
centralizer of $x$ in $J$, and let $T_H=Z_H(\gamma_0)^\circ$.
In the twisted case $x\in G_2(F)$ commutes with $\theta$ and
$(x\theta)^3=x^3$ is regular in $G$, so $T_x$ is a $\theta$-stable
maximal torus of $G$ whose $\theta$-fixed subgroup
$T_x^\theta=Z_{G_2}(x)^\circ$ is the twisted centralizer of $x\theta$.
Since the Weyl actions agree, transporting the pinned diagram gives an
$F$-rational map $T_x\to T_H$ factoring through $T_x/(1-\theta)T_x$ when
$\tw=\theta$.
Write $T_x^+=T_x\times_{T_H}p_H^{-1}(T_H)$. In the construction
of \cite[p.~63]{KSh} we can take the conjugator to be $1$,
so $(1,(x,\gamma_0^+))$ represents the absolute invariant for
the complex $T_{x,\mathrm{sc}}\xrightarrow{1-\tw}T_x^+$, where
$T_{x,\mathrm{sc}}$ is the torus over $T_x$ in the simply connected cover.

We localize a single choice of global $a$- and $\chi$-data.
The splitting pairings have product one by reciprocity for the
global splitting class. The factors in $\Delta_{\mathrm{II}}$ are
values of idele class characters on principal ideles, and the
discriminants in $\Delta_{\mathrm{IV}}$ satisfy the product formula
\cite[pp.~109--110]{KSh}.

For the remaining factor, the two admissible torus embeddings
in \cite[pp.~44--45]{KSh} localize compatibly by
\cite[Sec.~2.6.5]{LS}, so the cocycle $a_{T_x}^{-1}$ in $\wh{T_x^+}$
comparing them is global. Pairing it with
$(1,(x,\gamma_0^+))$ evaluates the corresponding torus
character at $(x,\gamma_0^+)_v$ by \cite[(A.3.13)]{KSh},
with the classical pairing as in \cite[Sec.~4.3]{Signs}.
Global reciprocity for tori gives product one on this rational
point. Combining the four factors, we obtain
\[
 \prod_v\Delta'_{0,v}(\gamma_0^+,x)=1.
\]
Since a rational source has trivial obstruction, this product
identifies the adelic normalization of \cite[Sec.~7.3]{KSh};
ratios of the absolute factors give the relative factors by
\cite[Lemma~5.3.A]{KSh}. Independently, the split calculation
in Section~\ref{sec:cancel} gives $\Delta^*_v=1$ on matching
pairs in the pinned split tori.

\smallskip
\noindent\emph{Comparison with the unramified factors.}
The convention of \cite[I.6.3]{MW1} places the discriminants
in the orbital integrals. We verify that the remaining factor
is $\Delta^*$ in \eqref{eq:deltaprime}. Both possible source groups
$J$ of the proper split arrows are adjoint, so $\wh J$ is
simply connected. In a local admissible diagram over
$k=F_v$ write $\delta^*=g\delta\tw(g)^{-1}\in T_x$ as in
\cite[p.~63]{KSh}, with $g\in J_{\mathrm{sc}}(\bar k)$ and $T_x$
the local $\tw$-stable torus of the diagram, so the source
maximal torus $T_{\mathrm{src}}=g^{-1}T_xg$ is preserved by
$\operatorname{Int}(\delta)\circ\tw$. Let
$h\in J_{\mathrm{sc}}^{\tw}(\bar k)$ carry the pinned pair of $J$
to the $\tw$-stable pair on $T_x$, and transport the pinning
by $g^{-1}h$ to an $(\operatorname{Int}(\delta)\circ\tw)$-stable
pair on $T_{\mathrm{src}}$. For $\sigma\in\Gal(\bar k/k)$ put
$v_0(\sigma)=g\sigma(g)^{-1}\in T_{x,\mathrm{sc}}(\bar k)$. In the
notation of \cite[I.2.2]{MW1}, let
$u_{\mathcal E}(\sigma)=(g^{-1}h)\sigma(g^{-1}h)^{-1}$ be the
pinning-transport cochain, $\omega_T(\sigma)$ the Galois action
on $T_{\mathrm{src}}$ relative to the transported Borel, and
$n_{\mathcal E}(\omega_T(\sigma)),r_T(\sigma)$ the transported
Tits Weyl lifts and $a$-data coroot cochain on $T_{\mathrm{src}}$
(corresponding to the pinned representatives $n_0$ and pinned
$a$-data cochain $r_0$). Conjugating the total splitting cochain
$V_T=r_T n_{\mathcal E}(\omega_T)u_{\mathcal E}$ of
\cite[I.2.2]{MW1} back by $g$ gives
\begin{equation}\label{eq:splcochain}
  g V_T(\sigma)g^{-1}
    =\underbrace{h\,r_0(\sigma)n_0(\omega_T(\sigma))
                   \sigma(h)^{-1}}_{t_{\mathrm{spl}}(\sigma)}
                  v_0(\sigma)^{-1},
\end{equation}
where the factor $t_{\mathrm{spl}}(\sigma)$ in braces is the splitting
cocycle of \cite[Sec.~4.2]{KSh}. Choose $e=g^{-1}\tw g$ in the
transported pinned twisted space of \cite[I.6.3]{MW1}; then
$\delta\tw=(g^{-1}\delta^*g)e$. Hence after transport by $g$ the
MW second coordinate is $\delta^*\in T_x$, the projection of
$(\delta^*,\gamma_1)$ in $T_x^+=T_x\times_{T_H}p_H^{-1}(T_H)$,
where $T_H$ is the matching target torus and $\gamma_1$ is the chosen
lift of the matching element.

On the dual side the product Weil sections trivialize the central
cochains $g_{\mathrm{sc}}(w),z(w),\zeta_1(w)$ of
\cite[I.6.3]{MW1}, with $g_{\mathrm{sc}}(w)=1$; the two normalized character factors in $\Delta_{\mathrm{imp}}$ are therefore also one. This is distinct
from the lift used to compare admissible torus embeddings. Let
$j_H:{}^LT_H\to{}^LH$ be the Langlands--Shelstad torus embedding,
let $\mathcal H$ be the endoscopic extension of
\cite[pp.~44--45]{KSh}, let $b:{}^LH\to\mathcal H$ be its
product-section isomorphism, and let
$\xi_{H^+}:\mathcal H\to{}^LH^+$ be the auxiliary embedding.
Our product-section choices give $\xi_{H^+}b=j_+$, the natural
inclusion $j_+:{}^LH\to{}^LH^+$. Choose
$u(w)=b(j_H(1\rtimes w))$. For the induced auxiliary torus
embedding $j_{H^+}$,
\[
 j_{H^+}(1\rtimes w)=j_+j_H(1\rtimes w)=\xi_{H^+}(u(w)),
\]
so the defining relation of \cite[p.~45]{KSh} gives $t_1(w)=1$
even when $T_H$ is nonsplit. The ratio $t(w)$ of the $\chi$-data
admissible torus embeddings for $J$ and $H$ \cite[Sec.~2.6]{LS} is
\[
 t(w)=\wh r_T(w)\wh n(\omega_T(w))
           \wh n_H(\omega_{T,H}(w))^{-1}\wh r_{T,H}(w)^{-1},
\]
where $\omega_T(w),\omega_{T,H}(w)$ are the dual Weyl actions,
$\wh n,\wh n_H$ are the pinned Tits lifts, and
$\wh r_T,\wh r_{T,H}$ are the gauge cochains from the common
$\chi$-data. The comparison is made separately in the reference
fixed-group root system and in the actual target root system, each
with its own pinning. The inclusion of the dual target in the
auxiliary dual group identifies the corresponding root groups,
coroot maps and pinned simple-reflection lifts. Use the same Weil
coset representatives and $\chi$-data in these identifications.
For an asymmetric pair $(\mathcal O,-\mathcal O)$, choose the
initial gauge positive on $\mathcal O$ and negative on $-\mathcal O$.
The gauge-change formula of \cite[Sec.~2.4]{LS} contributes
\[
 \prod_{\substack{\beta\in\mathcal O,\;\beta>0\\
                         w^{-1}\beta<0}}\beta^\vee(-1),
\]
while its other product is empty; together with the orbit product
of \cite[Sec.~2.5]{LS}, this is precisely the asymmetric formula
of \cite[I.2.2, p.~25]{MW1}. For a symmetric orbit choose $w_i$
with $w_i^{-1}\alpha$ running through the positive roots, and
choose $w_0$ with $w_0^{-1}\alpha=-\alpha$. Taking
$a_0=1$, $a_1=w_0$ (the representatives $v_0,v_1$ of
\cite[Sec.~2.5]{LS}) and $w_{-i}=w_0w_i$
leaves the positive-root gauge unchanged and gives the symmetric
formula of \cite[I.2.2, p.~25]{MW1}. The target coroots and Tits
lifts are projected from its simply connected cover; no root
vectors of the actual target are identified with those of the
reference fixed group.
The class of $(1,t(w)^{-1})$ is the dual cocycle $a_{T_x}(w)$ of
\cite[Sec.~4.4]{KSh}, so the dual cochain of \cite[I.6.3]{MW1}
maps to $a_{T_x}^{-1}$. The KS absolute complex with target $T_x^+$
is projected to the MW complex with target $T_x$ by
\[
\begin{array}{ccc}
T_{x,\mathrm{sc}}&\xrightarrow{1-\tw}&T_x^+\\
\Vert&&\downarrow\scriptstyle p\\
T_{x,\mathrm{sc}}&\xrightarrow{1-\tw}&T_x.
\end{array}
\]
With the same transport element $h$ and inherited $a$-data,
\cite[Lemma~3.5.1 and Proposition~3.5.2(1)]{Signs} identify
$t_{\mathrm{spl}}$ in \eqref{eq:splcochain} with the splitting
cocycle of the fixed group. There are no type $R_3$ corrections,
and each fixed-group coroot is the sum of the corresponding source
coroots. Put $S=(T_{x,\mathrm{sc}})^\tw$; it is connected because
triality permutes the three outer fundamental weights and fixes
the central one. The inclusion $S\hookrightarrow T_{x,\mathrm{sc}}$
gives $[S\to1]\to[T_{x,\mathrm{sc}}\xrightarrow{1-\tw}T_x]$.
Write $A_{\mathrm{MW}}=(t,s_{\mathrm{ad}})$ for the dual class
of \cite[I.6.3]{MW1}, and $s_{T_x}$ for its transported endoscopic
coordinate in $\widehat{T_{x,\mathrm{sc}}}$. On the dual fixed torus
this coordinate projects to the invariant image $s_{T,\tw}$ in
$\widehat S$ by \cite[Lemma~4.2.A]{KSh}.
Functoriality and \cite[(A.3.14)]{KSh} give
\[
 \langle(t_{\mathrm{spl}},1),A_{\mathrm{MW}}\rangle
   =\langle[t_{\mathrm{spl}}],s_{T,\tw}\rangle_{\mathrm{TN}}
   =\Delta_\mathrm{I},
\]
where the last pairing is Tate--Nakayama. Under the projection
$p$, the primal MW class is $(t_{\mathrm{spl}},1)p_*x_{\mathrm{KS}}$,
where $x_{\mathrm{KS}}=(v_0^{-1},(\delta^*,\gamma_1))$.
The dual map sends $A_{\mathrm{MW}}$ to the KS class
$(a_{T_x}^{-1},s_{T_x})$. Thus functoriality identifies the remaining
pairing with $\Delta_{\mathrm{III}}$ by \cite[Sec.~5.3]{KSh}.
We use the classical torus-character
pairing of \cite[Sec.~4.3]{Signs}; with this convention the
expression in \cite[(A.3.13)]{KSh} has the positive classical
exponent, as in \cite[I.2.5, p.~31]{MW1}. Thus the inverse in
$\Delta_{\mathrm{imp}}$ is applied once to the assembled product:
$\Delta_{\mathrm{imp}}=(\Delta_\mathrm{I}\Delta_\mathrm{III})^{-1}$.
For type $R_1$ roots the two $\Delta_{\mathrm{II}}$ formulas agree
orbit by orbit by \cite[Lemma~4.3.A, (4.3.2)]{KSh} and
\cite[I.2.2]{MW1}. Consequently
\[
 \Delta_1=\Delta_\mathrm{II}\Delta_{\mathrm{imp}}
 = (\Delta_\mathrm{I}\Delta_\mathrm{III})^{-1}
      \Delta_\mathrm{II}
 =\Delta^*=\frac{\Delta'_0}{\Delta_\mathrm{IV}}.
\]

\smallskip
\noindent\emph{Measures and transfer of tests.}
For $V=\Lie(T_x)$ write $V_0=V^\tw$ for the invariants and
$V_1=V/(1-\tw)V$ for the coinvariants. The measures
of \cite[Sec.~5.5, p.~71]{KSh} correspond by the determinant
line of the exact sequence
\[
  0\longrightarrow V_0\longrightarrow V
    \xrightarrow{1-\tw} V\longrightarrow V_1\longrightarrow0.
\]
Put $d_v=|\det(1-\tw\mid V/V_0)|_v$. In a basis adapted to
$V=V_0\oplus(1-\tw)V$, the pullback of the target density along
$V_0\to V_1$ is $d_v$ times the source density. Passing to
measures that correspond locally under the isogeny of
\cite[I.2.4]{MW1} therefore multiplies the source centralizer
measure by $d_v$. The component index is one since the
permutation basis in \eqref{eq:eta} gives a connected fixed
torus. The full source discriminant contributes $d_v^{1/2}$
beyond the root determinant of \cite[Sec.~4.5]{KSh}.
Including the prefactor of \cite[I.2.4]{MW1}, the net
multiplier on every matching torus is
$d_v^{1/2}d_v^{1/2}d_v^{-1}=1$. In triality $d_v=|3|_v$,
and in the ordinary case $d_v=1$. Throughout we use the measures
induced by the determinant line and include the full square
roots of the discriminants in the orbital integrals. In the
global sum take local factors of the target centralizer's
Tamagawa measure and the compatible source measures of
\cite[Lemma~7.3.C]{KSh}. The product of the local discriminant
normalizations of each rational regular class is one.

When rescaling a group measure we multiply the test function
by the reciprocal factor, so the two changes cancel in the
diagonal integral. The order formula for split semisimple
groups over finite fields gives absolute convergence of the
product of rescaling factors for hyperspecial volume one at
almost all places.

At a spherical finite place the unweighted twisted fundamental lemma
(reduced to the Lie algebra fundamental lemma \cite{Ngo} via
\cite{Wal08} and established in full generality in
\cite[Sec.~2.8, Theorem~2]{LMW}, \cite[Secs.~1.1 and~2.2]{LWfl})
gives matching orbital integrals by restriction of the normalized
Satake transform, in every residue characteristic. We may choose
the pinned hyperspecial subgroup on each target since transport
by the adjoint group preserves stable orbital integrals and the
corresponding Satake parametrization \cite[Sec.~2.6]{LMW}.
For the split unramified data the spherical transfer is on $H$
itself \cite[I.6.3]{MW1}; by the auxiliary-data comparison
\cite[I.2.5]{MW1}, its pullback to $H^+$ has matching stable
orbital integrals, since the comparison character is trivial
for the product Weil sections and the pinned split matching
pair fixes the scalar to one. The compatible hyperspecial
subgroups surject under $p_H$, since $H^1(\fO_v,\mathbb G_m)=0$.
At a complex place a smooth compactly supported $K$-finite
function has a smooth compactly supported $K$-finite transfer
by \cite[IV.3.4, Corollary~(i), and IV.3.5--3.6]{MW1}, applied
by restriction of scalars. Section~\ref{sec:iw} constructs
the tests at the remaining finite places.

\subsection{Cancellation of the \texorpdfstring{$\SO_4$}{SO\_4} terms}\label{sec:cancel}
We first compute the coefficients in \eqref{eq:ksh} for
Tamagawa measures. By \cite[Lemma~6.4.B and (7.4.4)]{KSh}
the coefficient is $a_J/(\lambda\tau(J'))$, where $\lambda$
is the order of the outer automorphism group of the datum.
For ordinary endoscopy $a_J=\tau(J)$, whereas in triality
$a_G=1$. Indeed, $Z=Z(\wh G)$
has order four and $Z_\theta:=Z\cap(\wh T^{\wh\theta})^\circ=1$
since triality permutes the three nonidentity central elements.
For $\Gamma=\Gal(\bar F/F)$ the quotient of component orders
$|\pi_0(Z^\Gamma)|/|\pi_0((Z/Z_\theta)^\Gamma)|$ is therefore
one, as is the component factor from
$Z_\theta\cap (Z^\Gamma)^\circ$. The local-global kernel for
a finite constant center is trivial by Chebotarev. The same
formula gives
\[
     (\tau(H_1),\tau(H_2),\tau(H_3),\tau(H_4))=(1,1,2,3)
\]
from the orders of the dual centers. For the three twisted
data we recover $\lambda=1$ as in \cite[Proposition~3.2]{Gan}.
Multiplying an element centralizing $s\wh\theta$ modulo $Z$
by a suitable element of $Z$ makes it centralize the twisted
element itself, so it acts by an inner automorphism. For the
two proper data of $G_2$ the dual source group has trivial center
and connected centralizers, again giving $\lambda=1$.
Inversion moves the distinguished element of order three,
so it contributes nothing to the stabilizer.

For $1\le i\le3$ let $f_i$ denote the direct transfer to $H_i$.
We write $f_{23},f_4$ for the transfers of $f_2$ to $H_3,H_4$,
respectively. With these coefficients \eqref{eq:ksh} gives
\begin{align}
 \TE_G(f)&=\ST_{H_1}(f_1)+\ST_{H_2}(f_2)
                       +\tfrac12\ST_{H_3}(f_3),\label{eq:coeff1}\\
 \TE_{H_2}(f_2)&=\ST_{H_2}(f_2)+\tfrac12\ST_{H_3}(f_{23})
                       +\tfrac13\ST_{H_4}(f_4).\label{eq:coeff2}
\end{align}
To cancel the two orthogonal terms we prove, for our tests,
\begin{equation}\label{eq:so4}
                     \ST_{H_3}(f_3)=\ST_{H_3}(f_{23}).
\end{equation}
We compare the stable orbital integrals directly for each
local test function. For a matching pair on the pinned split
tori, the splitting and conjugating cocycles are trivial.
We may take trivial $\chi$-data on the split roots, and
the product Weil sections agree. In the conventions of
\cite{KSh,Signs} the pairing inverted in \eqref{eq:deltaprime}
is therefore one. The phase is $+1$ for each arrow at the
split base point.

At $s_3=s(1,-1)$ the fixed root lines come from
$\alpha,3\alpha+2\beta$ and their negatives, and $s_3$ acts
trivially on these lines. Equivalently, since $s_3$ and
$\wh\theta$ commute and have coprime orders, each is a power
of their product. Hence
\[
  Z_{\wh G}(s_3\wh\theta)=Z_{\wh G^{\wh\theta}}(s_3).
\]
The two inclusions of $\wh H_3$ thus coincide and have the
same product Weil section. At a spherical finite place the
restriction of the normalized Satake transform in two steps
gives the same polynomial as direct restriction, so the two
transfers agree as functions.

At an auxiliary finite place the transfer from $G$ to $H_2$
uses a single cocharacter since $W_{H_2}=W_G^\theta$.
Transferring from $H_2$ to $H_3$ then indexes the cocharacters
by the same cosets $W_{H_3}\backslash W_G^\theta$ as in the
direct transfer. Each coefficient is one on both paths by
Proposition~\ref{prop:iwtransfer}. The equality of the dual
inclusions also gives the same restricted polynomials in
Lemma~\ref{lem:insert}.

At a complex place a toral class strongly regular in both
source groups has a unique matching class in each. Since all tori
are split, only the discriminant ratios remain, and the
intermediate discriminant cancels in their product. For the measures,
the comparison from $G$ to $H_2$ uses the determinant line
of $1-\theta$ on $T$, and the comparison from $H_2$ to $H_3$
is the ordinary identification of tori. Their composite is
the direct comparison from $G$ to $H_3$. Thus at the complex
and auxiliary places the ratio of the direct factor to the
product along the two arrows is $+1$ on these matching classes.

The split support at one auxiliary place forces every rational
class contributing on either path to be strongly regular in
both source groups: the valuations have trivial Weyl stabilizers in
the respective source groups, by Lemma~\ref{lem:iw} and
Proposition~\ref{prop:iwtransfer}. Thus the geometric centralizers
are tori in both source groups over $F$ and at every completion. Combining
the local equalities gives \eqref{eq:so4}, and the terms for
$H_3$ cancel before any stabilization or spectral analysis of
that group.

\subsection{Elimination of toral data}\label{sec:killtori}
For $\SL_3$ the proper elliptic groups are tori split by cyclic
cubic fields. A connected proper centralizer in $\PGL_3(\C)$
has a positive-dimensional center fixed by the Weil action.
For the centralizer to be disconnected, a lift must be conjugate
to a nontrivial scalar multiple of itself. Its eigenvalues are
then $1,\zeta,\zeta^2$ up to a common scalar. The component
group acts cyclically, and a cyclic permutation matrix gives
a Weil section.

\begin{lemma}\label{lem:ramtor}
At a finite place ramified in the corresponding cubic field
every spherical test on $\SL_3$ has zero transfer to the torus.
\end{lemma}
\begin{proof}
Let $k$ be the local field and $E/k$ the totally ramified
extension. A regular matching element has the norm-one torus
of $E/k$ as its centralizer. By rational canonical form its
stable class is a single $\GL_3(k)$-orbit. The determinant of
the conjugator indexes the $\SL_3(k)$-orbits by
$k^\times/N_{E/k}E^\times$ since the centralizer upstairs is
$E^\times$. On these three classes the transfer factors vary
by the character of the endoscopic element up to inversion
\cite[Th.~5.1.D]{KSh}, \cite[Sec.~5.4]{Signs}. The character
is nontrivial since the fixed points in the dual diagonal torus
modulo scalars form a group of order three generated by the
class of $\diag(1,\zeta,\zeta^2)$ and the dual center is trivial
\cite[Theorem~1.2, (1.2.2)]{Kot}.

By local reciprocity and total ramification, units represent
all three determinant classes, so we may conjugate by diagonal
unit matrices. These matrices normalize the hyperspecial group
and centralize the split Cartan. By the Cartan decomposition
they preserve every spherical function.
With the centralizer measures transported by conjugation, the
ordinary orbital integrals are equal and the character sum
vanishes.
\end{proof}

We choose a nonempty finite set $\aux$ of finite places disjoint
from $D$, containing the nonspherical places of $\pi$ and, for
each everywhere unramified cyclic cubic extension of $F$, a
place nonsplit in that extension. Hermite--Minkowski and
Chebotarev permit this choice and we may enlarge $\aux$ later.
At each place of $\aux$ our functions, including their transfers,
are supported on regular split classes. A torus nonsplit at
such a place cannot match a class in the support, while a torus
ramified outside $\aux$ contributes zero by
Lemma~\ref{lem:ramtor}. These two cases exhaust the toral data
even when the spherical functions vary. At the other places on
these arrows, the local transfers exist by spherical or
archimedean transfer or by the split calculation of
Section~\ref{sec:iw} with trivial target Weyl group.

We obtain $\ST_{H_1}=\TE_{H_1}$ on our tests, and
$\ST_{H_4}=\TE_{H_4}$ since $H_4$ has no proper elliptic
data. Substitution in \eqref{eq:coeff1}--\eqref{eq:so4} yields
\begin{equation}\label{eq:geometry}
 \TE_G(f)=\TE_{H_1}(f_1)+\TE_{H_2}(f_2)-\tfrac13\TE_{H_4}(f_4).
\end{equation}
Linearity in matching tuples extends the identity to finite sums
of pure tensors. Since we keep functions together with their
group measures, the spherical unit for the chosen measure is
$\one_K/\vol(K)$.

\section{Iwahori translations and local matching}\label{sec:iw}

We construct the auxiliary local test functions as strictly
dominant translations in the Iwahori--Hecke algebra. Along a ray,
their twisted orbital integrals are constant on a single split
regular valuation orbit, their endoscopic transfers are finite
sums of translations, and their traces on admissible
representations are finite exponential sums in the step size $N$.

\subsection{Iwahori orbital integrals and transfer}
Let $k$ be a nonarchimedean completion with uniformizer $\varpi$,
ring of integers $\fO$ and residue cardinality $q$.
Let $\Iw$ be the Iwahori subgroup of $J(k)$ determined by
the pinning and the positive roots. For a strictly dominant
$\tw$-fixed integral cocharacter $L$ of $T_J$, put
$t_N=L(\varpi^N)$ and
\begin{equation}\label{eq:i}
 F_{J,L,N}=\frac{q^{-N\langle\rho_J,L\rangle}}{\vol(\Iw)}
                    \one_{\Iw t_N\Iw}\qquad(N=1,2,\ldots),
\end{equation}
where $2\rho_J$ is the sum of the positive roots.
For $G$ we regard the test as a function on $G\theta$.
Write $T_0=T_J(\fO)$.

\begin{lemma}\label{lem:iw}
Every element of the double coset in \eqref{eq:i} is
$\tw$-conjugate by $\Iw$ to $t_Nu$ for some $u\in T_0$.
The twisted centralizer of $t_Nu$ is $T_J^\tw$. Giving its
integral compact subgroup volume one, the normalized twisted
orbital integral there is
\begin{equation}\label{eq:oi}
 \left|\det(1-\tw\mid\Lie(T_J)/\Lie(T_J^\tw))\right|_k^{1/2}.
\end{equation}
In particular it is positive and independent of $N$ and $u$.
\end{lemma}

\begin{proof}
Let $d$ be the order of $\tw$. In the semidirect product, the
$d$-th power of $t_Nu\tw$ lies in $T_J$ with valuation $dNL$,
and is therefore regular with centralizer $T_J$ because $L$ lies
in the interior of a chamber. Any transporter between two such
twisted representatives must normalize $T_J$; since its Weyl
element fixes $L$ and is hence trivial, the transporter belongs
to $T_J$ (even over the algebraic closure), proving the
centralizer assertion. Over $k$, a transporter also has
$\tw$-invariant valuation and thus lies in $T_J^\tw(k)T_0$.

We show that the twisted conjugation map
\[
 ( \Iw\times T_0 )/T_0\longrightarrow\Iw t_N\Iw,\qquad
      (i,u)\longmapsto i^{-1}t_Nu\tw(i),
 \qquad a\cdot(i,u)=(ai,au\tw(a)^{-1})
\]
is an open embedding whose image has the full Iwahori--Matsumoto
volume, hence is a bijection; its Jacobian then yields the orbital
integral directly. The transporter calculation gives injectivity. We give $T_0$
mass one and use quotient measure. To compute the differential,
use the Iwahori factorization to write $i=aj$, with $a$ in the
compact torus and $j$ in the ordered product of the negative
and positive root subgroups of the Iwahori. Each orbit meets
the slice with first coordinate in this product exactly once.
Removing the torus factor translates the second coordinate by
$a^{-1}\tw(a)$, which preserves its measure. Thus the toral
differential after translation is the identity in the $u$
coordinate, even in residue characteristic three. On the
remaining directions the absolute determinant is
\begin{equation}\label{eq:jac}
 \left|\det(\tw-\Ad(t_Nu)^{-1}\mid\mathfrak j/\mathfrak t_J)\right|_k
          = q^{N\langle2\rho_J,L\rangle}.
\end{equation}
Here $\mathfrak j=\Lie(J)$ and $\mathfrak t_J=\Lie(T_J)$.
Because the product of the inverse root values has absolute
value greater than one on each positive root orbit and less than
one on each negative orbit, only the positive orbits contribute
to the power of $q$.
The quotient by $T_0$ uses the same torus measure in both
positions, so the calculation uses the same Haar measure
on $\Iw$ in the source and the target. Translation and
conjugation preserve these measures at a general point $i$.

The image is compact and open. By \eqref{eq:jac} its volume
is $q^{N\langle2\rho_J,L\rangle}\vol(\Iw)$, which equals the
volume of the double coset by the length formula \cite{IM}.
Any nonempty complement would be open and have positive measure,
so the map is onto. By the same transporter calculation, the
inverse image of the support under $x\mapsto x^{-1}t_Nu\tw(x)$
is $T_J^\tw(k)\Iw$. The orbital integral before normalization
is therefore $q^{-N\langle\rho_J,L\rangle}$. Pairing opposite
root orbits shows that the square root of the absolute
discriminant contributes $q^{N\langle\rho_J,L\rangle}$ times
\eqref{eq:oi}. In triality the torus factor $|3|_k^{1/2}$
comes from the discriminant alone, also when $k$ lies above $3$.
\end{proof}

\begin{proposition}\label{prop:iwtransfer}
Choose $L$ on $G$ so the image of each relevant Weyl
translate is regular in every group in \eqref{eq:geometry}.
For the transfer to $H_i$ take the cocharacters
\begin{equation}\label{eq:cochars}
        L'=\eta_i(wL),\qquad
        w\in W_{H_i}\backslash W_G^\theta ,
\end{equation}
using the induced map on cocharacters and representatives
giving dominant images. A transfer is the sum of the
$F_{H_i,L',N}$, with each coefficient one for the above
measures and split normalization. The
same rule holds on the subsequent split transfers from $G_2$,
using the ordinary Weyl quotient.
\end{proposition}

\begin{proof}
For a split toral representative on $G\theta$ the matching
invariant is the class of its image in $T/(1-\theta)T$ modulo
$W_G^\theta$ \cite[Sec.~3]{KSh}. We can read off the quotient
from the transporters in the lemma. Taking cubes shows that
a conjugation between our regular toral representatives
normalizes the torus. Its Weyl element is $\theta$-fixed.
Conversely, the braid relations give $\theta$-fixed pinned
representatives for such Weyl elements, and torus conjugation
accounts for precisely the changes by $(1-\theta)T$.

For the twisted class in Lemma~\ref{lem:iw} the invariant has
valuation $N\eta_i(L)$ and arbitrary unit part by
\eqref{eq:eta}. Since the stabilizer in $W_G^\theta$ is trivial,
the ordinary matching classes run through the disjoint valuation
orbits of \eqref{eq:cochars} with arbitrary unit parts. Each
stable class contains a unique conjugacy class over $k$ since
it has a split representative with split connected centralizer
and $H^1$ of a split torus vanishes. Every other strongly
regular stable class has zero transfer integral.

The measure comparison of \cite[Sec.~5.5]{KSh} identifies the
determinant lines of the fixed and quotient tori via
$1-\theta$ on the two copies of $\Lie(T)$. On the three outer
cocharacter coordinates the kernel is generated by $(1,1,1)$,
the cokernel map is summation, and the image is the full
zero-sum lattice. The sequence is therefore integral and
saturated, so it matches the measures giving both compact
subgroups mass one. Since \cite[Sec.~4.5]{KSh} includes only
the root determinant, the factor in \eqref{eq:oi} cancels
exactly. The conversion to the convention of \cite[I.2.4]{MW1}
is the measure comparison in Section~\ref{sec:trial}, with
$d_v=|3|_k$ in triality and $d_v=1$ for $\tw=1$.
\end{proof}

\subsection{Finite power sums}
For ordinary $J$ the translation lengths add along the ray,
so the Iwahori--Matsumoto relations \cite{IM} give
\[
           F_{J,L,N}=F_{J,L,1}^{*N}.
\]
The element $F_{J,L,1}$ is invertible in the algebra with unit
$e_\Iw=\one_\Iw/\vol(\Iw)$. In a reduced expression each simple
factor is invertible by its quadratic relation, and a factor
of length zero acts by a unit. For an admissible representation
$\sigma$ we can now write the trace of the transferred sum in the form
\begin{equation}\label{eq:extrap}
 B_\sigma(N)=\sum_j b_j z_j^N,\qquad
 z_j\ne0,\qquad B_\sigma(0)=c_J\dim\sigma^{\Iw},\quad c_J>0.
\end{equation}
For each cocharacter separately we count the eigenvalues on
$\sigma^\Iw$ with algebraic multiplicity, without requiring
simultaneous diagonalization. Here $B_\sigma(0)$ denotes the
value obtained by setting $N=0$ in the exponential sum.
We use the transfer assertion only for positive lengths. For any group
the $L^1$ norms of the functions in \eqref{eq:i} are
$q^{N\langle\rho_J,L\rangle}$.

\section{Support of the automorphic diagonal}\label{sec:diagonal}

Choosing the translation direction at one auxiliary place
$v_*\in\aux$ to dominate the supports at all other places forces
every rational element meeting the diagonal to be strongly
regular and elliptic by the product formula, and restricts
$K_f(x,x)$ to a compact truncated Siegel region $X_{J,N}$ of
logarithmic height $O(N)$.

We fix a finite set $\aux$ as in Section~\ref{sec:killtori}.
Sections~\ref{sec:diagonal} and \ref{sec:isolation} apply
simultaneously to the groups in \eqref{eq:geometry}. We include
the rays for $H_3$ to verify regularity in \eqref{eq:so4}.
At each $v\in\aux$ we take \eqref{eq:i} and its transfers with
a common positive integer $N$. The other finite functions are
spherical and equal to the unit at almost all places. They are
fixed independently of $N$ but may depend on a spectral cutoff.
At infinity we use functions supported in
\begin{equation}\label{eq:radius}
                  \log\Ht_\infty(x)\le\epsilon N+O(1).
\end{equation}
We compute height in a faithful representation, using normalized
absolute values. At each place we take the maximum of one and the
norms of the matrix and its inverse, then multiply over the
places. For the fixed finite set of algebraic representations
used below, the resulting heights are bounded by fixed powers
of this height up to constant factors. The arguments apply to
finite sums of products satisfying these support bounds. The
additive constants may depend on the fixed multipliers chosen
later.

\subsection{Choice of directions}
For each orbit $O$ of simple roots under $\tw$ let $\lambda_O$
be a positive integral multiple of the sum of the corresponding
fundamental weights chosen to lie in the character lattice.
For $J=G$ we let $w\in W_G^\theta$ range over the fixed Weyl
group, and otherwise we use all $w\in W_J$. We choose the
initial strictly dominant integral $L$ on $G$ so that every
resulting ray $L_J$ in every group satisfies
\begin{equation}\label{eq:generic}
             \langle w\lambda_O,L_J\rangle\ne0.
\end{equation}
We give the choice of direction and the integral multipliers
in $\lambda_O$. Recording a cocharacter $L=(c_0,c_1,c_2,c_3)$ of
$T$ by its pairings $c_m=\langle\alpha_m,L\rangle$ with the
simple roots of $G$ (central node $\alpha_0$ first) and its
quotient image $\eta_i(L)\in X_*(T/(1-\theta)T)$ by the pairings
$(x,y)=(c_0,\,c_1+c_2+c_3)$ with the $\Z$-basis
$(\alpha_0,\,\alpha_1+\alpha_2+\alpha_3)$ of $X^*(T)^\theta$
(which identifies $(x,y)$ with the character $u^x t^y$ of
$(\wh T)^{\wh\theta}$ in Section~\ref{sec:trial}), we take
\[
 L=(1,1,1,1),\qquad
 \eta_i(L)=(1,3).
\]
The fixed Weyl group acts on $(x,y)$ in the quotient through
$(x+y,-y)$ and $(-x,y+3x)$. The orbit of $(1,3)$ consists of
the six pairs
\[
 (1,3),\ (-1,6),\ (-4,9),\ (4,-3),\ (-5,6),\ (-5,9)
\]
and their negatives. For $G$ the two orbit sums of fundamental
weights are $(2,1,1,1)$ and $(3,2,2,2)$ in the simple root
basis. Their restrictions to the fixed plane are $2x+y$ and
$3x+2y$. For each of the other groups the table gives a
simple system on the \emph{original} group, all dominant
images in Proposition~\ref{prop:iwtransfer} and the absolute
values in \eqref{eq:generic}. We use twice the fundamental
weights for $\SO_4$ and three times the fundamental weights
for $\PGL_3$.
\[
\begin{array}{c|c|c|c}
 J&\text{simple roots}&\text{dominant images}&\text{values}\\ \hline
 \SL_3&(0,1),(3,1)&(-1,6),(1,3)&1,4,5\\
 G_2&(0,1),(1,0)&(1,3)&1,3,4,5,6,9\\
 \SO_4&(0,1),(2,1)&(-4,9),(-1,6),(1,3)&1,3,4,5,6,9\\
 \PGL_3&(1,0),(1,1)&(1,3),(4,-3)&3,6,9.
\end{array}
\]
The simple coroot pairs of $J$ in the first two rows (viewed
in the above $(x,y)$ coordinates via Section~\ref{sec:trial}) are
$(\alpha,\alpha+\beta)$ and $(\alpha,\beta)$, respectively, while
the last two rows use $(\alpha,3\alpha+2\beta)$ and
$(\beta,3\alpha+\beta)$. In each row the fundamental weights of
$J$ form the basis of $X^*(T_J)_\Q$ dual to this simple coroot
pair (related to the simple-root column by the inverse Cartan
matrix), and we evaluate these integral multiples of the
fundamental weights on the twelve orbit points. Every ray
is regular.
The two sums for $G$ give the same set of absolute values
as for $G_2$.

We mark one place $v_*\in\aux$ and keep these directions at
all other places of $\aux$. At $v_*$ we multiply the direction
by a fixed positive integer $m_*$ satisfying
\[
 m_*\log q_{v_*}>9\sum_{v\in\aux\setminus\{v_*\}}\log q_v .
\]
Since the entries in the last column range from one to nine,
in each group the minimum of
\[
       |\langle w\lambda_O,L_{J,v_*}\rangle|\log q_{v_*}
\]
exceeds the sum over $v\in\aux\setminus\{v_*\}$ of the
corresponding maxima by a positive margin. The extrema range
over all terms of all transfers to that group. We fix
$\epsilon>0$ sufficiently small relative to this margin and
the finitely many representation height bounds.

\begin{lemma}\label{lem:elliptic}
For all sufficiently large $N$, every rational element
$\gamma\tw$ with $x^{-1}\gamma\tw(x)$ in the support for some
$x$ is strongly regular semisimple and elliptic. It cannot be
rationally conjugated into $P_O\tw$, where $P_O$ is the
standard parabolic omitting the roots in an orbit $O$.
\end{lemma}
\begin{proof}
Strong regularity follows at $v_*$. To prove ellipticity it
suffices to exclude these parabolics. A nontrivial
rational cocharacter of the twisted centralizer defines a
proper rational parabolic of $J$ preserved by
$\operatorname{Int}
(\gamma)\tw$. After conjugation to a standard parabolic over
$F$, the type is $\tw$-stable since distinct standard
parabolics are not conjugate. By self-normalization the
conjugated element belongs to the corresponding parabolic
coset and hence to one of these maximal invariant
parabolic cosets.

Suppose after conjugation that $\gamma\in P_O(F)$.
In the highest weight representation of weight $\lambda_O$
over $F$ we extend $\tw$ by fixing a highest weight vector.
The twisted element preserves its line and acts there by
$a\in F^\times$. At $v\in\aux$ we conjugate the twisted
element to $t_Nu\tw$, which preserves the conjugated parabolic,
which therefore contains its $d$-th power. Since this power
is regular in the split torus by Lemma~\ref{lem:iw}, the
parabolic contains the torus. Its coset in $W_J/W_{P_O}$
is $\tw$-fixed, so the unique representative $w$ of minimal
length is also fixed. On the associated extremal line
the valuation of $a$ is
\begin{equation}\label{eq:aval}
                    N\langle w\lambda_O,L_{J,v}\rangle.
\end{equation}
The action of $\tw$ on this line has finite order and thus
contributes zero to the valuation in \eqref{eq:aval}.

Away from $\aux$ the product of the upper bounds for
$\max(|a|_v,|a|_v^{-1})$ is at most
$\exp(C\epsilon N+O(1))$. To bound the eigenvalue and its
inverse we use the matrix of the element meeting the support
and the inverse matrix, both integral at almost all places.
The strict margin at $v_*$ therefore contradicts the product
formula for large $N$.
\end{proof}

\subsection{A uniform region for the diagonal}
By reduction theory \cite[Ch.~I]{MWspec}, in the adelic form
of \cite[Theorem~8.1]{Aintro} applied by restriction of scalars,
we may cover the quotient by the image of a Siegel set
$x=b a k$. Here $b$ ranges over a compact subset of the adelic
minimal parabolic, $k$ over a compact set, and $a$ over the
positive real split component at infinity. The region for the adelic Harish-Chandra logarithmic vector
$Y=H_T(a)$ (defined via normalized absolute values by
$|\alpha_i(a)|_{\A_F}=e^{\langle\alpha_i,Y\rangle}$) is given by
$t_i=\langle\alpha_i,Y\rangle\ge -C$ for all simple roots. We
divide $Y$ equally among the complex places in logarithmic
coordinates, so the section commutes with $\tw$.

Passing to a finite union of Siegel sets does not affect the
argument. In a representative $x=b a k g_\alpha$ the finite
adelic factor $g_\alpha$ ranges over a fixed finite set.
Both this set and its image under $\tw$ are compact, so the
two factors contribute only $O(1)$ to the logarithmic height
in \eqref{eq:heightline}, whether or not the representatives
are fixed by $\tw$. Let $X_{J,N}$ denote the image in $[J]$ of the
part with $\max_i t_i\le C_0 N$. It is compact.

\begin{lemma}\label{lem:cut}
One can fix $C_0$ before fixing the extra spherical functions
and the additive constant in \eqref{eq:radius}, so that for
all sufficiently large $N$, with the lower bound on $N$
allowed to depend on the fixed functions,
\[
       K_f(x,x)=0\quad(x\notin X_{J,N}),\qquad
       \TE_J(f)=\int_{X_{J,N}}K_f(x,x)\,dx .
\]
\end{lemma}
\begin{proof}
Suppose $x^{-1}\gamma\tw(x)$ meets the support. For each
simple root we take a highest weight module of highest weight
$\lambda_i$, a common positive multiple of the $i$-th
fundamental weight, with highest weight vector $v_i$ over $F$.
We use the action of the connected element in this module, so
$\lambda_i$ need not be fixed by $\tw$. Since $\tw(b)$
preserves the highest line, the support bounds give
\begin{equation}\label{eq:heightline}
 e^{\langle\lambda_i,\tw Y\rangle}
 \prod_v\|a_v^{-1} b_v^{-1}\gamma v_i\|_v
                      \le e^{C_1 N+O(1)} ,
\end{equation}
where $\|\cdot\|_v$ is taken in a rational weight basis using
the normalized absolute value $|\cdot|_v$. Write
$a_v^{-1}b_v^{-1}=(a_v^{-1}b_v^{-1}a_v)a_v^{-1}$. Because $b$
ranges over a compact subset of the minimal parabolic and
$t_j=\langle\alpha_j,Y\rangle\ge-C$ for every simple root,
conjugation by $a^{-1}$ bounds every positive root coordinate, so
$a^{-1}b^{-1}a$ and its inverse remain in a fixed compact set.
Removing this outer compact factor changes the left side of
\eqref{eq:heightline} by at most a fixed factor and reduces the
product to $\prod_v\|a_v^{-1}\gamma v_i\|_v$. Applying the product
formula to any nonzero weight coordinate of the rational vector
$\gamma v_i$, and noting that every weight $\mu$ satisfies
$\lambda_i-\mu\ge0$ in the root order with $t_j\ge-C$, bounds
$\prod_v\|a_v^{-1}\gamma v_i\|_v$ from below by a positive constant
times $e^{-\langle\lambda_i,Y\rangle}$. It follows that
\[
  \langle\lambda_i,\tw Y-Y\rangle\le C_1N+O(1).
\]
The left sides sum to zero over each orbit, so the opposite
bound also holds. The differences among the $t_j$ in any
one orbit are therefore $O(N)+O(1)$.

If $\gamma$ lies outside the maximal parabolic omitting $i$,
the image of $\gamma v_i$ in the quotient by the highest line
is a nonzero rational vector. Both $b$ and $a$ preserve the
line. For every other weight $\mu$ the coefficient of
$\alpha_i$ in $\lambda_i-\mu$ is at least one since the other
simple lowering operators annihilate $v_i$. On the quotient
we thus gain a factor $\gg e^{t_i}$ in the preceding lower
bound. Equation~\eqref{eq:heightline} gives $t_i\le C_2N+O(1)$.
If some $t_i$ exceeds $C_0 N$ with $C_0$ sufficiently large,
the bounds on differences within the orbit force $\gamma$
to belong to all the maximal parabolics for that orbit.
Their intersection is $P_O$, contrary to Lemma~\ref{lem:elliptic}.

Only the coefficient of $N$ in each height bound enters the
choice of $C_0$. For fixed $N$ a compact set of representatives
on $X_{J,N}$ admits only finitely many rational elements in
the kernel sum, so the integral converges absolutely. The
assertion follows from \eqref{eq:kernel} and
Lemma~\ref{lem:elliptic}.
\end{proof}

\section{Spectral isolation}\label{sec:isolation}

Although the geometric side is now purely elliptic, the full
continuous spectrum remains in the kernel. We isolate the
prescribed spectral parameters using a vanishing multiplier below
a cutoff together with a high power of a Paley--Wiener bump above
it, and convert the resulting $L^2$-operator decay into a
pointwise estimate on $X_{J,N}$ via a local Sobolev inequality.

For $v\notin\aux$ with $v$ finite, we prescribe the Satake parameter
\begin{equation}\label{eq:family}
         \cf_v=\xi_1([c(\pi_v)])\in\wh G/\!/\wh G .
\end{equation}
The brackets denote projection to $\PGL_3(\C)$. Let $\lambda$ be
the image under $d\xi_1$ of the infinitesimal character of the
restriction of $\pi_\infty$ to $\SL_3$, with both components at
each complex place. To compare the parameters of a group $J$ with
these prescribed values, we compose the embeddings along its path
in \eqref{eq:geometry}, using the identity for $G$. At the places
in $\aux$ we impose only Iwahori level and leave the parameters
unrestricted. The level at every other finite place is hyperspecial.

\subsection{The ordinary spectral families}
At infinity we fix matching $K$-finite functions $f_J^0$ and
record their left and right $K$-types, where $K$ denotes the
maximal compact subgroup of the ambient group. We specify the function for $G$ in
Section~\ref{sec:arch}.

In the ordinary spectral decomposition of
$L^2([J])$ \cite[VI.2.1--VI.2.6]{MWspec}, a family consists of a
standard Levi $M$ and a unitary discrete automorphic representation
$\sigma$ of $M$ modulo twists by the split component. We take the
extension trivial on the real split component and use normalized
induction throughout. The inducing parameter $z$ ranges over
$\ab_{M,\C}^*$, where $\ab_M=\Hom(X_F^*(M),\R)$, with unitary axis
$\ii\ab_M^*$. For $M=J$ there is no variable. The continuous spectrum
is realized on the unitary axis in the induced spaces subject to
Weyl identifications, so a uniform operator bound on those spaces
holds on the corresponding part of the spectrum.

We consider only families with nonzero vectors fixed by the
prescribed compact open subgroups at the finite places and
with an archimedean $K$-type among the left or right types.
In the compact picture both conditions are independent of $z$.

At unramified finite places the spherical Hecke algebra acts on
the invariants through the Hecke character determined by the
inducing Satake parameter.
Writing $\nu$ for the image of the infinitesimal character in the
Cartan space of $G$ before passage to the Weyl quotient, we obtain
\begin{equation}\label{eq:graph}
              \nu=\nu_\sigma+A z,\qquad
              c_v=c_{\sigma,v}(z)\quad(v\notin\aux).
\end{equation}
Here $c_v$ denotes the image of the spherical parameter. The map $A$
is injective and real on real parameters, since a norm twist at
infinity gives the diagonal inclusion of the split parameter
followed by the inclusion of dual Cartans. We use Arthur's real
forms of the Cartan spaces \cite[III.4]{APW}. At a complex place,
in the coordinates $(p,q)$ attached to $z^p\bar z^q$ on each
torus factor, the real form is given by real $p,q$. For every
regular function $P$ on $\wh G/\!/\wh G$, the Satake isomorphism
expresses $P(c_{\sigma,v}(z))$ as a finite exponential polynomial
in real linear forms on $z$.

On the unitary axis the real parts of the parameters $\nu$ are
uniformly bounded, and only finitely many families meet
$\|\Im\nu\|\le R$ for a fixed $R$. For the first assertion,
Frobenius reciprocity in the compact picture restricts the
$(K\cap M(F_\infty))$-types of $\sigma$ to a fixed finite list.
At each complex place their weight polytopes bound the angular
coordinates $\Re(p-q)\in\Z$. For the radial coordinate,
boundedness of matrix coefficients of the unitary Langlands
quotient gives $(\Re\nu_P-\rho_P)(H)\le0$ on the closed
positive split chamber of its inducing parabolic $P$, where
$\nu_P$ is the normalized Langlands parameter and $\rho_P$ is
the half-sum of positive restricted roots with multiplicities;
see \cite[IV.5.2 and IV.4.4(1)]{BW}. The dominant real parameter
vanishes on the semisimple directions of the inducing Levi, so
the chamber-ray inequalities bound the remaining radial
coordinates. Applied factor by factor, this bounds $\Re(p+q)$
independently of its imaginary part. The real exponent of the
unitary central character is zero, and unitary
induction to $J$ preserves these real parts. At the finite places
the compact picture likewise bounds the levels on $M$, after taking
normal cores in the maximal compact groups at $\aux$.

By our choice of extension, the parameter of $\sigma$ lies in a
complement to the space of split twists. Since the Cartan embeddings
are injective before passage to the finite Weyl quotients, a bound
on $\Im\nu$ bounds both the imaginary part of the discrete parameter
and the unitary twist. For a connected group, only finitely many
discrete representations have bounded infinitesimal character
and the prescribed levels and types \cite{Muller}.

\subsection{An exact vanishing multiplier}
Let $W$ be the Weyl group of the complexified Lie algebra of
$\operatorname{Res}_{F/\Q}G$ at infinity (a copy of
$W_{D_4}\times W_{D_4}$ acting on $(p,q)$ at each complex place). We call a family \emph{incident} if some $z$ in
the full complex parameter space in \eqref{eq:graph} satisfies
\begin{equation}\label{eq:incident}
        \nu_\sigma+Az\in W\lambda,\qquad
        c_{\sigma,v}(z)=\cf_v\quad \text{for every finite }v\notin\aux .
\end{equation}
Although incidence requires equality at every unramified place
outside the auxiliary set, finitely many places suffice to separate
any finite collection of non-incident families.

\begin{lemma}\label{lem:graph}
For any finite collection of non-incident families on any of
the groups there is a common multiplier $m$ equal to one at
$(\lambda,\cf)$ and identically zero on every one of their
graphs. It is a finite sum of products of archimedean
multipliers associated with compactly supported Weyl-invariant
Cartan distributions in the sense of \cite{APW}, and spherical
Hecke operators away from $\aux$.
\end{lemma}
\begin{proof}
Fix a family in the collection. For each $\lambda'$ in $W\lambda$
we construct a function vanishing on its graph. If $\lambda'$ lies
outside $\nu_\sigma+\operatorname{im} A$, we take an affine linear
polynomial that vanishes on the affine space and is nonzero at
$\lambda'$. Otherwise there is a unique $z'$ with
$\nu_\sigma+Az'=\lambda'$. Nonincidence then gives a place
$v\notin\aux$ and a regular function $P$ separating
$c_{\sigma,v}(z')$ from $\cf_v$. Taking a real left inverse $L_A$
of $A$ and extending it complex linearly, we form
\begin{equation}\label{eq:relation}
    P(c_v)-P\big(c_{\sigma,v}(L_A(\nu-\nu_\sigma))\big).
\end{equation}
The relation vanishes on the whole graph and is nonzero at
$(\lambda',\cf)$. For each orbit point, the linear combinations
of our functions that vanish at that point form a proper hyperplane
in the coefficient space. We choose a combination outside the
finite union of these hyperplanes and multiply its $W$-translates
in $\nu$. The product is invariant and nonzero at the target,
and the factor indexed by the identity still vanishes on the
graph. We normalize each product to take the value one at the
target and multiply over the given families.

Since $L_A$ maps Arthur's real Cartan subspace to the real split
dual $\ab_M^*$, its transpose maps real linear forms on $\ab_M^*$
into the real Cartan, so every exponential in \eqref{eq:relation}
has real direction in $\nu$ and the shift by $\nu_\sigma$ changes
only the scalar coefficient. It follows that the archimedean
factors are Fourier--Laplace transforms of finite sums of
derivatives of point masses on the real Cartan.

We now expand the invariant product in pure tensors over the
places. Averaging the archimedean distributions term by term
over $W$ leaves the total sum unchanged and hence preserves
its vanishing on each of the prescribed graphs. Since the Weyl
group is a product over the archimedean places, the average
of each tensor is the tensor of its local averages. The Satake
isomorphism gives the finite Hecke operators.
\end{proof}

\subsection{Action on matching functions}
We first describe the effect of endoscopic transfer on principal
series traces at infinity. Let $I_J(\chi)$ denote normalized
Borel induction of a quasicharacter of the complex torus. For
$\theta$-fixed inducing data on $G$, the induced model carries
the operator $A_\theta h(x)=h(\theta^{-1}x)$. We put
\[
          \cJ(\chi,f)=\tr(I_G(\chi)(f)A_\theta).
\]
If $f_i$ is an endoscopic transfer of $f$, then for every
character $\chi$ of $T_i(\C)$ we have
\begin{equation}\label{eq:complex}
       \tr I_{H_i}(\chi)(f_i)
                  =c_i\cJ(\chi\circ\eta_i,f),\qquad c_i>0.
\end{equation}
The next step of the transfer satisfies the same identity without
a twist. The identities for all $\chi$ also suffice for matching.

In the compact picture the trace is the Fourier integral of the
normalized Borel restriction. Write $B_0=TN$ for the pinned Borel
subgroup and $K$ for the maximal compact subgroup compatible
with the pinning. In the twisted case we evaluate
$f$ at $k^{-1}tn\theta(k)$ with weight
$\delta_{B_0}(t)^{1/2}\chi^\sharp(t)$, where
$\chi^\sharp=\chi\circ\eta_i$. On the support of the integrand,
$tn$ lies in the compact set $B_0\cap K(\operatorname{supp} f)K$.
The normalized restriction on $T$ thus has compact support,
as does its pushforward to $T/(1-\theta)T$ obtained by
integration along $(1-\theta)T$.

For regular $t\theta$ we write the conjugating variable as $xuk$,
where $x$ ranges over $T^\theta\backslash T$ and $(u,k)$ over
$N\times K$.
With $t'=t x^{-1}\theta(x)$,
the change of variables $u^{-1}t'\theta(u)=t'n$ is bijective:
ordered by root height, its map on each successive unipotent
quotient is $\theta-\Ad(t')^{-1}$, which is invertible by strong
regularity. Solving successively along the filtration also shows
that its triangular Jacobian is constant. The Jacobian is
\[
       J(t')=\left|\det(\theta-\Ad(t')^{-1}\mid\mathfrak n)\right|_\C
\]
by the filtration by root height. The invariant bilinear form pairs $\mathfrak n$ with its
opposite, so the action on the opposite nilpotent is inverse
transpose. Thus $\delta_{B_0}(t')^{1/2}J(t')$ is the root-space
square-root discriminant, and the full square root of the twisted
discriminant is
\[
  |\det(1-\theta\mid\mathfrak t/\mathfrak t^\theta)|_\C^{1/2}
                   \delta_{B_0}(t')^{1/2}J(t').
\]
Since $\delta_{B_0}(t')=\delta_{B_0}(t)$, the resulting density agrees
with the normalized orbital integral up to a fixed positive
scalar. Setting $\theta=1$ gives the ordinary calculation. Over
$\C$ all regular semisimple classes are toral, and removing the torus
determinant in $\Delta_\mathrm{IV}$ as in Section~\ref{sec:trial}
leaves phase one. Compact support on the quotient torus gives
absolute convergence of the Fourier integrals for every
quasicharacter, so \eqref{eq:complex} holds even for singular
or nonunitary inducing characters. For the analogous calculation
with unramified principal series at a finite place, see
\cite[Sec.~5.3, (5.5)--(5.7)]{Gan}.

Conversely, the identities for unitary characters determine the
restrictions almost everywhere by Fourier uniqueness on the quotient
torus. The restrictions are integrable functions, so there is no
additional distribution on the singular locus. Continuity gives
equality of the corresponding densities throughout the strongly
regular set.

By Arthur's multiplier theorem \cite[Theorem~III.4.2 and Corollary~III.4.3]{APW},
an invariant compactly supported Cartan distribution acts on a
$K$-finite function by multiplying its operator on each principal
series by the Fourier--Laplace transform of the distribution at
the infinitesimal character. The identity holds on the full
principal series, even at reducible parameters, as also follows
by analytic continuation in the compact model. The multiplier
preserves the allowed left and right $K$-types, and the
Paley--Wiener support bound adds its exponential type to that of
the initial function.

We restrict the multiplier along the Cartan maps induced by the
dual-group embeddings (and by their composites along a transfer
path). For such a real-linear, Weyl-equivariant map $i$, the
restricted Fourier--Laplace transform is the transform of the
pushforward of the invariant distribution along $i^t$, the
transpose map. At matching inducing
characters the same scalar therefore multiplies both sides of
\eqref{eq:complex}; its converse gives matching of the new
functions. The scalar acts on the untwisted convolution operator
before composition with $A_\theta$, so no additional
$\theta$-invariance on the whole dual of $G$ is required. At the
finite places outside $\aux$, restriction of the Satake
polynomial is an algebra homomorphism and preserves the unweighted
spherical transfer.

In the application to approximate identities we first fix
the index $j$ and choose the entire matching tuple of initial
functions $f_{J,j}^0$. Their supports and their left and right
$K$-types are then fixed. We apply the same multiplier to the
tuple by restriction along the Cartan maps. The initial supports
enter only the additive constant in \eqref{eq:radius}. The rate
$\epsilon$ of growth with $N$ can thus be chosen independently
of $j$.

\subsection{Operator bounds and diagonal estimates}

To keep the constants independent of the spectral cutoff, we fix the
auxiliary set $\aux$, the support rate $\epsilon$, the truncation
constant $C_0$ of Lemma~\ref{lem:cut}, and the Sobolev exponent $C_s$
in \eqref{eq:sob} before choosing the initial archimedean functions
$f_J^0$ and the target decay rate $B>0$. We then select an auxiliary decay rate $B_1$ in terms
of $B$ and $C_s$, the cutoff $R$ in terms of $B_1$, the exact vanishing
multiplier $m$ in terms of $R$, and finally let $N$ be sufficiently
large depending on all preceding choices.

\begin{proposition}\label{prop:tail}
Fix the initial functions at infinity, the set $\aux$, and
the translations as above. Suppose that among the families
with the given invariants and types all incident families
are cuspidal representations on the full group, and that
there are none on $G$. For any $B>0$ there are matching
functions $f_{J,N}$ satisfying the support conditions of
Section~\ref{sec:diagonal} such that
\begin{align}
 \TE_G(f_{G,N})&=O_B(e^{-BN}), \label{eq:errg}\\
 \TE_J(f_{J,N})&=
     \sum_{\sigma\ \text{incident}} m_J(\sigma)
     \tr\sigma_\infty(f_J^0)
     \prod_{v\in\aux} B_{J,\sigma_v}(N)
                 +O_B(e^{-BN})\qquad(J\ne G). \label{eq:errh}
\end{align}
Here $m_J(\sigma)$ is ordinary cuspidal multiplicity and
$B_{J,\sigma_v}$ is \eqref{eq:extrap} for the chosen transfer.
The displayed sums are finite and independent of $B$.
\end{proposition}

\begin{proof}
On the Cartan of $G$ we take a smooth $W$-invariant bump supported
in an arbitrarily small neighborhood of zero and factored over
the archimedean places. We may normalize its Fourier--Laplace
transform $h$ by $h(\lambda)=1$, since the integrals of positive
approximate identities against the exponential tend to one.
Integration by parts shows that on every strip of bounded real
part, $h$ decays faster than any inverse power of $\|\Im\nu\|$.
We choose the support so small that multiplication by $h^N$ adds
at most $\epsilon N$ to the bound in \eqref{eq:radius} on every
group. The additive support bound applies to the full convolution
power, and the logarithm of the matrix height is bounded by a
constant times the Cartan radius plus a constant.

We take $B_1>0$ sufficiently large in terms of the prescribed real
decay rate $B$. Let $C_f$ bound the exponential growth rate of
the product of the $L^1$ norms at $\aux$, independently of the
spectrum. By the decay of the transform we can choose
$R>\|\Im\lambda\|$ so large that throughout the bounded real strip
for the families
\[
          |h(\nu)|\le e^{-B_1-C_f-1}
                   \quad\text{if }\|\Im\nu\|>R.
\]
We now choose $m$ by Lemma~\ref{lem:graph} for the finite collection
of all non-incident families on all the groups that meet the closed
cutoff on the unitary axis. We apply the common multiplier
\begin{equation}\label{eq:mh}
                       m(\nu,c)h(\nu)^N
\end{equation}
to the initial functions at infinity, the prescribed tests at
$\aux$ and the spherical units elsewhere. The extra finite supports and archimedean support shift due to $m$
are independent of $N$; by Lemma~\ref{lem:cut}, for $N$ large
depending on $m$ they leave $C_0$, $X_{J,N}$, and the Sobolev
exponent $C_s$ below independent of $R$, $m$, and $B_1$. The resulting functions $f_{J,N}$ have the same bounds on
$K$-types and finite levels as those used to choose the cutoff.

On the connected group we subtract from $R(f_{J,N})$ its action
on the incident spaces, extended by zero on their orthogonal
complement. Denote the difference by $T_N$. Discrete finiteness at
$\lambda$ gives finite total multiplicity for the incident spaces.
For fixed archimedean differential operators $D,E$ acting on the
left and right of the operator, respectively, we claim that
\begin{equation}\label{eq:op}
          \|D T_N E\|_{L^2\to L^2}\ll_{B_1,D,E} e^{-B_1 N}.
\end{equation}
The derived actions of $D$ and $E$ preserve the smooth vectors
in each induced representation and commute there with the
scalar in \eqref{eq:mh}. On each non-incident family meeting
the cutoff this scalar vanishes identically. On a representation
lacking the prescribed $K$-types or level the initial operator
itself vanishes. In either case the differentiated operator
is zero on the entire space, even though differentiation can
change the type of an individual vector. The same cutoff and
vanishing multiplier suffice for all these derivatives.

On the remaining unitary spaces the operators at the finite places
outside $\aux$ are bounded by fixed $L^1$ norms. The real left
inverse in \eqref{eq:relation} makes the modulus of every
exponential depend only on the real part of the argument. These
moduli are uniformly bounded on the strip, so each archimedean
term of $m$ grows at most polynomially. One factor of $h$ absorbs that polynomial growth. Outside the
cutoff, the remaining factors give the explicit bound
\[
 e^{C_fN}e^{-(B_1+C_f+1)(N-1)}=O(e^{-B_1N}).
\]
Moving the derivatives onto the left and right translates of the
initial function gives a function of fixed $L^1$ norm, so this
bound is unchanged by the fixed derivatives.
Taking the
essential supremum in the ordinary spectral decomposition proves
the operator bound. It holds also for $T_NU_\tw$, since $U_\tw$
is unitary and conjugates the derivatives on the right to fixed
derivatives.

To pass to pointwise values of the kernel, we use the following
local Sobolev estimate. For a smooth function $\phi$ of the
fixed finite level and $x\in X_{J,N}$ we have
\begin{equation}\label{eq:sob}
 |\phi(x)|\le C e^{C_s N}
             \sum_{\deg D\le s}\|D\phi\|_2 ,
\end{equation}
where $s>\dim_\R J(F_\infty)/2$ is a fixed integer and we sum
over a fixed basis of derivatives through order $s$. We take a
representative of $x$ in the truncated Siegel set and apply the
local Sobolev inequality on a fixed small archimedean neighborhood
of the identity translated by $x$, averaging over the fixed
compact open level at the finite places. The multiplicity of the
chart in $[J]$ is at most the number of rational elements in
$x U U^{-1}x^{-1}$ for a fixed compact neighborhood $U$.
The finite components lie in a fixed compact set, while the
archimedean matrix coordinates are bounded by $e^{O(N)}$ by the
definition of $X_{J,N}$. In a faithful rational representation
each coordinate thus belongs to a fixed fractional ideal and lies
in a box of size $e^{O(N)}$ at infinity. Lattice counting
bounds the number of elements by $O(e^{C N})$, proving
\eqref{eq:sob} with $C_s$ independent of $R,m,B_1$. The finite
level is $\tw$-stable.

For smooth compactly supported test functions of the given level,
we apply \eqref{eq:sob} to $T_NU_\tw E\phi$. By \eqref{eq:op},
evaluation of the result at a fixed $x$ is a bounded functional
of the test function in the Hilbert space norm. By duality the
kernel row and its weak derivatives in the second variable through
order $s$ have $L^2$ norms $\ll_{B_1} e^{(C_s-B_1)N}$. The derivatives arise by
taking formal adjoints of $E$ against the test function, and
averaging over the fixed level gives the same distributional
identities for arbitrary test functions. A second application
of \eqref{eq:sob}, now to the row, bounds the kernel on the
diagonal of $X_{J,N}$ by $O_{B_1}(e^{(2C_s-B_1)N})$. The estimate
holds pointwise since the kernel in \eqref{eq:kernel} is a
locally finite sum of smooth functions and the subtracted
operators have finite rank and smooth kernels. We may take
$B_1>B+2C_s+1$ and integrate over the region using the finite
volume of $[J]$, since both $C_0$ and $C_s$ are independent
of $B_1$.

It remains to integrate the incident contributions on the
ordinary groups. Both factors in \eqref{eq:mh} are one on the
incident spaces. Each operator factors on both sides through
fixed finite-dimensional spaces of smooth cuspidal vectors, with
matrix entries $O(e^{C_fN})$. Outside $X_{J,N}$ every such
vector is $O_L(e^{-L N})$ for every $L$ by rapid decay on Siegel
sets \cite[I.2.10--I.2.18]{MWspec}, since every representative
in the covering Siegel sets satisfies $\max_i t_i>C_0N$ there.
Replacing the integral of each finite-rank kernel by its full
trace therefore introduces an error of $O_B(e^{-BN})$. The
spherical units contribute one, while the traces at $\aux$ give
\eqref{eq:extrap}. Both formulas follow from Lemma~\ref{lem:cut}.
\end{proof}

\begin{remark}[Role of the ordinary spectral decomposition]
The ordinary spectral decomposition supplies the operator bound
\eqref{eq:op}; Lemma~\ref{lem:cut} truncates the original geometric
kernel. We estimate the difference after subtracting incident terms
on the truncated region and use cuspidal decay for their tails.
\end{remark}

\section{Automorphic realization of incident families}\label{sec:images}

Proposition~\ref{prop:tail} reduces the comparison to incident
families; we now determine which of them can occur. Because our vanishing multiplier kills entire complex
graphs, we must exclude unwanted families even off the unitary
axis; absorbing imaginary twists into the inducing data reduces
this to Lemma~\ref{lem:pole} with real shifts allowed, ruling out
$\PGL_3$ and all proper Levi subgroups of $\SL_3$ and $G_2$. We
then turn any surviving incident family on $G=\PG_8$ into an
explicit weak adjoint lift $\Sigma$ on $\GL_8$ via pullback to
$\SO_8$ and Cai--Friedberg--Kaplan doubling, while tracking its
archimedean $K$-type.

\subsection{Exclusion of proper Levi families}

\begin{proposition}\label{prop:correction}
There are no incident families on $\PGL_3$. On $H_1,H_2$ only
cuspidal representations of the ambient group can be incident.
\end{proposition}
\begin{proof}
We compose the parameters at almost all places with the vector
representation $r_\mathrm{vec}$. In each case to be excluded we obtain a weak
adjoint lift with a character summand, contrary to
Lemma~\ref{lem:pole} since $\pi$ has no nontrivial self-twist.
For residual representations we use their cuspidal support with
the corresponding shifts \cite{Lang,MWspec}. For general linear
groups see also \cite{MWres}.

\smallskip
\noindent\emph{Proper Levi subgroups.}
The restriction to a split torus is a sum of characters. The
maximal Levi subgroups of $H_1,H_2$ are copies of $\GL_2$. For
$H_1$ the adjoint representation on a block of size two and a
block of size one decomposes as
\[
 \one\oplus\Ad(\sigma)\oplus(\sigma\otimes\chi^{-1})
         \oplus(\wt\sigma\otimes\chi).
\]
The decomposition is independent of the simultaneous scalar
normalization of the two blocks. For $H_2$ the seven-dimensional
part restricts to
\[
 \sigma\oplus\wt\sigma\oplus\omega_\sigma\oplus
 \omega_\sigma^{-1}\oplus\one
 \quad\text{or}\quad
 \sigma\oplus\wt\sigma\oplus\Ad(\sigma),
\]
where $\omega_\sigma$ denotes the determinant character. In the
coordinates $(u,t)$ of \cite[(3.1)]{Gan}, the nonzero weights
of the seven-dimensional representation are the three short roots
$(-1,2),(1,-1),(0,1)$ and their negatives. For the long simple
root $(2,-3)$ we take $(1,-1)$ and $(-1,2)$, whose sum is $(0,1)$;
for the short simple root $(-1,2)$ we take $(0,1)$ and $(1,-1)$,
whose difference is $(-1,2)$. These choices give the
first and second decompositions, respectively. In both cases the
extra $\one$ in $r_\mathrm{vec}\circ\xi_2$ contributes a character.

On the split group side all these rank-one Levi subgroups have
the root datum of $\GL_2$. In the character and cocharacter
coordinates on $(\wh T)^{\wh\theta}$ from
Sections~\ref{sec:trial} and~\ref{sec:diagonal}, for instance,
the dual roots $\alpha=(-1,2)$ and $\beta=(2,-3)$ in
$X^*((\wh T)^{\wh\theta})$ have respective coroots $(0,1)$ and
$(1,0)$ in $X_*((\wh T)^{\wh\theta})$ and are the differences of
the weight pairs $((0,1),(1,-1))$ and $((1,-1),(-1,2))$,
respectively. The vectors
in each basis take the values $1,-1$ on the corresponding coroot.
For cuspidal representations of $\GL_2$ we use the adjoint lift
of Gelbart and Jacquet \cite{GJ}, and for a character of $\GL_2$
we use the two shifted inducing characters. The decompositions
remain valid under arbitrary complex powers in the central
direction.

\smallskip
\noindent\emph{The group $\PGL_3$.}
Viewing the inducing representations as general linear
representations with trivial central character, we obtain from
\eqref{eq:pgl} a weak adjoint lift containing two trivial characters,
even for a proper Levi.
\end{proof}

\subsection{The Cai--Friedberg--Kaplan lift}
Because the cuspidal constituent $\kappa$ on an orthogonal Levi
factor obtained by pullback is not known a priori to be generic,
the generic functoriality theorem of
Cogdell--Kim--Piatetski-Shapiro--Shahidi \cite{CKPS} does not
apply directly. We therefore rely on two local properties of the
doubling lift constructed for arbitrary cuspidal representations by
Cai--Friedberg--Kaplan \cite{CFK}. Let $\kappa$ be a cuspidal
automorphic representation of the split group $\SO_{2b}$ with
$b\ge2$. We assume that $\kappa_v$ has nonzero fixed vectors
under the chosen hyperspecial maximal compact subgroup at all
$v\in D$. In the proof of
\cite[Theorem~0.1]{CFK} we take $S_\kappa$ to be a nonempty finite
set of finite places containing every nonspherical finite place
and disjoint from $D$, adding an auxiliary place outside $D$ if
necessary. For $v\notin S_\kappa$ the prescription in
\cite[Sec.~3.2, (3.1)]{CFK} specifies the local input to the converse theorem. At every
archimedean place it uses the composite of the local Langlands
parameter with the defining representation, including for
nongeneric local components. The converse theorem and its
application in \cite[Theorem~2.1, proof of Theorem~0.1 and Remark~4.9]{CFK}
give an irreducible automorphic representation $\mathcal T$ of
$\GL_{2b}(\A_F)$ with
\begin{align}
 c(\mathcal T_v)&=\Std(c(\kappa_v))
     &&(v\ \text{finite},\ v\notin S_\kappa),\label{eq:cfkfin}\\
 \phi_{\mathcal T_v}&=\Std\circ\phi_{\kappa_v}
     &&(v\mid\infty).\label{eq:cfkinf}
\end{align}
Here $\Std$ denotes the defining representation of the dual
orthogonal group. In the proof of \cite[Theorem~0.1]{CFK}, the
twist in the converse theorem is highly ramified at $S_\kappa$,
and we are free to leave any prescribed spherical finite place
outside $S_\kappa$. As \cite[Remark~4.9]{CFK} explains, the
archimedean identity \eqref{eq:cfkinf} holds for the particular
lift $\mathcal T$ constructed there. We retain that choice
throughout the argument, since the archimedean identity comes
from the prescribed local input to the converse theorem.

By the subquotient theorem of Langlands \cite{Lang}, used
immediately after \cite[Theorem~0.1]{CFK}, every irreducible
automorphic representation is a subquotient of normalized
induction from a cuspidal automorphic representation of a Levi
subgroup, allowing twists by real powers of absolute values.
For $\GL_n$ we obtain shifted unitary cuspidal representations
of total degree $n$. At any finite place where the subquotient
is spherical, each inducing representation is spherical and
the Satake parameter of the subquotient is the direct sum of the
inducing classes. Taking compact invariants is exact, and the
Iwasawa decomposition identifies the invariants
in the induced representation with the corresponding invariants
on the Levi. The same argument applies to residual representations
and to other split groups, replacing the direct sum by the dual
Levi embedding.

\subsection{The archimedean component of the standard lift}
Let $p:\SO_8\to G$ be the central quotient. The composite of the
dual map $\wh p:\Spin_8(\C)\to\SO_8(\C)$ with the defining
representation is $r_\mathrm{vec}$.

\begin{lemma}\label{lem:standard}
Suppose that an incident family on $G$ admits the prescribed
invariants at the finite places and contains the $K$-type $E$
at infinity. There is a weak adjoint lift $\Sigma$ matching at $D$.
At each complex place $v$ there is a Borel principal series on $\SO_8(\C)$
with the following three properties.
\begin{enumerate}
\item Its infinitesimal character is the pullback of $\lambda_v$.
\item It contains the pullback of $E_v$.
\item Its inducing character evaluated through the eight vector
weights gives the Langlands characters of $\Sigma_v$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $M,\sigma,z$ realize \eqref{eq:incident} and denote the
shifted discrete representation by $\sigma_z$. By the Iwasawa
decomposition it is spherical at every finite place $v\notin\aux$,
and the compact picture shows that its induction contains the
prescribed $K$-type even at the complex parameter $z$. Put
$M'=p^{-1}(M)$.

We choose a nonzero $(K\cap M(F_\infty))$-finite factorizable
automorphic vector $\varphi$ in $\sigma_z$ spherical at those
finite places and a
point $y\in M(\A_F)$ with $\varphi(y)\ne0$. To obtain a nonzero
pullback we shall translate the vector while retaining invariance
under the standard hyperspecial subgroup at every $v\in D$.
For a split maximal torus $T_M$ and its preimage $T_{M'}$ we have
\begin{equation}\label{eq:torusmove}
  M(F_v)=T_M(F_v)p(M'(F_v)).
\end{equation}
The boundary map to $H^1(F_v,\ker p)$ is already surjective on
$T_M(F_v)$ since $H^1(F_v,T_{M'})=1$. As the image of the
isogeny is open over a local field of characteristic zero,
weak approximation on $T_M$ gives $t\in T_M(F)$ with
$t^{-1}y_v\in p(M'(F_v))$ for all $v\in D$. At complex places
the isogeny is surjective, so we can write $t^{-1}y=p(x)b$ with
$x\in M'(\A_F)$ supported at $D$ and infinity and $b_v=1$ there.
The function
\[
 m'\longmapsto\varphi(p(m')b)
\]
takes the nonzero value $\varphi(y)$ at $x$ by left rational
invariance. It is an automorphic form on $M'$ since the algebraic
map preserves moderate growth and the Lie algebra isomorphism
preserves finiteness under the center of the enveloping algebra.
Our choice of translate preserves sphericity at $D$ and almost
everywhere else.

Let $\Phi$ be the nonzero pullback and let $\mathcal V$ be its
cyclic module under the archimedean $(\mathfrak m',K_{M'})$-action
and the smooth finite-adelic action. Because $\Phi$ has a fixed infinitesimal character, it is
annihilated by an ideal of finite codimension in
$Z(U(\mathfrak m'_{\mathbb C}))$. At any finite level, Harish-Chandra's finiteness
theorem applied to this ideal and each $K$-type on the finitely
many arithmetic quotients makes $\mathcal V$ admissible. Since it is
generated by $\Phi$, Zorn's lemma gives a maximal proper
submodule: a union of a chain of proper submodules still omits
$\Phi$. The quotient $\sigma'$ is therefore irreducible and
automorphic, and the image of $\Phi$ is nonzero. At a place in
$D$, or at an unramified place where $b_v$ is integral, this
vector has the pullback of the original spherical Hecke character. To
verify the assertion, note that
\eqref{eq:torusmove} implies $M(F_v)=B_M(F_v)p(M'(F_v))$.
Since the unipotent radicals agree, the restriction of normalized
Borel induction with character $\chi$ is normalized induction with
character $\chi\circ p$. Exactness of restriction and uniqueness
of the spherical line in this induced representation give the
asserted Hecke character, which survives in the cyclic quotient.

At the complex places surjectivity of the isogeny preserves
irreducibility under pullback. The restriction map is nonzero
on the module of archimedean translates of the chosen pure tensor,
and the image of its generator remains nonzero in the simple
quotient. By irreducibility the whole module survives there.
Pullback also commutes with induction at these places, since the
isogeny is surjective on complex points and its kernel lies in
the Levi.

\smallskip
\noindent\emph{The cuspidal summands of total degree eight.}
By the subquotient theorem applied to $\sigma'$ and induction in
stages, we obtain a Levi subgroup of $M'$ that is also a Levi
subgroup of $\SO_8$, of the form
\[
    \prod_j\GL_{n_j}\ \times\ \SO_{2b},
       \qquad \sum_j n_j+b=4.
\]
The orthogonal factor is absent when $b=0$. The description
includes both choices of a maximal totally isotropic subspace.
Let $\tau_j$ denote the possibly shifted cuspidal representations
on the general linear factors and $\kappa$ the representation on
the orthogonal factor. All are spherical at $D$ and almost
everywhere. On the dual Levi the defining representation is the
direct sum of the defining general linear blocks, their duals
and the defining orthogonal block.

Each $\tau_j$ contributes both itself and its contragredient.
For $b=1$ the remaining summands are the character of the split
torus $\SO_2$ and its inverse. For $b\ge2$ we apply
\eqref{eq:cfkfin}--\eqref{eq:cfkinf} to $\kappa$ and use the
subquotient theorem again for the resulting $\mathcal T$ on
$\GL_{2b}$. Taking its shifted cuspidal summands brings the
total degree to eight. At $D$ and almost everywhere the
spherical subquotient property applies first to $M'$ and then,
when present, to the lift on $\GL_{2b}$. The direct sum of the
local parameters has the required adjoint Satake parameter
$r_\mathrm{vec}(\cf_v)$ (the image of $\cf_v$ in
$\GL_8(\C)/\!/\GL_8(\C)$) at $D$ and at almost all places,
giving a weak adjoint lift $\Sigma$.

\smallskip
\noindent\emph{Control at infinity.}
By Theorem~\ref{thm:analytic} all real twists in the global
sum vanish. For $b\ge2$, $\mathcal T$ is locally a subquotient
of normalized induction from unitary representations of general
linear groups. Such induction is irreducible
\cite[Remark~4.1.7(1) and its references]{GT}. For the particular
lift $\mathcal T$ of \eqref{eq:cfkinf}, the local Langlands
parameter is therefore the direct sum of the parameters of its
cuspidal summands. We can now identify the archimedean component
of the lift with that of the isobaric sum.

At a complex place $v$, each irreducible representation
$\tau_{j,v}$ or, when present, $\kappa_v$ is the unique Langlands quotient (in
particular, a subquotient) of the standard Borel principal series
realizing its Langlands parameter. By transitivity and exactness
of parabolic induction, the pullback to $\SO_8(\C)$ of the
original induced module is a subquotient of the resulting full
Borel principal series on $\SO_8(\C)$. All subquotients have the
same infinitesimal character, and taking compact invariants or a
$p^{-1}(K)$-isotypic component is exact.
Finally, the general linear blocks, the torus character for $b=1$,
and \eqref{eq:cfkinf} for $b\ge2$ give the asserted Langlands
characters on the vector weights.
An outer automorphism interchanging the two ends of the
orthogonal diagram preserves the multiset of these eight weights.
\end{proof}

\section{Nonvanishing and the complex parameters}\label{sec:arch}

With proper Levi families excluded, the comparison reduces to a
finite exponential sum on $H_1$ and $H_2$. Using the squared
angular norm at the complex places, we construct an archimedean
test function isolating the leading term and recover the complex
Langlands parameters of the resulting lift, proving
Theorem~\ref{thm:compare}.

\subsection{An incident cuspidal representation}
To arrange the finite levels, we choose in $\pi$ a decomposable
automorphic vector $\phi$ spherical at the unramified finite
places and fixed by the standard Iwahori at the remaining finite
places. Let $y$ satisfy $\phi(y)\ne0$. By weak approximation we
may multiply $y$ on the left by a rational diagonal matrix so
that $\det y_v$ is a unit for each $v\in D$.

We factor $y=x b$ with $x\in\SL_3(\A_F)$, taking $b_v$ scalar at
infinity. At $v\in D$ and at almost all other finite places we
take $b_v$ diagonal integral with integral inverse. At each
remaining finite place we choose $b_v$ normalizing the standard
Iwahori and having determinant $\det y_v$. Such a choice is
possible since the diagonal unit matrices and
\[
            \begin{pmatrix}0&1&0\\0&0&1\\\varpi_v&0&0\end{pmatrix}
\]
normalize the Iwahori subgroup defined by upper triangular
reduction modulo $\varpi_v$, and their determinants generate
$F_v^\times$. We add the remaining finite places to $\aux$
before fixing the directions of Section~\ref{sec:diagonal}.

The restriction $h\mapsto\phi(hb)$ on $H_1(\A_F)$ is nonzero
by construction and cuspidal because the unipotent radicals
agree. It is fixed by the prescribed Iwahori subgroups at $\aux$
and is spherical at all other finite places, where
its spherical Hecke character corresponds to the projected $\GL_3$ Satake parameter, by restriction
of normalized unramified induction. At infinity the restriction
is irreducible since the center and $\SL_3(\C)$ generate
$\GL_3(\C)$, and the Langlands data restrict to the torus of
determinant one. It follows that at least one cuspidal constituent
of the restriction is incident and has the given archimedean component.

Let $\mathcal C$ consist of the incident cuspidal representations
of $H_1,H_2$ with these invariants at the finite places and
unrestricted archimedean $K$-types. To prove finiteness, observe that $\lambda$
has only finitely many preimages among the infinitesimal
characters of either group, since the Cartan maps are injective
before passage to the finite Weyl quotients. Each such character
occurs in only finitely many irreducible Harish-Chandra modules
\cite[p.~42]{Arthur89}. Choosing one $K$-type in each module
reduces the assertion to the finiteness in
Section~\ref{sec:isolation}.

\subsection{Angular weights}
At a complex place let $\chi$ be an inducing character on
$H_i$ and put $\chi^\sharp=\chi\circ\eta_i$. In the coordinates
$z^p\bar z^q$ on the common torus, we evaluate the exponents on
the eight weights of $r_\mathrm{vec}$ and denote by $a,b$ the respective
lists of real parts of $p,q$. The angular weight $\mu$ and the
squared norm of the real exponents then satisfy
\begin{equation}\label{eq:angle}
 \mu=a-b,\qquad h=\|(a+b)/2\|^2,\qquad
             \|\mu\|^2+4h=2\|a\|^2+2\|b\|^2 .
\end{equation}
Identifying weights with their lists of evaluations gives a
positive definite, Weyl-invariant Euclidean norm, even after
restriction to each endoscopic group, and the image of the
infinitesimal character determines the right side of
\eqref{eq:angle}. The same formulas hold on $G$ and on $\SO_8$
with its vector weights.

\begin{lemma}\label{lem:tri}
If $\sigma_v$ is an irreducible representation of $H_i(\C)$
with Langlands character $\chi$, its ordinary character is
the character of $I_{H_i}(\chi)$ plus a finite linear
combination of principal series characters with strictly
larger angular norm at the same infinitesimal character.
\end{lemma}
\begin{proof}
For a complex reductive group the tempered representations
are the unitary principal series, all of which are irreducible
\cite[``The case of complex reductive groups'']{AV}.
By transitivity of induction the standard modules are principal
series. The ordinary character is invariant under the Weyl action on the
inducing character. The Langlands quotient occurs with
multiplicity one, and every other constituent has a strictly
smaller dominant real parameter in the dominance order
\cite[IV.4.13]{BW}, \cite[p.~42]{Arthur89}. Such a parameter
lies in the convex hull of the original Weyl orbit but outside
the orbit itself. Strict convexity implies that $h$ decreases,
so the angular norm increases strictly by \eqref{eq:angle}.
Inverting the triangular system at the fixed infinitesimal
character gives the assertion.
\end{proof}

\subsection{A test function for the selected weights}
For each member of $\mathcal C$ we pull back to $T$ the angular
weights of its Langlands characters at infinity. Among these
members we choose one minimizing
\[
                    \sum_{v\mid\infty}\|\mu_v\|^2 .
\]
Let $\Lambda_v$ be the dominant $W_G$-translate of the selected
weight. It is integral for $G$ and fixed by $\theta$ by uniqueness
of the dominant representative. At each place let $K$ be the
compact form of $G(\C)$ compatible with the pinning. For its
irreducible representation $E_v$ of highest weight $\Lambda_v$,
let $P_v$ be the matrix coefficient measure on the compact group
that projects onto the highest weight line in each copy of
$E_v$ and vanishes on every other type. We put
$E=\bigotimes_v E_v$ and, for smooth compactly supported
approximate identities $u_{v,j}$, define
\begin{equation}\label{eq:project}
       f_{G,j}^0=\bigotimes_{v\mid\infty}P_v*u_{v,j}*P_v.
\end{equation}
On the ordinary groups we choose matching $K$-finite functions,
denoted by $f_{i,j}^0$ on $H_i$.

\begin{lemma}\label{lem:positive}
For $\sigma\in\mathcal C$ the limit of
$\tr\sigma_\infty(f_{i,j}^0)$ as $j\to\infty$ is nonnegative,
and the limit for the selected member is positive.
\end{lemma}
\begin{proof}
For a $\theta$-fixed torus character with angular weight
$\gamma$, the $E_v$-isotypic component in the compact
picture is
\[
         E_v\otimes\Hom_{K\cap T}(E_v,\gamma).
\]
By the weight polytope and strict convexity, the component
vanishes if $\|\gamma\|>\|\Lambda_v\|$. At equal norm the
multiplicity is one on the extremal orbit and zero elsewhere.

For an extremal weight $\gamma$ fixed by $\theta$, the twisted
trace of the local factor of \eqref{eq:project} tends to one.
To compute the action on the two lines, we normalize the operator
implementing $\theta$ on $E_v$ to fix a highest weight vector.
The shortest Weyl element carrying $\Lambda_v$ to $\gamma$ is
unique in its parabolic coset and hence fixed by $\theta$. Its
pinned representative is fixed as well, so the operator fixes
the extremal line pointwise. It acts trivially both on the
projected highest weight line and, by inverse precomposition,
on the multiplicity line. The matrix entries
of the approximate identity on these finite-dimensional spaces
converge to those of the identity operator.

We expand the ordinary characters by Lemma~\ref{lem:tri} and
apply \eqref{eq:complex}. A term can contribute only if the
angular norm at each $v$ is at most $\|\Lambda_v\|$. The sum
of the squared norms of a leading term is at least the selected
minimum, and every other term in its expansion has strictly
larger sum. Only leading terms with equality at every place
can contribute. Their nonzero limits are products of the positive
constants $c_i$ in \eqref{eq:complex}, and the selected member
has a nonzero contribution.
\end{proof}

\subsection{Identification of the local Langlands parameters at complex places}

\begin{lemma}\label{lem:ineq}
If an incident family on $G$ contains $E$ and admits the prescribed
invariants at the finite places, the weak adjoint lift of
Lemma~\ref{lem:standard} satisfies \eqref{eq:archcompare} at every
complex place.
\end{lemma}
\begin{proof}
At a complex place $v$ write $\mathcal D_v$ and $\mathcal D_v^0$
for the multisets of eight pairs $(p,q)$ in the characters
$z^p\bar z^q$ of $\phi_{\Sigma_v}$ and $\Ad\circ\phi_{\pi_v}$,
respectively. By \eqref{eq:incident} and Lemma~\ref{lem:standard}
the infinitesimal characters agree. The two Weyl factors permute
the vector weights independently, so the multisets have the
same first entries and the same second entries, counted with
multiplicity.
A pairing $\mathcal D$ is integral if $p-q\in\Z$
for every pair. Both pairings are integral since the pairs
define characters of $\C^\times$. The squared angular norm is
\begin{equation}\label{eq:lists}
              A(\mathcal D)=\sum_{(p,q)\in\mathcal D}(p-q)^2 .
\end{equation}

Among integral pairings, $\mathcal D_v$ uniquely maximizes
\eqref{eq:lists} up to permutation of the pairs. By the degree
estimate in Section~\ref{sec:analytic},
\[
       \tfrac12|\Re(p+q)|\le M(\Sigma,v)\le 35/74<1/2
                          \qquad ((p,q)\in\mathcal D_v).
\]
Group the entries by their classes in $\C/\Z$ and order each
class by real part. If two pairs in the same class have
$\Re p<\Re p'$ and $\Re q<\Re q'$, then $p'-p$ and $q'-q$ are
positive integers. Hence $\Re(p'+q')-\Re(p+q)\ge2$, contrary to
the strict bound. Thus $\mathcal D_v$ pairs the increasing first
list with the decreasing second list within each class. Any
different multiset of pairs has two pairs in some class with
$\Re p<\Re p'$ and $\Re q<\Re q'$. Interchanging $q,q'$ raises
$A$ by $2(p'-p)(q'-q)>0$. There are only finitely many pairings, so
the process terminates at the opposite ordering. Ties leave
the multiset of pairs unchanged.

By Frobenius reciprocity in the compact picture of
Lemma~\ref{lem:standard}, the angular weight of the inducing
character is a weight of the pullback of $E_v$. The weight
polytope gives $A(\mathcal D_v)\le\|\Lambda_v\|^2$.
For the member of $\mathcal C$ obtained by restriction from
$\pi$, the squared angular norm at $v$ is $A(\mathcal D_v^0)$.
By minimality,
\begin{equation}\label{eq:minangle}
 \sum_{v\mid\infty} A(\mathcal D_v^0)
 \le \sum_{v\mid\infty} A(\mathcal D_v)
 \le \sum_{v\mid\infty}\|\Lambda_v\|^2
 \le \sum_{v\mid\infty} A(\mathcal D_v^0).
\end{equation}
The first inequality is an equality term by term. Uniqueness
of the maximizing pairing gives $\mathcal D_v=\mathcal D_v^0$
at every complex place.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compare}]
Suppose that the required weak adjoint lift does not exist.
By Lemmas~\ref{lem:standard} and~\ref{lem:ineq}, no incident
family on $G$ with the prescribed invariants at the finite places
contains the $K$-type $E$. Proposition~\ref{prop:correction} now
leaves only the incident terms in $\mathcal C$.

For the initial functions in \eqref{eq:project} we form the
power sum
\begin{equation}\label{eq:power}
 Q_j(N)=\sum_{i=1,2}
   \sum_{\sigma\in\mathcal C(H_i)}
       m_{H_i}(\sigma)\tr\sigma_\infty(f_{i,j}^0)
             \prod_{v\in\aux} B_{H_i,\sigma_v}(N).
\end{equation}
Here $\mathcal C(H_i)$ denotes the subset of $\mathcal C$ on $H_i$.
We may include every member with zero initial trace, irrespective
of the $K$-types of the matching functions. By \eqref{eq:extrap}
and Lemma~\ref{lem:positive}, $\lim_{j\to\infty}Q_j(0)>0$.
We now fix $j$ with $Q_j(0)\ne0$. Combining like terms gives
\[
             Q_j(N)=\sum_{\ell=1}^s d_\ell z_\ell^N
\]
with distinct nonzero $z_\ell$ and $d_\ell\ne0$. We choose $B$
so that $e^{-B}<\min_\ell |z_\ell|$ and only then construct the
cutoff and the exact vanishing multiplier. Proposition~\ref{prop:tail}
and \eqref{eq:geometry} give $Q_j(N)=O_B(e^{-BN})$ for every
sufficiently large integer $N$. Applying the inverse Vandermonde
matrix to the $s$ values at $N,\ldots,N+s-1$ shows that each
$d_\ell z_\ell^N$ is $O_B(e^{-BN})$, contrary to our choice of
the decay rate.
\end{proof}

\section{Cyclic descent and the pointwise estimate}\label{sec:descent}

Theorem~\ref{thm:compare} constructs the adjoint lift over a
totally imaginary field when $\pi$ has Iwahori-fixed vectors at
every finite place. To remove both hypotheses, we use prime-degree cyclic extensions
to trivialize inertia on the Weil part of $\phi_{\pi_v}$ while
preserving its Deligne $\SL_2$-action and real exponents,
reducing arbitrary level to the Iwahori-spherical setting. Varying the cyclic extensions lets us
descend the lift back to $F$ via Ramakrishnan's patching
criterion \cite{Patch}, and totally imaginary quadratic extensions
carry the result from totally imaginary fields to arbitrary number
fields. We write $\phi$ with a representation
subscript for the normalized local Langlands parameter. For the
cyclic base change of a unitary cuspidal representation or an
isobaric sum $\Psi$ we have
\begin{equation}\label{eq:bcwd}
 \phi_{(\BC_{L/K}\Psi)_u}
       =\phi_{\Psi_v}|_{W_{L_u}'},
\end{equation}
where $L/K$ is cyclic and $u$ lies above $v$. Here $W'$ denotes
the Weil group at infinity and its product with the Deligne
$\SL_2$ at finite places. The compatibility theorem
\cite[Secs.~1.11--1.13, Theorem~4]{HenAI} applies at each
step, even when a cuspidal representation becomes an isobaric
sum of several constituents. At finite places the corresponding
assertion for cyclic automorphic induction identifies the local
parameter with the induced parameter
\cite[Secs.~1.12, 1.14, Theorem~5]{HenAI}.

Restriction preserves boundedness of the Weil part, and normalized
absolute values pull back by the norm. For generic unitary
representations of general linear groups the real shifts are
therefore unchanged as a multiset, counted with multiplicity
given by the dimension of each block. The Deligne factor is
retained throughout.

\subsection{Reduction to trivial inertia}
At a finite place $v$ let $l(\pi_v)$ be the least length of
a tower of local cyclic extensions of prime degree after which
inertia acts trivially on the Weil part of $\phi_{\pi_v}$.
Such a tower exists because the image of inertia is finite.
We may choose an open normal subgroup of the absolute Galois
group whose intersection with inertia lies in the kernel.
The corresponding finite Galois group is solvable by the
filtration given by wild inertia, tame inertia, and the
residue field quotient. A composition series then gives a
tower of the required form. We put
\[
                    l(\pi)=\sum_{v\ \text{finite}}l(\pi_v).
\]
The sum is finite since almost all components are unramified.

At a place of length zero the Deligne action may still be
nontrivial. The parameter is then a direct sum of unramified
Weil characters tensored with irreducible representations of the Deligne $\SL_2$.
By the local correspondence \cite{HT,Hen}, the associated
representation is a subquotient of an unramified principal
series and hence has Iwahori-fixed vectors by \cite{Borel}.
For the reduction to the semisimple group, the restriction of
the principal series to $\SL_3$ is again an unramified principal
series. The basis supported on Bruhat cells shows that the
$\SL_3$ Iwahori-fixed vectors are fixed also by the diagonal
integral units in $\GL_3$. By exactness of taking invariants
under a compact group, the equality passes to subquotients.

\begin{lemma}\label{lem:lowerlevel}
Suppose $\pi$ has no nontrivial self-twist and $l(\pi)>0$.
There is a prime $p$ and an infinite sequence of distinct
cyclic degree $p$ extensions $K_j/F$ such that all
$\pi_j=\BC_{K_j/F}\pi$ are cuspidal with $l(\pi_j)<l(\pi)$.
Every unramified finite place of $\pi$ splits completely
in all sufficiently late $K_j$.
\end{lemma}
\begin{proof}
At one place of positive length we prescribe the first step
of a minimal tower, say of degree $p$, and at every other such
place the unramified field extension of degree $p$. Each of
these places thus has a unique prolongation. The local length
decreases strictly at the chosen place. At the others, forming
the compositum of a minimal tower with the prescribed extension
leaves each step cyclic of the same prime degree or makes it
trivial. The local length does not increase.
A place of length zero retains that property even if it
ramifies in $K_j$.

We enumerate the unramified finite places of $\pi$. At step
$j$ we prescribe complete splitting at the first $j$ places
and tame ramification at a new place outside the previous
ramification and all local prescriptions. For this last
condition we take a place of residue cardinality congruent to
one modulo $p$ away from $p$ and choose a tamely ramified cyclic
extension. The Grunwald--Wang theorem \cite[Theorem~9.2.8]{NSW} realizes these
conditions, since the exceptional case does not arise in prime
degree. The compositum of the preceding fields is unramified
at the new place. As the new extension has prime degree and
ramifies there, it is linearly disjoint from that compositum.
The fields are thus distinct, and \eqref{eq:bcwd} gives the
strict decrease of the total length. By cyclic base change
\cite{AC}, failure of cuspidality at any step would give a
nontrivial self-twist of $\pi$.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:weak} and~\ref{thm:main}}

\begin{proof}[Proof of Theorem~\ref{thm:weak}]
Along with the existence of the lift we prove
\eqref{eq:archcompare} at every complex place and
$2m(\pi,v)=M(\Sigma,v)$ at every infinite place. At a complex
place the equality of exponents follows from the parameter
identity by \eqref{eq:pair} or, in the tempered case, by
boundedness. Once the lift exists,
strong multiplicity one for isobaric representations \cite{JS}
gives uniqueness, and the assertions about the central character
and the contragredient follow from the determinant and self-duality
of $\Ad$ at almost all places.

In the self-twist case of Remark~\ref{rem:selftwist}, write
$\pi=\AI_{L/F}\chi$ and let $s$ generate $\Gal(L/F)$.
The adjoint lift is the isobaric sum
\[
 \omega\boxplus\omega^{-1}
 \boxplus\AI_{L/F}(\chi/\chi^s)
 \boxplus\AI_{L/F}(\chi^s/\chi),
\]
where $\omega$ cuts out $L/F$. The summands correspond to the
traceless diagonal plane and the two off-diagonal orbits in
the endomorphisms of the induced representation. Cyclic
induction \cite{AC,HH,HenAI} gives the same decomposition for
the local parameters, including the case of reducible induction.
At infinity a cyclic cubic extension splits completely, so the
local assertion also follows from \eqref{eq:bcwd} at a split
place. All exponents in this case are zero.

With the self-twist case settled, we first treat totally imaginary
$F$ by induction on $l(\pi)$. At length zero, uniqueness identifies
the lifts given by Theorem~\ref{thm:compare} as $D$ varies.
Taking $D=\{v\}$ in turn for each unramified finite place $v$ of
$\pi$ gives the Satake equality there for this single lift.
At positive length, Lemma~\ref{lem:lowerlevel} and the induction
hypothesis give unitary isobaric sums $\Sigma_j$ over $K_j$
satisfying the required conclusions for $\pi_j$.
For $i\ne j$ we have
\begin{equation}\label{eq:patch}
       \BC_{K_i K_j/K_i}\Sigma_i\simeq
       \BC_{K_i K_j/K_j}\Sigma_j .
\end{equation}
Indeed, restriction commutes with $\Ad$, so the Satake parameters
agree almost everywhere and strong multiplicity one applies.

Ramakrishnan's descent criterion \cite{Patch} (the proposition
in Appendix~1, p.~171; compare Proposition~4.2.5 in the main
text) states that if $\{K_j/F\}$ is an infinite family of
distinct cyclic extensions of the same prime degree and if
isobaric sums $\Sigma_j$ over $K_j$ satisfy the pairwise
compositum compatibility \eqref{eq:patch}, then there is an
isobaric sum $\Sigma$ over $F$ with $\BC_{K_j/F}\Sigma\simeq\Sigma_j$
for all but finitely many $j$. Applying this criterion to the
distinct extensions of Lemma~\ref{lem:lowerlevel} supplies
$\Sigma$ over $F$. By Lemma~\ref{lem:lowerlevel}, each unramified
finite place $v$ of $\pi$ splits completely in $K_j$ for all
$j\ge j_0(v)$; choosing such a $j$ with $\BC_{K_j/F}\Sigma\simeq\Sigma_j$,
the local identity at $v$ descends unchanged, proving \eqref{eq:weak},
and the shifts vanish by Theorem~\ref{thm:analytic}. Complete
splitting at every complex place gives \eqref{eq:archcompare} there.

If $F$ has real places, weak approximation on square classes
gives totally imaginary quadratic extensions $K_j/F$ in which
the first $j$ unramified finite places of $\pi$ split completely,
while ramification at a new finite place at each step keeps the
extensions distinct. The base changes are
cuspidal since $2\nmid 3$. The result over totally imaginary
fields supplies the isobaric sums, and \eqref{eq:patch} again
gives descent. At a complex place the parameter identity descends
as before. At a real place $v$ the two parameters agree upon
restriction to $W_\C$ by \eqref{eq:bcwd}. Since restriction
preserves the real Langlands exponents, $2m(\pi,v)=M(\Sigma,v)$ there as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
At infinity the assertion follows from the equality of exponents
just proved and Theorem~\ref{thm:analytic}. At a finite place
with $m(\pi,v)>0$, the parameter \eqref{eq:pair} has trivial
Deligne action. We choose a local tower trivializing
inertia and realize each step at a chosen place
by Grunwald--Wang. The positive exponent is unchanged by
\eqref{eq:bcwd}, so Remark~\ref{rem:selftwist} excludes a
nontrivial self-twist at each step and the successive base
changes remain cuspidal. At the top of the tower the local
representation is unramified. Theorems~\ref{thm:weak}
and~\ref{thm:analytic} now give $2m(\pi,v)\le35/74$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:maass}]
Under the usual adelization to a representation $\pi$ of
$\GL_3(\A_\Q)$ with trivial central character, the real parts
$\Re\mu_j$ of the spherical parameters at infinity are the
inducing exponents $b_j$, so $\max_j|\Re\mu_j|=m(\pi,\infty)$.
At a prime $p$ the Casselman--Shalika formula \cite{CS} expresses
$A(p^a,p^b)$ as the value at $c(\pi_p)$ of the Schur polynomial
with Dynkin labels $(a,b)$ up to reversal. Its weights lie in
the convex hull of the Weyl orbit of the highest weight, so their
pairings with $(\rho_p,0,-\rho_p)$ are at most $(a+b)\rho_p$,
where $\rho_p=m(\pi,p)$. The sum of the weight multiplicities is
\[
 \frac{(a+1)(b+1)(a+b+2)}{2}
       \le \binom{a+2}{2}\binom{b+2}{2}
       = d_3(p^a)d_3(p^b).
\]
The estimate follows from Theorem~\ref{thm:main} and Hecke
multiplicativity.
\end{proof}

\begin{remark}[A spherical proof of Corollary~\ref{cor:maass}]\label{rem:full}
A shorter argument suffices in the spherical case. Base change
to $\Q(\ii)$ preserves cuspidality, sphericity at every finite
place (including those above $2$), and the real exponents.
The complex component is spherical as well, since the real sign
characters restrict trivially. We may assume that $m(\pi,v)>0$, which excludes a nontrivial self-twist.
One auxiliary place outside $D$ suffices, since class number
one excludes nontrivial unramified cyclic extensions. For the
restriction at the start of Section~\ref{sec:arch}, class number
one also permits us to make $\det y$ a unit at all finite places
by a rational diagonal matrix. We obtain a spherical incident
cusp form on $H_1$.

At infinity we use spherical test functions. In the notation
of Section~\ref{sec:isolation}, spherical principal series have
$(p,q)=(\zeta_*,\zeta_*)$ and the prescribed parameter is
$\lambda=(\zeta_0,\zeta_0)$. As in Proposition~\ref{prop:tail},
a smooth function supported in a small neighborhood of the origin
in the Cartan subalgebra gives a Weyl-invariant spherical
transform $b(\zeta_*)$ of arbitrarily small exponential type with
$b(\zeta_0)=1$. On each target we restrict the transform along
the dual embedding and multiply by the positive constant in
\eqref{eq:complex}, taking the product of the constants along a
chain. The spherical Paley--Wiener theorem \cite[Theorem~3.4]{OW}
realizes these transforms by smooth functions bi-invariant under
the maximal compact groups. Restriction along a real injection
preserves rapid decay on imaginary directions and increases the
type by at most a fixed factor. The same applies after
multiplication by \eqref{eq:mh} restricted to $(\zeta_*,\zeta_*)$,
with the same support cost.

For a nonzero angular weight both traces in \eqref{eq:complex}
vanish by \eqref{eq:eta} and the compact picture. For weight
zero the constant function in that picture spans the fixed
line and is fixed by $A_\theta$. Even if the induction is
reducible, exactness of taking $K$-invariants puts this line in
the unique spherical composition factor, whose trace on a
spherical function therefore equals the full principal series
trace. Matching follows from the converse in
Section~\ref{sec:isolation}. Each spherical incident term
$\sigma$ on $H_1,H_2$ has parameter $\zeta_*\in W_{D_4}\zeta_0$
after embedding and hence strictly positive initial trace
$\tr\sigma_\infty(f_i^0)=c_i b(\zeta_*)=c_i b(\zeta_0)>0$. By
\eqref{eq:extrap} the value of \eqref{eq:power} at $0$ is
positive. We deduce from Proposition~\ref{prop:correction} and
the final power sum argument of Section~\ref{sec:arch} that there
is an incident family on $G$ spherical at infinity.

With $E$ trivial, the Borel induction in Lemma~\ref{lem:standard}
has angular weight zero. The vector exponents are therefore
the real parts of the vector weights evaluated at $\zeta_0$, with
maximum $2m(\pi,\infty)$. The degree estimate in
Theorem~\ref{thm:analytic} proves the bound both at infinity
and at the places above any prescribed prime included in $D$.
In the spherical case this gives a proof independent of the
$K$-type inequalities in Section~\ref{sec:arch}, global descent,
and the comparison of local factors.
\end{remark}

\section{Local compatibility from a weak adjoint lift}\label{sec:twists}

We now show how much of the local Langlands parameter of $\Sigma$
is forced by weak transfer \eqref{eq:weak} alone, without assuming
$2m(\pi,v)<1/2$. Twisting by $\GL_1$ and $\GL_2$ representations
and comparing global functional equations determines the local
$L$-factors except for two possible exceptional exponents
($\rho=1/4$ and $\rho=1/3$). Because twists of degree at most two
cannot directly detect irreducible ramified adjoint blocks of
degree three or eight, we recover those remaining components by
restricting to subnormal subgroups of the finite projective image
at finite places, and by taking finite differences over angular
twists at infinity. Combined with Theorem~\ref{thm:main}, this
completes the proofs of Theorems~\ref{thm:analytic}
and~\ref{thm:strong} and yields the noncuspidal bound $7/32$.

Let
\[
        V_v=\Ad(\phi_{\pi_v}),\qquad U_v=\phi_{\Sigma_v}.
\]
Write $\rho=m(\pi,v)$. If $\rho>0$, \eqref{eq:pair} shows
that the summands of $V_v$ are
$|\cdot|_v^{\pm2\rho}$, four characters with real exponents $\pm\rho$
and two copies of $\one$.

\subsection{Functional equations and small twists}

\begin{lemma}\label{lem:tower}
Over a tower $L/F$ of cyclic extensions of prime degree set
$\pi_L=\BC_{L/F}\pi$ and $\Sigma_L=\BC_{L/F}\Sigma$.
If $\pi_L$ is cuspidal, $\Sigma_L$ is its weak adjoint lift.
Otherwise $\pi_L$ is a sum of three unitary characters and
$\Sigma_L$ is its adjoint at all places.
\end{lemma}

\begin{proof}
Since restriction commutes with $\Ad$, the parameters match
almost everywhere. If cuspidality fails, cyclic base change
shows that the first such step is cubic and gives an isobaric
sum of three characters. At every subsequent step the base change
remains a sum of three characters, so strong multiplicity one
identifies the adjoint lift with the corresponding isobaric
sum of eight characters. In both cases restriction preserves
boundedness of the Weil parts in \eqref{eq:bcwd} and leaves
the real shifts unchanged.
\end{proof}

\begin{lemma}\label{lem:smalltwists}
For a unitary character $\sigma$ at $v$, or at finite $v$ also
an irreducible unitary Weil representation of degree two, put
\begin{equation}\label{eq:equalL}
 Q_v(s)=\frac{L(s,V_v\otimes\sigma)}{L(s,U_v\otimes\sigma)}.
\end{equation}
Its divisor is invariant under $s\mapsto1-\bar s$.
These assertions hold also over the towers of
Lemma~\ref{lem:tower}.
\end{lemma}

\begin{proof}
We twist by a unitary Hecke character or a unitary cuspidal
representation $\eta$ of $\GL_2(\A_F)$. At a finite place $v$
we prescribe the local parameter $\sigma$. In dimension one,
duality for compact subgroups gives a character of the idele
class group with the prescribed restriction to $\fO_v^\times$.
An imaginary power of the norm then adjusts its value at
a uniformizer.
The same construction globalizes the central character in
dimension two.

In dimension two, let $\tau_v$ be the supercuspidal
representation with parameter $\sigma$. We form a Poincar\'e
series modulo the center, using at $v$ the matrix coefficient
$f_v(g)=\ell(\tau_v(g)u)$ with $\ell\in\wt\tau_v$ and
$\ell(u)\ne0$. Right translation acts on $u$ by $\tau_v$.
At the other places we use smooth functions of compact support
modulo the center, having this central character and
nonzero value at the identity. Only finitely many elements
of $\PGL_2(F)$ meet the support. Shrinking the support at an
auxiliary finite place leaves only the identity, so the series
is nonzero. Unfolding the unipotent integrals at $v$ proves
cuspidality. Any cuspidal summand onto which the series
projects nontrivially has local component $\tau_v$.

We compare the completed products
\[
 \Lambda(s,(\pi\boxtimes\eta)\times\wt\pi),
 \qquad
 \Lambda(s,\eta)\Lambda(s,\Sigma\times\eta).
\]
Here $\boxtimes$ denotes ordinary twisting or the functorial
product of \cite[Theorem~5.1]{KS}, with the local compatibility
asserted there. By compatibility of the local correspondence
with Rankin--Selberg factors at finite places \cite{HT,Hen}
and the definition of the archimedean factors, the local
quotient is $Q_x$ of \eqref{eq:equalL} with $\phi_{\eta_x}$
in place of $\sigma$. Wherever $U_x=V_x$ the quotient is one,
even for ramified $\eta_x$.

At the exceptional finite places $x\ne v$ we twist $\eta$
by a single character sufficiently ramified at each of them.
Since the inertia images are finite, the tensor products
in both expressions and their duals then have no inertia
invariants at these places. When the target place is finite, we
keep the twist trivial at $v$ by the same extension argument
on a product of unit groups, followed by an imaginary power
of the norm. By unitarity, passing to the dual parameter
conjugates the Weil part and leaves the Deligne factor
unchanged. For some $C\ne0$ and $B>0$ the functional
equations give
\begin{equation}\label{eq:FEratio}
 \prod_{x\in\{v\}\cup S_\infty}Q_x(s)
       =C B^s\prod_{x\in\{v\}\cup S_\infty}\overline{Q_x(1-\bar s)},
 \qquad S_\infty=\{x:x\mid\infty\}.
\end{equation}
For finite $v$, any failure of symmetry would recur along
an infinite vertical progression, whereas the archimedean
divisors lie on finitely many horizontal lines.

For $v\mid\infty$ we retain the prescribed highly ramified
twists on the exceptional finite unit groups and denote
the product of these groups by $K$. The available archimedean characters form a translate of the
restrictions of the dual of $F^\times\backslash\A_F^\times/K$.
Because the natural map from $F_\infty^\times$ into this quotient
is injective (as one sees at a finite place outside the support
of $K$), these restrictions have trivial annihilator, so
Pontryagin duality gives density.

With all angular weights and signs fixed, we may now choose
the imaginary powers of the norms in an open set where the
horizontal lines for distinct places are disjoint. Since
reflection preserves their heights, \eqref{eq:FEratio} gives
the symmetry separately at each place. Imaginary translation
commutes with reflection, so the symmetry holds for every
local character.

The argument applies over each tower, with
Lemma~\ref{lem:tower} covering the noncuspidal case.
\end{proof}

\subsection{The two possible cancellations}
Suppose $\rho>35/148$ and take the trivial twist. At $s=2\rho$
the numerator of \eqref{eq:equalL} has a pole and the
denominator has none, since the real Langlands exponents of $U_v$ have
absolute value at most $35/74$. By Lemma~\ref{lem:smalltwists}
the numerator must also have a pole at $1-2\rho>0$.

Since the real exponents of $V_v$ are $\pm 2\rho$, $\pm\rho$, and
$0$, the only possible positive real poles of $L(s,V_v)$ are
$2\rho$ and $\rho$, so the reflected pole $1-2\rho$ must equal
either $2\rho$ (giving $\rho=1/4$) or $\rho$ (giving $\rho=1/3$).
The two extreme shifts have trivial unitary part. At infinity
an angular correction of at least $1/2$ or a sign correction
of one makes the shift $-\rho$ positive. The factor with a
pole at $2\rho$ has no other positive real pole since
$2\rho<1$. At a finite place a pole at $\rho$ requires an
unramified unitary part taking the value one at Frobenius.
At every place such a pole therefore requires $\chi'=\chi$
in \eqref{eq:pair}. We obtain \eqref{eq:trichotomy} and the
additional condition at $1/3$.

For the two exceptional values we introduce the following
auxiliary parameter. At a finite place we take $D_v=S_2$,
the two-dimensional Deligne representation with trivial
Weil part. At a complex place let
$D_v=\epsilon\oplus\epsilon^{-1}$ with $\epsilon(z)=z/|z|$
for the ordinary modulus, and at a real place let
$D_v=\ind_{W_\C}^{W_\R}\epsilon$. We set $V_v^\circ=V_v$
except for the following replacements of direct summands.
\begin{equation}\label{eq:exceptions}
 \begin{array}{c|c|c}
 \rho &\text{removed}&\text{inserted}\\ \hline
 1/4&|\cdot|_v^{-1/2}\oplus|\cdot|_v^{1/2}&D_v\\
 1/3&\displaystyle\bigoplus_{b=\pm1/6}
             (|\cdot|_v^{b-1/2}\oplus|\cdot|_v^{b+1/2})
       &\displaystyle\bigoplus_{b=\pm1/6} D_v\otimes|\cdot|_v^b.
 \end{array}
\end{equation}
The modified parameter satisfies $(V_v^\circ)^\vee\simeq
\overline{V_v^\circ}$ and its real exponents have absolute value $<1/2$.

\begin{lemma}\label{lem:modified}
For every twist allowed in Lemma~\ref{lem:smalltwists},
the divisor of $L(s,V_v^\circ\otimes\sigma)/L(s,U_v\otimes\sigma)$
is zero, and the quotient is identically one at finite places.
\end{lemma}
\begin{proof}
For a replacement centered at $b$, with $b=0$ in the first
row, we divide the factor of the removed terms by that of
the inserted term. At a finite place the quotient is
$L(s+b-1/2,\sigma)$ by the definition of the local factor
on the kernel of monodromy. Its poles have real part $1/2-b$.

At infinity we write the unitary twist as an angular or sign
character times $|\cdot|_v^{\ii t}$. For angular weight zero or even
sign the quotient is a nonzero constant times
$(s+\ii t+b-1/2)^{-1}$ by the gamma recurrence and
$\Gamma_\C(s)=\Gamma_\R(s)\Gamma_\R(s+1)$. For nonzero
angular weight $k$ the absolute weights $|k\pm1|$ are
$|k|+1,|k|-1$ in some order, so the quotient is one.
It is also one for odd sign.

In each case the product over the prescribed centers $b$
has a reflection-invariant divisor, since opposite centers
give the same imaginary parts with the same multiplicities.
By Lemma~\ref{lem:smalltwists} the modified quotient also
has a reflection-invariant divisor. Its support lies entirely
in $\Re s<1/2$ and is therefore empty. At a finite place the
quotient is rational in $q_v^{-s}$ and equals one at
$q_v^{-s}=0$, so it is identically one.
\end{proof}

\subsection{Small Weil blocks}
At a finite place we write an indecomposable summand as
$\xi|\cdot|_v^b\otimes S_e$, where $\xi$ is an irreducible
bounded Weil representation, $b$ is real and $S_e$ is the
representation of dimension $e$ of the Deligne $\SL_2$.
Its local factor after twisting by $\sigma$ is
\[
 L\big(s+b+(e-1)/2,\xi\otimes\sigma\big).
\]
The pole order at $s=0$ of $L(s,\xi\otimes\sigma)$ equals
$\dim\Hom_{W_{F_v}}(\sigma^\vee,\xi)$, since the Frobenius
fixed space on inertia invariants is the Weil fixed space.
All poles of this factor lie on $\Re s=0$.

\begin{corollary}\label{cor:mult}
At finite $v$ the multiplicities of $\xi|\cdot|_v^b\otimes S_e$
with $\dim\xi\le2$ agree in $U_v$ and $V_v^\circ$ for all real
$b$ and $e\ge1$, also over every local tower of prime-degree
cyclic extensions.
\end{corollary}

\begin{proof}
We argue by induction on $e$, subtracting the contributions
of the shorter blocks already determined. For $b\le0$ we
take $\sigma=\xi^\vee$ in Lemma~\ref{lem:modified} and
compare pole orders at $-b-(e-1)/2$. A block of length $e'>e$
could contribute only with shift $b+(e-e')/2\le-1/2$,
which is impossible. The pole order therefore recovers the
required multiplicity. For $b>0$ the multiplicities at $b$ and
$-b$ coincide for each bounded block by unitarity for $U_v$
and conjugate duality for $V_v^\circ$.

The replacements commute with restriction at finite places
since they involve only powers of the norm and $S_2$. We
realize the local tower by Grunwald--Wang and apply
\eqref{eq:bcwd}.
\end{proof}

\subsection{A finite group argument for ramified parameters}\label{sec:finitegroup}

To recover the part of the adjoint parameter undetected by
individual twists of small dimension, we compare restrictions
to subnormal subgroups. A subgroup is subnormal if it lies
at the start of a chain ending in the whole group, with each
subgroup normal in the next.

\begin{lemma}\label{lem:projective}
Let $k$ be a nonarchimedean local field and let $\xi$ be an
irreducible bounded Weil representation of degree $d=2$ or $3$.
Put $V=\Ad\xi$. Suppose $U$ is a Frobenius-semisimple
Weil--Deligne representation of degree $d^2-1$ and determinant one.
Suppose that, for every tower $l/k$ of cyclic extensions of prime
degree, including $k$ itself, $U|_l$ and $V|_l$ have the same
multiplicities of all unitary characters with trivial Deligne
$\SL_2$. Then $U\simeq V$.
\end{lemma}

\begin{proof}
Let $P$ be the projective image of $\xi$. A power of
Frobenius centralizes the finite inertia image and hence
commutes with the entire Weil image. It acts by a scalar,
so the projective image is finite. It is solvable as a finite
local Galois group, and we may reach the fixed field of the
projective kernel by a tower as in the lemma. Over
that field $V$ is trivial of dimension $d^2-1$, and the
multiplicity of the trivial character forces $U$ to be
trivial as well, including its monodromy.

We may now work in the finite group $P$. Every subnormal
subgroup of $P$ corresponds to an allowed tower after
refinement of the solvable quotients. The multiplicities
of linear characters thus agree on every such subgroup.
The inverse image of $P$ in $\SL_d(\C)$ is a finite central
cover on which the projective action becomes linear. As a finite
solvable subgroup of $\PGL_d(\C)$ ($d=2,3$), $P$ is either
imprimitive (preserving a decomposition into $d$ lines) or
primitive; in both cases we pass to normal abelian subgroups along subnormal
chains and use linear-character multiplicities to identify $U$
and $V$ on each orbit.

\smallskip
\noindent\emph{Imprimitive case.}
Since $d$ is prime, a nontrivial system of imprimitivity
consists of $d$ lines. The kernel $A$ of the action on
these lines is a diagonal abelian group modulo scalars.
The transitive permutation quotient $B=P/A$ is $C_2$ in
degree two and either $C_3$ or $S_3$ in degree three. If $A$ were trivial, we would have
$|P|\le d!<d^2$, whereas representatives of the projective
matrices span $\End(\C^d)$ by irreducibility. The ratio of
any two diagonal entries in distinct positions defines
a nontrivial character of $A$, since equality defines a
$B$-invariant partition and the action has prime degree. Hence $V^A$ is the space of
traceless diagonal matrices. The hypothesis gives
$U|_A\simeq V|_A$.

For an $A$-weight $\alpha$ let $P_\alpha$ be its stabilizer.
The sum of the weight spaces in its orbit is induced from
the $\alpha$-space as a $P_\alpha$-module. If $P_\alpha/A$
is cyclic, $\alpha$ extends to a character of $P_\alpha$.
To construct an extension we assign to a lift of a generator
a suitable root of the value of $\alpha$ on the corresponding
power. Dividing the action on the weight space by the
extension gives a representation of the cyclic quotient.
If $P_\alpha$ is also subnormal, the hypothesis determines the
whole weight space from the multiplicities of the linear
characters of $P_\alpha$ restricting to $\alpha$ on $A$.

The argument covers cyclic $B$. For $B=S_3$ the dimension
of the $A$-fixed space and the multiplicities of the two
linear characters of $S_3$ inflated to $P$ determine the
action on that space, since $S_3$ has only one other
irreducible character.

The action of $S_3$ on the six ordered pairs of distinct
indices is simply transitive. The corresponding
weights on the off-diagonal matrix units are the ratios of
the diagonal entries. They cannot all coincide, since the
product of the $(1,2)$ and $(2,3)$ weights is the $(1,3)$
weight. Since $A_3$ is cyclic and normal in $S_3$, the case
$P_\alpha/A=A_3$ is already covered by the subnormal cyclic
argument above. For a nonzero weight the only remaining stabilizer
quotient is $P_\alpha/A=C_2$, generated by a transposition.

In this case there are three weights, each of multiplicity
two. The two extensions of $\alpha$ to $P_\alpha$ differ
by the restriction of the sign character of $B$. Inducing
them gives two three-dimensional representations $X$ and
$X\otimes\mathrm{sgn}$, irreducible by transitivity on the
three distinct weights. The off-diagonal space of $V$ is
$\ind_A^P\alpha$, since the orbit of the line spanned by a
matrix unit consists of all six lines and its stabilizer is
$A$. Both representations therefore occur once in $V$.
In $U$ their total multiplicity is two. Replacing one by
the other changes the determinant by
$\mathrm{sgn}^3=\mathrm{sgn}$. Since the determinants of $U$
and $V$ agree, each occurs once in $U$ as well.

\smallskip
\noindent\emph{Primitive case.}
Let $A$ be a minimal nontrivial normal subgroup of $P$.
It is elementary abelian, and its inverse image on the
finite central cover acts isotypically by primitivity.
The action is irreducible since $d$ is prime and $A$ is
nontrivial in the projective group. Commutators of lifts
define an alternating pairing
\[
 A\times A\longrightarrow\mu_d .
\]
By Schur's lemma a lift commuting with every lift acts by
a scalar. The pairing is therefore nondegenerate and $A$ is
an elementary abelian $d$-group. The pairing identifies
lifts of the elements of $A$ as eigenvectors in $\End(\C^d)$
for distinct conjugation characters of $A$. By irreducibility
these lifts span the endomorphism space, so $|A|=d^2$ and
\begin{equation}\label{eq:weightall}
 V|_A=\bigoplus_{\alpha\in\wh A,\ \alpha\ne1}\alpha .
\end{equation}

We also have $C_P(A)=A$. A lift of a centralizing element
acts on the lifts of $A$ through a character. By the pairing
we can cancel this character by multiplying by a lift from
$A$. The resulting lift is scalar. Since conjugation
preserves the pairing, $B=P/A$ embeds in $\SL_2(\F_d)$,
and minimality of $A$ implies that the action is irreducible.

The $A$-weights of $U$ agree with \eqref{eq:weightall}.
If $B$ acts freely on the nonzero weights, each orbit gives
an induction from $A$ and these inductions determine the
representation.

Otherwise $B$ contains a nonidentity unipotent element
and, by irreducibility, a conjugate transvection with a
different fixed line. With the two lines as coordinate axes,
powers of the two transvections give all elementary upper
and lower unipotents, since the ground field is prime.
Hence $B=\SL_2(\F_d)$.

The action on nonzero weights is transitive, with stabilizer
of order $d$. Every character of the stabilizer extends to
$B$. For $d=2$ the sign of $S_3$ extends the nontrivial
character. For $d=3$ the quotient by the normal quaternion
subgroup of order eight is cyclic of order three, and the
quotient map restricts to an isomorphism on the stabilizer.
The quaternion subgroup consists of $\pm I$ and the six
traceless matrices in $\SL_2(\F_3)$.

The one-dimensional $\alpha$-spaces of $U$ and $V$ define
characters on $P_\alpha$ whose quotient is a character of
the stabilizer in $B$. It extends to a character $\beta$
of $B$, so induction from the weight space gives
$U\simeq V\otimes\beta$. Comparing determinants yields
$\beta^{d^2-1}=1$, which together with $\beta^d=1$
forces $\beta=1$.
\end{proof}

\begin{remark}[Necessity of the determinant condition]
The determinant in Lemma~\ref{lem:projective} is necessary.
For $P=S_4$ take the standard representation of degree three.
Its adjoint has decomposition $\mathbf{2}\oplus\mathbf{3}
\oplus\mathbf{3}'$. Replacing the two degree-three terms by
two copies of one gives the same restriction to $A_4$ and the
same multiplicities of linear characters on $S_4$. Every proper
subnormal subgroup is contained in $A_4$. The replacement
reverses the determinant.
\end{remark}

\begin{proposition}\label{prop:finitestrong}
At every finite place one has $U_v\simeq V_v^\circ$.
\end{proposition}

\begin{proof}
If the Weil constituents of $\phi_{\pi_v}$ are characters,
the same holds for $V_v^\circ$, possibly with nontrivial
Deligne modules. Corollary~\ref{cor:mult} recovers all the
summands and exhausts the dimension. The argument covers
every case with monodromy and, by \eqref{eq:pair}, every
case with positive exponent.

In the remaining reducible case we have
$\phi_{\pi_v}=\xi\oplus\chi$ with $\xi$ irreducible of
dimension two. Both terms are bounded, since otherwise
unitarity would require a complementary pair of
two-dimensional blocks. We obtain
\[
 V_v=\one\oplus(\xi\otimes\chi^{-1})
       \oplus(\xi^\vee\otimes\chi)\oplus\Ad\xi .
\]
By Corollary~\ref{cor:mult} the first three summands occur
in $U_v$ with at least these multiplicities. Removing
them leaves a three-dimensional parameter of determinant
one, since $\Sigma$ has trivial central character and the
determinants of the dual pair cancel. Over every local tower
the removed summands still agree on the two sides. Hence
Corollary~\ref{cor:mult} gives the required multiplicities
of linear characters for the remaining parameter, and
Lemma~\ref{lem:projective} with $d=2$ recovers $\Ad\xi$.

Finally, if $\phi_{\pi_v}$ is an irreducible three-dimensional
Weil representation, it is bounded. We apply
Lemma~\ref{lem:projective} directly with $d=3$, using
Corollary~\ref{cor:mult} over the local towers.
\end{proof}

\subsection{The archimedean parameters}\label{sec:archstrong}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:analytic}]
By Proposition~\ref{prop:finitestrong} it remains to identify
the parameters at infinity from the equality of pole divisors
for $V_v^\circ$ and $U_v$ in Lemma~\ref{lem:modified}.
Put $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$. For a finite product of
factors $\Gamma_\C(s+a)$, subtracting the pole divisor at $s+1$
leaves the initial poles $-a$ with multiplicity and hence
determines the multiset of shifts $a$; for $\Gamma_\R$ we
translate by two instead.

At a complex place we write a character as
$(z/|z|)^m|z|_\C^t$, where $|z|$ in the angular factor
denotes the ordinary modulus. For either parameter, an
angular twist $k\in\Z$ gives the multiset of gamma shifts
\[
 A_k=\sum_{(m,t)}[t+|m+k|/2].
\]
Brackets denote atoms in a formal sum and $\mathsf{S}$ translates
each atom by $1/2$. Direct subtraction gives
\[
 (1+\mathsf{S}^2)A_k-\mathsf{S}(A_{k-1}+A_{k+1})
       =(1-\mathsf{S}^2)\sum_{m=-k}[t].
\]
For $m+k\ne0$ the neighboring absolute values differ from
$|m+k|$ by opposite units, so their contributions cancel
the corresponding terms in the first summand. Since $1-\mathsf{S}^2$
is injective on finite sums, equality of the divisors for
all angular twists recovers the same characters with the
same multiplicities on both sides.

At a real place we first restrict to $W_\C$ by quadratic
base change to $F(\ii)$ and Lemma~\ref{lem:tower}.
Since both rows of \eqref{eq:exceptions} commute with
restriction to $W_\C$, the complex case over $F(\ii)$ identifies
the restrictions of $V_v^\circ$ and $U_v$. Opposite pairs of
nonzero angular weights then determine all irreducible
two-dimensional summands of the real parameters, leaving only
characters $\mathrm{sgn}^\epsilon|\cdot|_v^t$. After removal of the common
two-dimensional summands, equality of the real gamma divisors
determines the multiset of $t+\epsilon$. Since $|\Re t|<1/2$,
the two parities give disjoint intervals for the real parts.
The signs and exponents therefore agree as well, and
$U_v=V_v^\circ$ up to isomorphism at every place.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strong}]
Theorems~\ref{thm:weak} and~\ref{thm:main} give the weak
adjoint lift and exclude both rows of \eqref{eq:exceptions}.
We obtain $U_v\simeq V_v$ by Theorem~\ref{thm:analytic}.
The equality $2m(\pi,v)=\max_j m(\tau_j,v)$ follows from
\eqref{eq:pair} in the nontempered case and from boundedness
of the Weil parts in the tempered case. Applying
Theorem~\ref{thm:analytic} gives the degree refinement.
\end{proof}

\subsection{The exponent for a noncuspidal adjoint lift}

\begin{lemma}\label{lem:deg2}
Let $\pi$ be as in Theorem~\ref{thm:main} and let $\Sigma$ be its
adjoint lift. If $\Sigma$ contains a cuspidal summand $\eta$ of
degree two without a quadratic self-twist, then $Y=\Ad\eta$ is
cuspidal and also occurs as a summand of $\Sigma$.
\end{lemma}
\begin{proof}
By \cite{GJ}, $Y=\Ad\eta$ is cuspidal. Let $S$ be a finite set of
places containing the infinite places and all places of
ramification of $\pi$, $\Sigma$, and $\eta$. Set
$W=\pi\boxtimes\eta$ as in \cite{KS}. At every place $v\notin S$,
with $\rho_v=m(\pi,v)$, the moduli of the Satake eigenvalues of $W_v$
lie between $q_v^{-3\rho_v}$ and $q_v^{3\rho_v}$, since both Satake
eigenvalues of $\eta_v$ occur in the adjoint lift. By the geometric mean
argument of Section~\ref{sec:analytic} all real twists of the
cuspidal summands of $W$ vanish. Decomposing the endomorphism
representations of the two factors gives
\begin{align*}
 L^S(s,W\times\wt\pi)&=L^S(s,\eta)L^S(s,\Sigma\times\eta),\\
 L^S(s,W\times\wt W)&=\zeta_F^S(s)L^S(s,\Sigma)L^S(s,Y)
                          L^S(s,\Sigma\times Y).
\end{align*}
Since $\Sigma$ is self-dual, it contains $\wt\eta$. The first
product has a pole at $s=1$ by nonvanishing on $\Re s=1$
\cite{JSnv,RSnv}, so $W$ contains $\pi$. As $\deg W=6$, the
second product has a pole of order at least two.
Lemma~\ref{lem:pole} excludes $\one$ from $\Sigma$, so
$L^S(s,\Sigma\times Y)$ has a pole at $s=1$. Since $Y$ is
self-dual, it occurs in $\Sigma$.
\end{proof}

\begin{corollary}\label{cor:towerbound}
Let $\pi$ be as in Theorem~\ref{thm:main} and let $\Sigma$ be its
adjoint lift. If $\Sigma$ is noncuspidal, then
\[
                   m(\pi,v)\le 7/32\qquad\text{for every }v.
\]
If $m(\pi,v)>7/32$ at some place, the successive base changes of
both $\pi$ and $\Sigma$ remain cuspidal along every finite tower
of cyclic extensions.
\end{corollary}
\begin{proof}
Suppose $\Sigma$ is noncuspidal and $m(\pi,v)>0$ at some
place. By Remark~\ref{rem:selftwist} and Lemma~\ref{lem:pole},
$\Sigma$ has no character summand. The only possible partition
of eight with at least two parts, all at least two and one
greater than five, is $6+2$. Let $\eta$ be the summand of degree
two in this case.

If $\eta$ has a quadratic self-twist, it splits into characters
over the corresponding quadratic extension $E/F$ by \cite{AC}.
The base change $\pi_E$ remains cuspidal and has the same
positive exponent above $v$ by \eqref{eq:bcwd}. But $\Sigma_E$
is its weak adjoint lift by Lemma~\ref{lem:tower}, and its
character summands force a nontrivial self-twist of $\pi_E$,
a contradiction. If $\eta$ has no quadratic self-twist,
Lemma~\ref{lem:deg2} gives a summand of degree three, again
excluding $6+2$. Thus $r_*\le5$ and \eqref{eq:degreebound} gives
$1/4-1/(5\cdot6+2)=7/32$.

Now suppose $m(\pi,v)>7/32$ and refine any finite tower of
cyclic extensions into steps of prime degree, which preserves
the base changes at the original stages by \eqref{eq:bcwd} and
strong multiplicity one. Because the exponent above $v$ is
unchanged, the base change of $\pi$ cannot be a sum of unitary
characters; by Lemma~\ref{lem:tower} it remains cuspidal with
adjoint lift given by the base change of $\Sigma$, and the first
assertion forces that lift to be cuspidal at every stage.
\end{proof}

\section{Cuspidal realization on \texorpdfstring{$\PG_8$}{PGSO\_8}}\label{sec:cusp}

We now turn the pointwise bound $m(\pi,v)<1/4$ back onto the
triality comparison to prove Theorem~\ref{thm:cuspidal}. The
implication $\textup{(ii)}\Rightarrow\textup{(iii)}$ follows by
pulling a cusp form back along $\SO_8\to\PG_8$, while
$\textup{(iii)}\Rightarrow\textup{(i)}$ is an immediate
application of the doubling integral of \cite{CFK} to a nontrivial
cubic self-twist. For the converse $\textup{(i)}\Rightarrow\textup{(ii)}$,
Bernstein-central operators isolate the unramified cuspidal
support and the minimum modulus of Bernstein eigenvalues detects genericity,
yielding a $\theta$-stable cuspidal realization on $\PG_8$ whose
local parameters are determined by Kato's criterion \cite{Kato}
at spherical places and Solleveld's correspondence \cite{Sol} at
ramified Iwahori places.

\begin{proof}[Proof that \textup{(ii)} implies \textup{(iii)} in Theorem~\ref{thm:cuspidal}]
Pull back a suitable right translate of a cusp form in $\Pi$
along $p:\SO_8\to\PG_8$ as in Lemma~\ref{lem:standard}.
The pullback is nonzero and cuspidal, since $p$ identifies the
unipotent radicals of corresponding parabolic subgroups.
At almost all finite places, restriction of normalized Borel
induction gives the spherical Hecke character obtained by the dual
map. A cuspidal constituent $\kappa$ of the pullback satisfies
\[
     \Std(c(\kappa_v))=r_\mathrm{vec}(c(\Pi_v))=\Ad(c(\pi_v))
\]
at these places by \eqref{eq:liftinf}.
\end{proof}

\begin{proof}[Proof that \textup{(iii)} implies \textup{(i)} in Theorem~\ref{thm:cuspidal}]
Let $F$ be any number field and suppose that $\kappa$ satisfies
\textup{(iii)}. If $1\ne\chi\in X(\pi)$, then $\chi$ has order
three by comparison of central characters. Write
$L^S(s,\kappa\times\chi)$ for the partial standard $L$-function
twisted by $\chi$, with $S$ sufficiently large and containing
the archimedean places. The Satake identity in \textup{(iii)}
gives
\[
 L^S(s,\kappa\times\chi)L^S(s,\chi)
 =L^S(s,\pi\times(\wt\pi\otimes\chi))
 =L^S(s,\pi\times\wt\pi).
\]
By the Rankin--Selberg pole theorem \cite{JS,JPSS} the right
side has a simple pole at $s=1$. Since $L^S(1,\chi)$ is finite and
nonzero, $L^S(s,\kappa\times\chi)$ has a pole at $s=1$.

We apply the doubling integral of Cai, Friedberg, and Kaplan
with $(c,k,\tau)=(8,1,\chi)$ and doubling group $H=\SO_{16}$.
By \cite[Theorem~4.1]{CFK}, the associated doubling Eisenstein
series at $s-1/2$ is holomorphic near $s=1$ unless
$\chi|\cdot|_{\A_F}^{\ii t}=\chi^{-1}$ for some $t\in\R$.
Since $\chi^3=1$, that identity would give $|\cdot|^{3\ii t}=1$,
forcing $t=0$ and then $\chi^2=1$, a contradiction; hence the
Eisenstein series is holomorphic near $s=1$. For a $K_H$-finite entire section,
with $K_H=\prod_v K_{H_v}$ as in \cite[Sec.~4.3]{CFK},
the global doubling integral $Z(s)$ is holomorphic there by rapid decay
of the cusp forms \cite[Remark~4.5 and the discussion following it]{CFK}.
The auxiliary character $\chi_\kappa$ of \cite[Sec.~4.1]{CFK}
is trivial for $\SO_8$. Write $Z_v(s)=Z(s,\omega_v,f_v)$ for
the local doubling integral of a matrix coefficient $\omega_v$
of $\wt\kappa_v$ and a section $f_v$. For factorizable cusp
forms and sections,
\cite[(3.3) and (4.10)]{CFK} give
\begin{align*}
 b^S(s,8,\chi)Z(s)&=L^S(s,\kappa\times\chi)
                          \prod_{v\in S}Z_v(s),\\
 b^S(s,8,\chi)&=\prod_{j=1}^4 L^S(2s+2j-2,\chi^2).
\end{align*}
The normalizing factor is holomorphic at $s=1$. At each $v\in S$,
\cite[Theorem~3.2(3)]{CFK} gives $\omega_v$ and a $K_{H_v}$-finite
entire section $f_v$ with $Z_v(s)$ finite and nonzero near $s=1$.
Write $\omega_v$ as a finite sum of pure matrix coefficients.
By linearity at least one term gives $\operatorname{ord}_{s=1}Z_v(s)\le0$.
Tensoring the corresponding pairs of local vectors with normalized
spherical vectors elsewhere gives decomposable cusp forms. With
normalized spherical sections outside $S$, the right side has
a pole at $s=1$, whereas the left side is holomorphic.
\end{proof}

To deduce \textup{(ii)} from \textup{(i)}, we return to a
totally imaginary field, assume $X(\pi)=\{1\}$, and impose
the Iwahori hypothesis of Theorem~\ref{thm:cuspidal}.
We retain the terms on $G$ in the comparison, exclude proper
inducing data and distinguish constituents with the same support
at $\aux$. For an Iwahori-spherical representation, $c_I$ denotes
its Bernstein parameter in the unramified principal-series block, viewed as a semisimple conjugacy
class in the dual group. For a spherical representation it
coincides with the Satake parameter.

\subsection{Exclusion of proper Levi subgroups}\label{sec:noproper}

Whereas Theorem~\ref{thm:compare} required only \emph{some}
incident family on $G$ to produce the lift $\Sigma$,
Theorem~\ref{thm:cuspidal} demands a cuspidal representation on
$G$ itself. Using Lemma~\ref{lem:deg2} we rule out every proper
Levi subgroup of $\PG_8$.

\begin{lemma}\label{lem:noproper}
Every incident family on $G$ comes from the cuspidal spectrum
of $G$.
\end{lemma}

\begin{proof}
Since $X(\pi)=\{1\}$, Lemma~\ref{lem:pole}
excludes every character summand of $\Sigma$. We claim that
$\Sigma$ cannot contain $\eta\boxplus\wt\eta$ for a cuspidal
representation $\eta$ of degree two, counting two copies if
$\eta\simeq\wt\eta$. Suppose such a pair occurs. If $\eta$ has no
quadratic self-twist, Lemma~\ref{lem:deg2} gives a further
summand of degree three. The remaining degree is one, a
contradiction.

If $\eta$ has a quadratic self-twist, let $E/F$ be the associated
quadratic extension with involution $s$, so that
$\BC_{E/F}\eta=\chi\boxplus\chi^s$ while $\pi_E$ remains
cuspidal \cite{AC}. By Lemmas~\ref{lem:tower} and~\ref{lem:pole},
both $\chi$ and $\chi^s$ are self-twists of $\pi_E$, and their
product is the base change of $\beta=\chi|_{\A_F^\times}$, so
$\pi\otimes\beta$ and $\pi$ have the same cuspidal base change.
By the cyclic fiber theorem \cite{AC} and the absence of
nontrivial self-twists of $\pi$, the character $\beta$ is trivial
on norms, whence $\chi^s=\chi^{-1}$; thus $\eta$ and $\wt\eta$
yield the same two characters over $E$, contradicting
multiplicity one in Lemma~\ref{lem:pole}.

Consider any proper standard Levi giving the family
\eqref{eq:family} by induction from automorphic data.
We allow real shifts to include residual constituents.
For such a constituent we take a proper parabolic minimal
under inclusion among those with nonzero constant term.
By transitivity the constant term is cuspidal on the Levi,
so the argument of \cite[proof of Proposition~2]{Lang}
applies to its nonzero image.

The pullback and the construction of the weak adjoint lift
in Lemma~\ref{lem:standard} apply unchanged with real shifts,
since these are characters of the Levi and the pullback and
induction at this stage commute with such twists.

If the Levi omits an outer node, a power of triality takes
that node to the node corresponding to the vector representation
and preserves \eqref{eq:family}, since $s(\zeta,1)\wh\theta$ centralizes
the image of $\xi_1$. Its inverse image in $\SO_8$ lies in the standard Levi
$\GL_1\times\SO_6$ of the isotropic line parabolic, so
Lemma~\ref{lem:standard} with $D$ empty produces a character
summand in the weak adjoint lift. The only remaining Levi omits
just the central node. Its inverse
image is $\GL_2\times\SO_4$, so the same construction
gives either a character or a block of degree two and its
contragredient. Both possibilities have been excluded.
\end{proof}

\subsection{Bernstein-central operators at the auxiliary places}
At $v\in\aux$ let $\Theta_\delta^J$ be the Bernstein
element of the Iwahori algebra attached to a cocharacter
$\delta$. We use the identities
\[
 \Theta_\delta^J\Theta_{\delta'}^J=\Theta_{\delta+\delta'}^J,\qquad
 \Theta_{N L_J}^J=F_{J,L_J,N}
\]
for dominant $L_J$. The product is ordinary convolution,
also on the connected group $G$. A Weyl-invariant Laurent
polynomial $P=\sum p_\delta e^\delta$ on the dual torus
defines a central element $Z_J(P)=\sum p_\delta\Theta_\delta^J$
acting on the Iwahori invariants by $P(c_I)$. See
\cite[Remark~1.7.2, Secs.~2, 3.1 and 4.6]{HKP}.
On the center, the anti-involution used to pass from right
to left modules induces inversion on the dual torus. The
inducing character is inverted at the same time. Since
$-1\in W_G$, all the polynomials used below are invariant
under inversion, as are their restrictions.

\begin{lemma}\label{lem:insert}
For a fixed $P\in\C[\wh T]^{W_G}$ one can replace the local
test $\Theta^G_{NL}$ in the comparison by
$Z_G(P)\Theta^G_{NL}$. For all sufficiently large $N$ its
transfers are the functions of Proposition~\ref{prop:iwtransfer}
multiplied by the central elements of the respective
Iwahori--Hecke algebras corresponding to the restriction of $P$.
The support and norm estimates used in
Proposition~\ref{prop:tail} hold with the same rates.
\end{lemma}

\begin{proof}
We expand the product in the elements $\Theta^G_{NL+\delta}$.
The shifts $\delta$ range over a fixed finite set and need
not be $\theta$-invariant. For large $N$ all the resulting
directions are strictly dominant. In the proof of
Lemma~\ref{lem:iw} the cube now has valuation
\[
      3NL+\delta+\theta\delta+\theta^2\delta .
\]
The valuation is regular dominant, so transporters between
representatives with the same direction and different unit
parts still lie in the torus. Since the inverse root values
on each positive root orbit all have absolute value greater
than one, the Jacobian on that orbit is the absolute value
of their product, and \eqref{eq:oi} is unchanged.

For matching, the valuation of the quotient class is
$N\eta_i(L)+\eta_i(\delta)$. Each of the finitely many Weyl
translates remains in its original chamber, so we may keep
the representatives in \eqref{eq:cochars}. Up to the same
positive scalar, the contribution of a given $w$ to the
transfer is
\[
 \sum_\delta p_\delta\Theta^{H_i}_{N\eta_i(wL)+\eta_i(w\delta)}
   =\Theta^{H_i}_{N\eta_i(wL)} Z_{H_i}(P\circ\xi_i).
\]
This equality follows from Weyl invariance of $P$, and the same
argument applies to the ordinary split transfers while keeping
nonsplit tori excluded. The finite shifts contribute $O(1)$ to
\eqref{eq:aval} and to the logarithmic heights.
The additional fixed convolution operators introduce
a constant factor in \eqref{eq:op}.
\end{proof}

\subsection{Detection of genericity via Bernstein eigenvalues}

To ensure that the cuspidal representation on $G$ produced by the
comparison is generic at the auxiliary places, we detect
genericity inside the Iwahori invariants through an eigenvalue of minimum prescribed modulus
of the Bernstein translation $\Theta_L$.

Let $\mathcal H$ denote the Iwahori--Hecke algebra of $J(k)$ and
$\mathcal A\subset\mathcal H$ its commutative Bernstein subalgebra.
For a character $t$ of $\mathcal A$, define its real exponent
$\kappa(t)$ by $|t(\Theta_x)|=q^{-\langle\kappa(t),x\rangle}$.
By the description of the center, all weights of a simple
Iwahori module lie in one Weyl orbit. Let $\kappa^+$ be the
dominant representative of the orbit of real exponents.

\begin{lemma}\label{lem:minimal}
For $J=G$ or $\GL_3$, an irreducible Iwahori-spherical
representation is generic if and only if $\kappa^+$ occurs on
its Iwahori invariants. Equivalently, for strictly dominant $L$
some eigenvalue of $\Theta_L$ has modulus
$q^{-\langle\kappa^+,L\rangle}$.
\end{lemma}
\begin{proof}
We use the criterion of Chan and Savin \cite{ChS18}; see also
\cite{ChS19}.
Genericity is equivalent to the occurrence of the sign
character $T_s\mapsto-1$ of the finite Hecke algebra.
Since the center is connected, the choice of nondegenerate
character is immaterial. For a simple root $\alpha$ with
reflection $s$ put $X=\Theta_{\alpha^\vee}$. By
\cite[(1.14.1)--(1.15.2)]{HKP} the element
\[
                  J_s=(1-q^{-1})X+q^{-1}(1-X)T_s
\]
intertwines $\mathcal A$ with its $s$-translate and sends
a sign vector $u$ to $(X-q^{-1})u$. Grouping the generalized
weight components $u_\omega$ by real exponent gives
\[
                J_s u_{s\omega}=(X-q^{-1})u_\omega .
\]
If $\langle\omega,\alpha^\vee\rangle<0$, the operator on the
right is invertible on that component. Starting with any
nonzero component, we reflect towards the dominant chamber
and obtain $u_{\kappa^+}\ne0$.

Conversely, an eigenvector of weight $t$ with real exponent
$\kappa^+$ induces a surjection from the principal module
$\mathcal H\otimes_{\mathcal A}\C_t$ onto the given simple
module. In the principal module the sum of the generalized
weight spaces with real exponent $\kappa^+$ has basis
$T_w\otimes1$ for $w\in W_M$, where $W_M$ is
the stabilizer of $\kappa^+$. The Bernstein relations are
triangular in Bruhat order with diagonal weights $wt$, and
this standard parabolic subgroup is a lower
ideal in that order.

The resulting subspace is the principal module for the
Levi $M$. Recall that Kato's irreducibility criterion
\cite[Theorem~2.2]{Kato} asserts that an Iwahori principal
series module at a semisimple parameter $t$ is irreducible if
and only if no root $\alpha$ satisfies $\alpha(t)=q^{\pm1}$
and the Weyl stabilizer $W_t$ is generated by reflections in
the roots with $\alpha(t)=1$. Here all roots of the dual Levi have values of modulus one
on $t$, so none has value $q^{\pm1}$. Its derived group is
simply connected; after multiplying $t$ by a central element,
we may regard it as an element of a maximal torus of that derived
group. Semisimple centralizers in a simply connected semisimple
group are connected by Steinberg \cite[Sec.~2.10]{St}, so
$Z_{\wh M}(t)$ is connected and $W_t$
is generated by reflections in roots with $\alpha(t)=1$.
Kato's criterion therefore makes this Levi principal module
irreducible, and the restriction of the surjection to it is
injective because it is nonzero on its generating eigenvector.
The reflection argument above applies to the sign vector in
the principal module itself. Its $\kappa^+$ component is therefore
nonzero and survives in the quotient. Strict dominance
of $L$ gives the last assertion.

\end{proof}

\subsection{Proof of Theorem~\ref{thm:cuspidal}}

\begin{proof}[Proof that \textup{(i)} implies \textup{(ii)} in Theorem~\ref{thm:cuspidal}]
We consider the finite set of incident cuspidal
representations on all the groups, including $G$. At
each $v\in\aux$ we interpolate on the affine quotient
to obtain a regular function $P_v$ equal to one at
$\xi_1([c_I(\pi_v)])$ and zero at all other image classes.
We impose the level conditions at the finite places from
Section~\ref{sec:isolation} and fix the infinitesimal character
$\lambda$, allowing all types for the maximal compact groups at infinity.
Finiteness follows as for $\mathcal C$ in Section~\ref{sec:arch}.

Any cuspidal constituent on $H_1$ obtained by restricting a
translate of a cusp form satisfies this additional condition:
since $\pi_v$ is a subquotient of unramified Borel induction,
whose restriction to $H_1$ is induced from the projected
character, the center acts by the required scalar on the Iwahori
invariants of every subquotient.

For $v\in\aux$ let $\kappa_v^+$ be the dominant real exponent
of the selected $G$-class and put
\[
             \varrho_v=q_v^{-\langle\kappa_v^+,L_v\rangle},
             \qquad \varrho=\prod_{v\in\aux}\varrho_v.
\]
On each of $G,H_1,H_2$, every local eigenvalue retained by
the Bernstein-central operator has modulus at least $\varrho_v$. Evaluating a weight on
$\eta_i(wL_v)$ amounts to evaluating its image on $wL_v$,
and the images lie in a single $W_G$-orbit.

The same constituent on $H_1$ attains this lower bound.
If $\kappa_v^+=0$, all three eigenvalues of the unramified
cuspidal support $c_I(\pi_v)\in\GL_3(\C)/\!/\GL_3(\C)$ have
modulus one. All local Bernstein eigenvalues then have modulus
$\varrho_v=1$.

Suppose $\kappa_v^+\ne0$. This includes tempered nonspherical
components with nontrivial monodromy as well as nontempered
components. Any self-twist $\pi_v\otimes\psi\simeq\pi_v$ is
unramified by the trivial inertial support of $\pi_v$, and
comparison of central characters gives $\psi^3=1$. A nontrivial
unramified cubic character would preserve the multiset of
eigenvalues of $c_I(\pi_v)$ under multiplication by a primitive
cube root of unity. All three moduli would coincide, contrary
to $\kappa_v^+\ne0$.

In this case the restriction to $\SL_3(F_v)$ is irreducible.
With $Z$ the center of $\GL_3$, the finite abelian quotient
$\GL_3(F_v)/(Z(F_v)\SL_3(F_v))\simeq F_v^\times/(F_v^\times)^3$
acts by conjugation on the commutant of $Z(F_v)\SL_3(F_v)$
in $\End_\C(\pi_v)$. A nontrivial character eigenspace would
give a nontrivial self-twist. Only scalars remain. Since the center acts by scalars and
$\pi_v$ is unitary, this proves the asserted irreducibility.

By Lemma~\ref{lem:minimal} the generic representation
$\pi_v$ has a dominant real weight. Its restriction still
occurs, since for a dominant cocharacter of determinant
one we can take the right coset representatives in both
translation operators from the same upper unipotent group.
The image of the real weight is $\theta$-fixed. Some
$w\in W_G^\theta$ maximizes its pairing with $wL_v$,
since the shortest element carrying the weight to the
dominant chamber is fixed by $\theta$. Moving
$\eta_1(wL_v)$ into the dominant chamber of $H_1$ cannot
decrease the pairing with the dominant restricted weight.
Thus one of the rays in \eqref{eq:cochars} attains $\varrho_v$.

We choose the types at infinity as in Section~\ref{sec:arch},
restricting the choice to the remaining members of
$\mathcal C$ that attain every $\varrho_v$. In \eqref{eq:power}
we retain only the bases of modulus $\varrho$ and evaluate the
resulting sum at $0$. Each local factor is then a positive
sum of multiplicities by Proposition~\ref{prop:iwtransfer}.
By Lemma~\ref{lem:positive} the value at $0$ has a positive
limit, so we may fix $j$ for which it is nonzero.

We now insert the Bernstein-central operators of Lemma~\ref{lem:insert}.
By Lemma~\ref{lem:noproper}, the only change in the proof of
Proposition~\ref{prop:tail} is that we also subtract the
incident cusp spaces on $G$. These spaces are permuted
by $\theta$, since dual triality followed by conjugation by
$s(\zeta,1)$ centralizes $\xi_1$. The same invariance holds
for $\lambda$, for the unramified classes outside the
auxiliary set, and for the selected support classes at Iwahori level.

Restoring the full trace on these spaces gives
\[
                 Q_G(N)=\tr(\mathcal T_\aux^N \mathcal B_0).
\]
We take the trace on the space of vectors fixed by the prescribed
compact open subgroups at the finite places and of the chosen
archimedean type, counting all automorphic multiplicities. The
operator $\mathcal T_\aux$ is the product of the $\Theta^G_{L_v}$
for $v\in\aux$, and $\mathcal B_0$ is the product of the Bernstein-central
operators, the initial archimedean operator and $U_\theta$, in
that order.

On this finite-dimensional space $\mathcal T_\aux$ is invertible
and $\mathcal T_\aux\mathcal B_0=\mathcal B_0\mathcal T_\aux$
since each $L_v$ is $\theta$-fixed. Simultaneous triangularization
expresses $Q_G$ as a finite power sum with nonzero bases. The
cusp decay argument applies with $U_\theta$ since it preserves
the finite sum of cuspidal spaces.

Once both sums are fixed we choose the error exponent and
apply the Vandermonde argument of \eqref{eq:power} to their
difference. The coefficients agree term by term, so $Q_G$
has a nonzero term of modulus $\varrho$. A cycle of three distinct
isotypic components contributes zero for every $N$.
It follows that some $\theta$-stable cuspidal representation
$\Pi$ satisfies
\[
          c_I(\Pi_v)=\xi_1([c_I(\pi_v)])\qquad(v\ \text{finite})
\]
and attains every $\varrho_v$, since no local modulus can be
smaller than its lower bound. The representation is generic
at $\aux$ by Lemma~\ref{lem:minimal}.

Suppose $\pi_v$ is unramified and let $s\in\Spin_8(\C)$ be a
semisimple representative of $\xi_1([c(\pi_v)])$. Every root of
$\wh G$ occurs in $\wedge^2 r_\mathrm{vec}$, so its value on $s$
has modulus between $q_v^{-4m(\pi,v)}$ and $q_v^{4m(\pi,v)}$,
strictly between $q_v^{-1}$ and $q_v$ by Theorem~\ref{thm:main}.
Since the centralizer of a semisimple element in $\Spin_8(\C)$
is connected, the Weyl stabilizer is generated by reflections in
the roots with value one.

Kato's criterion \cite[Theorem~2.2]{Kato}
implies that the Iwahori principal series module at $s$ is
irreducible. The unique simple module with that support
contains the spherical line and is also generic by
Lemma~\ref{lem:minimal}, since its weights fill the whole orbit.

For the split adjoint group $G=\PG_8$ with simply connected dual
$\Spin_8(\C)$ we use Solleveld's principal series correspondence
with geometric Frobenius \cite{Sol}, which parametrizes
irreducible Iwahori-spherical representations by conjugacy
classes of enhanced $L$-parameters $(s_v,N_v,\epsilon_v)$ in the
unramified principal series block, with
$s_v\in\Spin_8(\C)$ and $N_v\in\ker(\Ad_{\wh G}(s_v)-q_v^{-1}\mathrm{id})$
in $\Lie(\wh G)$. Here $\Ad_{\wh G}$ denotes the adjoint action
on $\Lie(\wh G)$ and $\epsilon_v$ is the enhancement.
In the comparison with Kazhdan--Lusztig modules \cite{KL},
Solleveld reverses the sign of the semisimple parameter of the
graded Hecke algebra and applies the Iwahori--Matsumoto
involution \cite[(6-5) and the proof of Proposition~6.5]{Sol}.
In this normalization the Bernstein central character determines the
semisimple infinitesimal parameter \cite[(4-1) and Lemma~7.6]{Sol}, which
is trivial on inertia and sends geometric Frobenius to a
semisimple representative $s_v\in\Spin_8(\C)$ of $c_I(\Pi_v)$.
Explicitly, for a parameter $\phi$ on $W_{F_v}\times\SL_2(\C)$,
its infinitesimal parameter is
$\lambda_\phi(w)=\phi(w,\diag(|w|^{1/2},|w|^{-1/2}))$ and
$s_v=\lambda_\phi(\mathrm{Fr}_v)$, with $|\mathrm{Fr}_v|=q_v^{-1}$
for geometric Frobenius.
By \cite[Lemma~7.3]{Sol}, genericity then determines the full
parameter up to conjugacy, with trivial enhancement $\epsilon_v$ and
$N_v$ in the unique open $Z_{\wh G}(s_v)$-orbit in
$\ker(\Ad_{\wh G}(s_v)-q_v^{-1}\mathrm{id})$.

For spherical $\pi_v$ the kernel is zero by the root bounds
above. Otherwise $\pi_v$ is tempered. In the presence of
Iwahori invariants, all three characters in the complementary
case \eqref{eq:pair} would be unramified. Since $2m(\pi,v)<1$,
the real exponent of every ratio has absolute value less
than one. The normalized induction would be irreducible by
\cite[Theorem~4.2, p.~454]{BZ} and hence spherical.

The parameter $\xi_1\circ[\phi_{\pi_v}]$ in the nonspherical
case therefore has bounded Weil part, with value $a$ at geometric
Frobenius. We have $s_v=a h(q_v^{-1/2})$ up to conjugacy, where
$h$ is the diagonal cocharacter of its Deligne $\SL_2$. In the
Lie algebra the eigenspaces of $\Ad_{\wh G}(s_v)$ for $1,q_v^{-1}$
are respectively the spaces of weights zero and two for $h$ in the
fixed subspace of $\Ad_{\wh G}(a)$, since the eigenvalues of $\Ad_{\wh G}(a)$
have modulus one. By elementary $\mathfrak{sl}_2$ theory on the
fixed subspace, the raising operator maps the weight-zero space
onto the weight-two space. For the candidate nilpotent element, the differential
of the orbit map is surjective at the identity. Its orbit is
open, proving \eqref{eq:liftinf} at finite places.

For the comparison at a complex place, the global pullback
of $\Pi$ in Lemma~\ref{lem:standard} is cuspidal since the
unipotent radicals are unchanged, so we may take a
cuspidal constituent there. By \eqref{eq:cfkinf} and the
unitary induction argument of that lemma we have
$r_\mathrm{vec}\circ\phi_{\Pi_v}\simeq\phi_{\Sigma_v}$.
Theorem~\ref{thm:strong} identifies $\phi_{\Sigma_v}$ with
$r_\mathrm{vec}\circ\xi_1\circ[\phi_{\pi_v}]$.

The two orthogonal parameters of $\C^\times$ are conjugate
in $\SO_8(\C)$. Pairing inverse weight spaces shows that
the characters of a semisimple orthogonal torus action
determine it up to orthogonal conjugacy. The trivial weight
has multiplicity at least two, so a reflection in its weight
space adjusts the determinant of a conjugator. After lifting
the conjugator to $\Spin_8(\C)$, the two parameters differ
by a continuous map from the connected group $\C^\times$
into the finite kernel of $r_\mathrm{vec}$. The map is trivial at the
identity and hence everywhere, proving \eqref{eq:liftinf}.
\end{proof}

\section*{Acknowledgments}
The first author is deeply indebted to King-Fai Lai for guiding him into
the theory of automorphic forms and for his invaluable mentorship over the years.

\section*{AI Use Declaration}
In the course of this work, the authors used ChatGPT and Codex as
research and editorial tools, assisting with mathematical exploration,
the development and refinement of arguments, in particular the
transfer-factor normalization and cohomological comparison in
Section~3.2, as well as reference checking and the exposition of the
results. The authors assume full responsibility for the mathematical
validity of the arguments and the accuracy of all references.

\end{document}